\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{url}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Geometrically finite hyperbolic 3-manifolds are determined by the metric on the boundary of their convex core},pdfauthor={Tejasvi Singh Tomar}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\T}{\mathcal{T}}
\newcommand{\ML}{\mathcal{ML}}
\newcommand{\CC}{\mathcal{CC}}
\newcommand{\GF}{\mathcal{GF}}
\newcommand{\MP}{\mathcal{MP}}
\newcommand{\QF}{\mathcal{QF}}
\newcommand{\F}{\mathcal{F}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\Ad}{\mathrm{Ad}}
\newcommand{\I}{\mathrm{I}}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\Hess}{Hess}
\DeclareMathOperator{\res}{res}
\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\im}{Im}

\title[Metric on the boundary of the convex core]{Geometrically finite hyperbolic 3-manifolds are determined by the metric on the boundary of their convex core}
\author{Tejasvi Singh Tomar}
\date{}
\numberwithin{equation}{section}
\begin{document}
\begin{abstract}
We prove that a geometrically finite hyperbolic $3$-manifold is determined up to isotopy by the induced metric on the boundary of its convex core. Cusps of rank one and two are allowed. For convex co-compact manifolds this is a theorem of Dular and Schlenker. On every piece of the boundary the metric can be replaced by the bending lamination or by the conformal structure at infinity, unless the manifold is Fuchsian and only the lamination is given. We also treat geometrically infinite manifolds with finitely generated fundamental group. If all pieces of the boundary are incompressible, the metric on the boundary of the convex core and the ending laminations determine the manifold, and for given cusps and ending laminations every metric occurs exactly once. For compressible pieces all results in the geometrically infinite case depend on the general form of the ending lamination theorem. If laminations are given on some pieces only, we do not determine which ones occur. The proofs use a minimum principle for the dual volume, a bound for a quadratic form in the variations of metric and bending, and a compactness theorem for fixed laminations.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}

\subsection{The induced metric}\label{sec:results}
Let $M$ be the interior of a compact, connected, orientable $3$-manifold $\overline M$, and suppose that $M$ carries a complete hyperbolic metric. We denote by $\partial M$ the union of those boundary components of $\overline M$ that are not tori, and we assume that $\partial M$ is not empty and that $M$ is not a ball. Then the components of $\partial M$ have genus at least two. Let $\GF(M)$ be the set of geometrically finite hyperbolic metrics on $M$ up to isotopy. The tori in $\partial\overline M$ correspond to the cusps of rank two and are the same for all $g\in\GF(M)$. The cusps of rank one determine a multicurve $P$ on $\partial M$ up to isotopy, the \emph{parabolic locus} of $g$. We write $\GF(M;P)$ for the set of the metrics with parabolic locus $P$.

The convex core $C(g)$ of $g\in\GF(M;P)$ is the smallest non-empty closed convex subset of $(M,g)$. If it has interior points, then its boundary is a surface homeomorphic to $\partial M\setminus P$. The path metric on this surface is hyperbolic of finite area, with a pair of cusps for every curve of $P$. It defines a point $m(g)$ of the Teichm\"uller space $\T(\partial M\setminus P)$, which is the product of the Teichm\"uller spaces of the components. If $C(g)$ is a totally geodesic surface, we call $g$ \emph{Fuchsian} and write $g\in\F$. In this case the boundary of $C(g)$ is understood as the surface formed by its two sides, and $m(g)$ is again defined.

\begin{theorem}\label{thm:metric}
Let $g,g'\in\GF(M)$ have the same parabolic locus $P$, up to isotopy in $\partial M$. If $m(g)=m(g')$ in $\T(\partial M\setminus P)$, then $g=g'$, that is, the two metrics are isotopic.
\end{theorem}

No metric is excluded here, and $g$ or $g'$ may be Fuchsian. The parabolic locus is contained in the data if one regards $m(g)$ as a marked metric with cusps on $\partial M$, that is, as a point of the augmented Teichm\"uller space of $\partial M$. For convex co-compact metrics Theorem~\ref{thm:metric} is due to Dular and Schlenker~\cite[Thm.~1.1]{DS26}, and their theorem is used in the proof. With Theorem~\ref{thm:homeo} below we obtain that every point of $\T(\partial M\setminus P)$ is the metric of exactly one $g\in\GF(M;P)$, if $\GF(M;P)$ is not empty.

\subsection{Mixed data}\label{sec:mixedintro}
The boundary of the convex core is bent along a measured lamination. For $g\in\GF(M;P)$ we denote it by $b'(g)\in\ML(\partial M\setminus P)$. It has compact support in $\partial M\setminus P$. The usual convention is to assign the weight $\pi$ to the curves of $P$ and to put
\[
b(g)=b'(g)+\pi P\in\ML(\partial M).
\]
The conformal structure at infinity is a point $c(g)\in\T(\partial M\setminus P)$, and by the theorem of Ahlfors and Bers it determines $g\in\GF(M;P)$. In the following results different data are prescribed on different parts of the boundary. We first consider metrics and laminations.

\begin{theorem}\label{thm:metricbending}
Let $g,g'\in\GF(M)$ have the same parabolic locus $P$, and let the set of components of $\partial M\setminus P$ be the disjoint union of $J$ and $K$. If $m(g)=m(g')$ on $J$ and $b'(g)=b'(g')$ on $K$, then $g=g'$, or $J=\emptyset$ and $g,g'\in\F$.
\end{theorem}

For $J=\emptyset$ this is a theorem of Dular~\cite[Thm.~B]{Dul26}, which we use. The next theorem contains all three kinds of data, and they may be distributed arbitrarily over the components of $\partial M\setminus P$. Theorem~\ref{thm:metricbending} is the case $I=\emptyset$ of part~(a). We state it separately, because it follows directly from the minimum principle below and is used in the proof of the general case. If the data are prescribed on whole components of $\partial M$, then it is not necessary to assume that the parabolic loci are equal: on a component $S$ of $\partial M$ the data $c$ and $m$ are points of $\T(S\setminus P)$ and contain the cusps, and for the lamination we use $b$.

\begin{theorem}\label{thm:mixed}
Let $g,g'\in\GF(M)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $g$ and $g'$ have the same parabolic locus $P$, and let the set of components of $\partial M\setminus P$ be the disjoint union of $I$, $J$ and $K$. If $c(g)=c(g')$ on $I$, $m(g)=m(g')$ on $J$ and $b'(g)=b'(g')$ on $K$, then $g=g'$, or $I=J=\emptyset$ and $g,g'\in\F$.
\item Let the set of components of $\partial M$ be the disjoint union of $I$, $J$ and $K$. If $g$ and $g'$ have the same conformal structure at infinity on $I$, the same metric on the boundary of the convex core on $J$ and the same bending lamination $b$ on $K$, then $g=g'$, or $I=J=\emptyset$ and $g,g'\in\F$.
\end{enumerate}
\end{theorem}

For convex co-compact metrics both parts agree with~\cite[Thm.~1.1]{TomS}. If no lamination is prescribed, then all data are realized.

\begin{theorem}\label{thm:homeo}
Let $\GF(M;P)\ne\emptyset$, and let the set of components of $\partial M\setminus P$ be the disjoint union of $I$ and $J$. The map
\[
\GF(M;P)\to\T(\partial M\setminus P),\qquad g\mapsto\bigl(c(g)|_I,\,m(g)|_J\bigr),
\]
is a homeomorphism. It restricts to a $C^1$ diffeomorphism from $\GF(M;P)\setminus\F$ onto its image. If $\GF(M;P)$ contains a Fuchsian metric and $I$ and $J$ are both non-empty, then it is a $C^1$ diffeomorphism on all of $\GF(M;P)$.
\end{theorem}

For convex co-compact metrics this is~\cite[Thm.~1.2]{TomS}, and for $I=\emptyset$ it is due to Dular and Schlenker~\cite[Thms.~1.1 and~1.2]{DS26}. If there are cusps and all of them have rank two, then the existence of a metric with the given data is also contained in~\cite[Thm.~9]{TomQ} for $I=\emptyset$ and, if $\partial M$ is incompressible and $J\ne\emptyset$, in~\cite[Thm.~10]{TomQ}. If laminations occur together with other data, we obtain the following result.

\begin{theorem}\label{thm:product}
Let $\GF(M;P)\neq\emptyset$, and let the set of components of $\partial M\setminus P$ be the disjoint union of $I$, $J$ and $K$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $K$ and $I\cup J$ are not empty, then the map
\[
\GF(M;P)\to\T(I)\times\T(J)\times\ML(K),\qquad g\mapsto\bigl(c(g)|_I,\,m(g)|_J,\,b'(g)|_K\bigr),
\]
is a homeomorphism onto an open subset.
\item Let $K$ and $I\cup J$ be non-empty, let $B\subset\T(I)\times\T(J)$ be compact and $b_0\in\ML(K)$. If $M=S\times\R$ for a surface $S$ whose punctures, if there are any, define $P$, let $b_0\ne0$. Then the set of all $g\in\GF(M;P)$ with $m(g)|_{I\cup J}\in B$ and $b'(g)|_K=b_0$ is compact, and it does not contain a Fuchsian metric.
\end{enumerate}
\end{theorem}

In part~(b) the metric $m$ is prescribed on the pieces in $I$ as well. This is the form that is needed in the proof of Theorem~\ref{thm:mixed}. For $M=S\times\R$ with a closed surface $S$ part~(b) is due to Mesbah~\cite[Thm.~B]{Mes23}, in a stronger form: the metrics on one side and the bending laminations on the other side may both vary, provided that they converge and that the closed leaves of the limit lamination have weight less than $\pi$. If $\partial M$ is incompressible, there are no cusps of rank one and the data are given on whole components of $\partial M$, then related closing lemmas are due to Lecuire, for a fixed conformal structure~\cite[Lemma~2.1]{Lec06} and for a fixed metric~\cite[proof of Theorem~B]{Lec06}; there the laminations may vary and converge. In part~(b) no piece has to be incompressible, and pieces in $K$ may be separated from pieces in $I\cup J$ by cusps of rank one. We have not found a compactness theorem of this kind for such pieces in the literature; related results for punctured tori are due to Keen and Series~\cite[Thm.~5.1]{KS04}. The image of the map in~(a) is a product $\T(I)\times\T(J)\times\mathcal U$ with an open set $\mathcal U\subset\ML(K)$ (Corollary~\ref{cor:image}). The assumption on $b_0$ in~(b) is only needed for the second assertion: for $b_0=0$ the set consists of Fuchsian metrics in this case, and it is still compact. The proof of~(b) uses the theorem of Dular~\cite[Thm.~5.20]{Dul26} that the bending map is a homeomorphism onto the space of realizable laminations, which contains the properness proved by Lecuire~\cite[Thm.~1.2]{Lec25}. It gives the control over the metrics on the pieces in $K$, which are not known in advance.

A special case is the manifold $M=S\times\R$ with a punctured surface $S$. The geometrically finite metrics whose rank-one cusps are exactly those defined by the punctures form the space $\QF(S)$ of quasi-Fuchsian metrics, and $\partial M\setminus P$ consists of two copies of $S$. By Theorem~\ref{thm:mixed} a metric in $\QF(S)$ is determined if on each of the two sides one of the data $c$, $m$ and $b'$ is given, unless the lamination is given on both sides and the metric is Fuchsian.

For closed surfaces the pairs of different data are the subject of questions of Mess~\cite[end of Sec.~7]{Mes07}. These questions are answered in~\cite[Thm.~6.1]{Dul25} and~\cite[Thm.~13.1]{TomR}. Existence for a conformal structure on one side and a metric on the other one is due to Chen and Schlenker~\cite[Thm.~1.5]{CS22}, and uniqueness for a metric and a lamination near the Fuchsian metrics to Mesbah~\cite[Cor.~6.18]{Mes23}.

\subsection{Dual volume and the quadratic form}\label{sec:formintro}
For $m\in\T(\partial M\setminus P)$ and $b\in\ML(\partial M)$ let $L_b(m)$ be the length of $b$, where the curves of $P$ have length zero, and the length is infinite if $b$ crosses $P$. The \emph{dual volume} of the convex core of $g\in\GF(M;P)$ is
\[
V^*(g)=V(C(g))-\tfrac12L_{b(g)}(m(g))=V(C(g))-\tfrac12L_{b'(g)}(m(g)).
\]

\begin{theorem}\label{thm:minimum}
Let $g,g_0\in\GF(M)$. The parabolic loci may be different. Then
\begin{equation}\label{eq:minimum}
V^*(g)+\tfrac12L_{b(g_0)}(m(g))\ \ge\ V^*(g_0)+\tfrac12L_{b(g_0)}(m(g_0))=V(C(g_0)).
\end{equation}
If $g\notin\F$, then equality holds only for $g=g_0$.
\end{theorem}

For convex co-compact metrics the inequality was proved in~\cite[Thm.~1.4]{TomS}. If $g$ and $g_0$ are bent along the same system of disjoint simple closed curves, it expresses the concavity of the volume as a function of the bending angles. In this form it is due to Choi and Series~\cite[Cor.~6.10]{ChS06}, who also allow cusps of rank one.

A tangent vector $v$ of $\GF(M;P)$ at $g$ is a variation of the holonomy. Let $u(v)=dm(v)$ be the variation of the metric. The space $\GF(M;P)$ is a complex manifold, and we put $t(v)=-u(iv)$. By results of Bonahon~\cite{Bon98} the vector $t(v)$ describes the variation of the bending; see Lemma~\ref{lem:splitting}. Let $\omega$ be the Weil--Petersson symplectic form, normalized and for surfaces with punctures defined as in Section~\ref{sec:pleated}, and let
\[
G_g(v,v')=\omega(t(v),u(v')).
\]

\begin{theorem}\label{thm:form}
Let $g\in\GF(M;P)\setminus\F$. The form $G_g$ on $T_g\GF(M;P)$ is symmetric, and
\[
-G_g(v,v)\ \ge\ \tfrac14\|v\|^2
\]
for all $v$, where $\|v\|$ is the $L^2$ norm of the variation on the convex core, defined in Sections~\ref{sec:normcc} and~\ref{sec:norm}. In particular $G_g$ is negative definite, and the differential of $g\mapsto m(g)$ is an isomorphism at $g$.
\end{theorem}

The symmetry is not new. It is a form of McMullen's reciprocity for Kleinian groups~\cite[Thm.~9.1]{McM00}, which holds with cusps of both ranks; see also~\cite[Thm.~5.1]{KS12} and~\cite{GMR17}. For a fixed system of curves the definiteness is~\cite[Cor.~6.7]{ChS06}, and for once-punctured tori it is contained in the work of Series~\cite{Ser06}.

\subsection{Geometrically infinite ends}\label{sec:infintro}
We also consider complete hyperbolic metrics on $M$ that are not geometrically finite, where $M$ is an oriented $3$-manifold with finitely generated, non-abelian fundamental group. Then $M$ is the interior of a compact manifold $\overline M$, and $\partial M$ is defined as before. We assume again that $\partial M$ is not empty. Let $g$ be a complete hyperbolic metric on $M$ and $P$ its parabolic locus. We call the components of $\partial M\setminus P$ the \emph{pieces} of $\partial M$. Let $R$ be the union of the pieces that face geometrically finite ends, and let $\mathcal E$ be the union of the others, which we call \emph{degenerate}. The ends that face degenerate pieces have ending laminations, which we denote by $\lambda$. The data $P$, $\mathcal E$ and $\lambda$ are considered up to isotopy in $\partial M$. If $R\neq\emptyset$ and $\mathcal E\ne\emptyset$, the boundary of the convex core is homeomorphic to $R$, and we have the metric $m(g)\in\T(R)$, the bending lamination $b'(g)\in\ML(R)$ and the conformal structure at infinity $c(g)\in\T(R)$. If $\mathcal E=\emptyset$, then $R=\partial M\setminus P$, and these are the data of the preceding sections. If $R=\emptyset$, then $\T(R)$ is a point, and a condition on $m(g)$ is empty. A piece is \emph{incompressible} if its fundamental group is mapped injectively to $\pi_1(M)$. All pieces are incompressible if $\partial M$ is.

\begin{theorem}\label{thm:infmetric}
Let $\pi_1(M)$ be finitely generated and non-abelian, and let $g$ be a complete hyperbolic metric on $M$ with the parabolic locus $P$, the degenerate pieces $\mathcal E$ and the ending laminations $\lambda$. Suppose that all pieces of $\partial M$ are incompressible.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $g'$ be a complete hyperbolic metric on $M$ with the same data $P$, $\mathcal E$ and $\lambda$. If $m(g)=m(g')$ in $\T(R)$, then there is an isometry from $(M,g)$ to $(M,g')$ that is homotopic to the identity. If $\partial M$ is incompressible, then it is isotopic to the identity.
\item Let $R\ne\emptyset$. For every $m_0\in\T(R)$ there is a complete hyperbolic metric $g'$ on $M$ with the data $P$, $\mathcal E$ and $\lambda$ and with $m(g')=m_0$. By~\textup{(a)} it is unique up to isometries that are homotopic to the identity.
\end{enumerate}
\end{theorem}

So for a given parabolic locus and given ending laminations every metric on the boundary of the convex core occurs exactly once. If $\mathcal E=\emptyset$, the theorem is contained in Theorems~\ref{thm:metric} and~\ref{thm:homeo}, and if $R=\emptyset$, it is the ending lamination theorem of Minsky~\cite{Min10} and Brock, Canary and Minsky~\cite{BCM12}. This theorem is used for part~(a) and also for~(b), since the approximation of $g$ by geometrically finite metrics depends on it.

The other results concern the space $\mathcal{QC}(g)$ of the quasiconformal deformations of $g$. If $R\ne\emptyset$, the conformal structure at infinity is a homeomorphism from $\mathcal{QC}(g)$ onto $\T(R)$. All metrics in $\mathcal{QC}(g)$ have the same data $P$, $\mathcal E$ and $\lambda$. For a tangent vector $v$ let $u(v)=dm(v)$ and $t(v)=-u(iv)$, let $G_g(v,v')=\omega(t(v),u(v'))$, where only the pieces in $R$ contribute, and let $\|v\|$ be defined by the $L^2$ norm on compact parts of the convex core as in Section~\ref{sec:norm}. We call $g$ \emph{approximable} if its holonomy is the strong limit of geometrically finite representations with the same parabolic elements; see Section~\ref{sec:approx}. This is the case if all pieces are incompressible (Proposition~\ref{prop:approximable}).

\begin{theorem}\label{thm:infform}
Let $R\ne\emptyset$ and $\mathcal E\neq\emptyset$, and suppose that $g$ is approximable, for example that all pieces of $\partial M$ are incompressible. For every metric in $\mathcal{QC}(g)$ the form $G$ on the tangent space of $\mathcal{QC}(g)$ is symmetric, and
\[
-G(v,v)\ \ge\ \tfrac14\|v\|^2
\]
for all $v$. Moreover $\|v\|>0$ for $v\ne0$. In particular $G$ is negative definite, and the differential of $m\colon\mathcal{QC}(g)\to\T(R)$ is an isomorphism everywhere.
\end{theorem}

For mixed data let $R=I\sqcup J\sqcup K$ be an arbitrary partition into pieces.

\begin{theorem}\label{thm:infmixed}
Let $R\ne\emptyset$ and $\mathcal E\neq\emptyset$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $g$ is approximable and $K=\emptyset$, then the map $\mathcal{QC}(g)\to\T(R)$, $h\mapsto(c(h)|_I,m(h)|_J)$, is a $C^1$ diffeomorphism.
\item If $g$ is approximable, then the map
\[
\mathcal{QC}(g)\to\T(I)\times\T(J)\times\ML(K),\qquad h\mapsto\bigl(c(h)|_I,\,m(h)|_J,\,b'(h)|_K\bigr),
\]
is a homeomorphism onto an open subset.
\item Suppose that all pieces of $\partial M$ are incompressible. Let $g'$ be a complete hyperbolic metric on $M$ with the same data $P$, $\mathcal E$ and $\lambda$ as $g$. If $c(g)=c(g')$ on $I$, $m(g)=m(g')$ on $J$ and $b'(g)=b'(g')$ on $K$, then there is an isometry from $(M,g)$ to $(M,g')$ that is homotopic to the identity.
\end{enumerate}
\end{theorem}

For $K=R$ part~(c) says that $g$ is determined by $P$, the bending lamination and the ending laminations. If $M=S\times\R$ with a closed surface $S$, one component of $\partial M$ is geometrically finite without cusps and carries the lamination, and conformal structures are prescribed on the geometrically finite pieces of the other component, then the uniqueness is a theorem of Dular~\cite{Dul25}.

We state separately what is known if there are compressible pieces. Theorem~\ref{thm:infform} and parts~(a) and~(b) of Theorem~\ref{thm:infmixed} concern a single deformation space and hold if $g$ is approximable. This is the case if the holonomy of $g$ is a limit of geometrically finite representations (Proposition~\ref{prop:approximable}). For compressible pieces our proof that this is always so uses the density theorem of Ohshika~\cite{Ohs11} and of Namazi and Souto~\cite{NS12}, and in this way the ending lamination theorem in its general form. The existence statement in Theorem~\ref{thm:infmetric}(b) depends on it in the same way. Theorem~\ref{thm:infmetric}(a) and part~(c) of Theorem~\ref{thm:infmixed} compare two metrics, and for this the ending lamination theorem is needed directly. So for compressible pieces all our results on geometrically infinite metrics depend on the general ending lamination theorem, unless the metric is known to be approximable and only its own deformation space is considered.

Brock, Canary and Minsky~\cite{BCM12} prove the ending lamination theorem for surface groups and for incompressible ends, and announce the general case. Rees~\cite[Thm.~1.1]{Ree07} states the theorem for all finitely generated fundamental groups in a preprint. There is also a preprint of Bowditch~\cite{BowELT} on the ending lamination theorem, which we have not seen. We do not know a published complete proof of the general case. If the general theorem is assumed, then Theorems~\ref{thm:infmetric} to~\ref{thm:infmixed} hold for all complete hyperbolic metrics on $3$-manifolds with finitely generated fundamental group, without assumptions on the pieces, where the ending laminations are compared up to isotopy in $\partial M$ and not only up to homeomorphisms that are homotopic to the identity in $M$; see Section~\ref{sec:infcompressible}.

\subsection{History}\label{sec:history}
Thurston conjectured that a convex co-compact metric is determined by the metric on the boundary of its convex core, and also by the bending lamination if it is not Fuchsian. Both conjectures were proved by Dular and Schlenker~\cite{DS24,DS26}. For geometrically finite metrics Bonahon and Otal~\cite{BO04} characterized the laminations that occur, together with Lecuire~\cite{Lec06b} in the case of compressible boundary. Uniqueness is proved in~\cite{BO04} if all leaves are closed. Keen and Series~\cite{KS04} and Series~\cite{Ser06} studied once-punctured torus groups, and Bonahon~\cite{Bon05} proved uniqueness near the Fuchsian metrics, where the surface may have punctures. Lecuire~\cite{Lec25} introduced the topology on the space of laminations for which the bending map is continuous and proper across the strata $\GF(M;P)$. The uniqueness for all geometrically finite metrics that are not Fuchsian is due to Dular~\cite{Dul26}. The approximation of cusps of rank two by hyperbolic Dehn filling, which is introduced for this purpose in~\cite{Dul26}, is also used in the present paper.

For the metric in place of the lamination, the question for geometrically finite manifolds is mentioned as the dual problem in the introduction of~\cite{BO04}. Prosanov states it as a conjecture~\cite[Conj.~1.4.1]{Pro21}. For the once-punctured torus it is observed in~\cite[p.~9]{Pro22} that the works on bending laminations have consequences for the local rigidity with respect to the metric. For smooth convex boundary the results of~\cite{Sch06} on convex co-compact manifolds are expected there to extend to geometrically finite ones~\cite[Sec.\ on open questions]{Sch06}. If all cusps have rank two, existence is proved in~\cite[Thms.~6 and~9]{TomQ}, also for metrics that are not smooth; for smooth third fundamental forms the boundary is smooth~\cite[Cor.~7]{TomQ}. The related problem with cone singularities instead of cusps~\cite[Questions~7.1 and~7.2]{LS14} is solved in~\cite[Thms.~1.1 and~1.2]{TomU} for quasi-Fuchsian manifolds with cone angles smaller than $\pi$.

For mixed data on incompressible boundary, Lecuire~\cite{Lec06} proved existence if a lamination is prescribed on some components and conformal structures or metrics on the others. The manifolds in~\cite{Lec06} may have cusps of rank two. Uniqueness for conformal structures together with weighted multicurves is~\cite[Lemma~2.2]{Lec06}. For surfaces with a Teichm\"uller space of complex dimension one, which include the once-punctured torus, McMullen~\cite[Thm.~1.5]{McM98} showed that a quasi-Fuchsian group is determined by the conformal structure on one side together with the projective class and the length of the bending lamination on the other side. The question whether this is true in higher dimension is asked in~\cite{McM98}. These data are different from the pairs considered here.

Volumes of convex cores of manifolds with cusps were studied by Bonahon~\cite{Bon98b}, who proved the Schl\"afli formula for the convex core and showed that a metric whose convex core is not a surface and has totally geodesic boundary is a strict local minimum of the volume, and by Storm~\cite{Sto07}, who obtained a sharp lower bound for the volume in terms of the simplicial volume. Our estimate of the volume in the thin part in Section~\ref{sec:minimumproof} is related to that in~\cite{Sto07}. For the dual volume, Mazzoli~\cite[Thm.~A]{Maz21b} determined the infimum in the convex co-compact case with incompressible boundary. For the renormalized volume of acylindrical manifolds with rank-one cusps, Vargas Pallete~\cite{VP16} proved that the Hessian at the critical point is positive definite. For metrics without rank-one cusps this is due to Moroianu~\cite{Mor17}.

Baba and Ohshika~\cite[p.~1]{BO23} write that Thurston seems to have conjectured that the hyperbolic structures and the bending laminations on the boundary of the convex core both parametrize the quasiconformal deformation space, for quasi-Fuchsian groups and more generally for freely indecomposable Kleinian groups. For Kleinian surface groups of closed surfaces, including geometrically infinite ones, they determine which bending laminations occur together with given ending laminations, and prove a compactness theorem. For geometrically infinite metrics with $R\neq\emptyset$ and incompressible pieces, Theorem~\ref{thm:infmixed} shows that the metric $m$ parametrizes $\mathcal{QC}(g)$ by $\T(R)$, and that the bending lamination parametrizes $\mathcal{QC}(g)$ by an open subset of $\ML(R)$. This is the statement that Baba and Ohshika report, except that we do not describe the open subset.

The first uniqueness theorem for the bending laminations of geometrically infinite metrics is due to Dular~\cite{Dul25}. It concerns $S\times\R$ for a closed surface $S$, with one end that is geometrically finite without cusps and an arbitrary second end. The data are the bending lamination on the first side and, on the second one, the parabolic locus, the ending laminations and the conformal structures on the other pieces, and the image of the map is determined. The proof approximates the given metric by quasi-Fuchsian metrics with a prescribed conformal structure on the degenerating side, and uses uniqueness for mixed data for the approximating metrics. We use the same scheme. In~\cite[Sec.~1.3]{Dul25} Dular asks whether every Kleinian surface group is determined by its bending and ending laminations, and in the introduction of~\cite{Dul26} work on an extension to geometrically infinite metrics is mentioned as ongoing. If $R$ and $\mathcal E$ are not empty, part~(c) of Theorem~\ref{thm:infmixed} with $K=R$ gives a positive answer. If $\mathcal E=\emptyset$ and the metric is not Fuchsian, the answer is contained in~\cite{Dul26}, and if $R=\emptyset$, it is the ending lamination theorem.

The approximation of geometrically infinite metrics is based on the work of Ohshika~\cite{Ohs11}, Namazi and Souto~\cite{NS12}, Brock, Canary and Minsky~\cite{BCM12}, Brock, Bromberg, Evans and Souto~\cite{BBES03} and Anderson and Canary~\cite{AC00}. For incompressible boundary Anderson and Lecuire~\cite{AL13} showed that the end invariants define a homeomorphism for the strong topology.

\subsection{Idea of the proof}\label{sec:idea}
Dular and Schlenker proved the infinitesimal rigidity in~\cite{DS26} with a lower bound for the second derivative of the dual volume of domains that are bounded by surfaces of constant curvature $k>-1$. Their estimate contains an error term, a multiple of the squared norm of the variation of the metric. The factor depends on a compact subset of the Teichm\"uller space of $\partial M$, and it is not controlled when a curve of $\partial M$ is pinched. We show in Section~\ref{sec:bound} that in the limit $k\to-1$ all terms of this kind can be computed. If the bending lamination is supported on closed geodesics, their sum is a multiple of the second derivative of the length of the lamination plus a remainder with a favourable sign. The second derivative of the length cancels in the final inequality, and one obtains Theorem~\ref{thm:form} for convex co-compact metrics, with the universal constant $\frac14$.

An estimate of this kind passes to limits. For cusps of rank two we use Dehn fillings as in~\cite{Dul26}. A metric with cusps of rank one along $P$ is approximated by the metrics $g_n$ with the bending laminations $b'(g)+(\pi-\frac1n)P$. These metrics exist by~\cite{Dul26}, and the curves of $P$ are closed leaves of the bending laminations. We restrict $G_{g_n}$ to the variations that preserve the complex lengths of these curves to first order. By Wolpert's formula for $\omega$ the curves of $P$ then do not contribute to $G_{g_n}$, although the twists along them may vary in an uncontrolled way. The convergence of the other contributions is shown with Bonahon's shear-bend coordinates.

The minimum principle~\eqref{eq:minimum} is proved by the same approximations. It implies Theorems~\ref{thm:metric} and~\ref{thm:metricbending}: if two metrics have the same data, then the two inequalities obtained by exchanging $g$ and $g_0$ are equalities. For conformal data we use that the contribution to $G_g$ of an end with fixed conformal structure has the opposite sign, and that $c(g)$ and $m(g)$ are related by quasiconformal maps with controlled constants. Theorem~\ref{thm:homeo} then follows from the fact that a proper local homeomorphism onto a cell is a homeomorphism. 

For Theorem~\ref{thm:mixed} we join $m$ and $c$ on the pieces in $I$ by Weil--Petersson geodesics and obtain a homotopy from the map $(m|_{I\cup J},b'|_K)$, which is injective by Theorem~\ref{thm:metricbending}, to the map $(c|_I,m|_J,b'|_K)$. The local degree of these maps is constant by the infinitesimal rigidity, and the theorem follows if the degree does not change along the homotopy. For this we need the compactness in Theorem~\ref{thm:product}(b). Its proof uses several ideas of Bonahon and Otal, Keen and Series, Lecuire, Lecuire and Schlenker, Series, and Mesbah, which we indicate below. Let $h_n$ be a sequence of metrics for which $m(h_n)$ stays bounded on the pieces in $I$ and $J$ and $b'(h_n)$ is constant on $K$. Then the bending laminations converge. If the limit is not realizable, then an annulus or a disc whose intersection number tends to the critical value, or a leaf whose weight tends to a number that is at least $\pi$, produces two support planes of the convex hull near a piece $S'$ in $I$ or $J$ that almost agree and have opposite normals. So the convex hull is close to a plane there. Since $S'$ has finite area and its metric converges, this holds along the whole piece outside the cusps. In the cusps of $S'$ the convex core could become wide, and then the data on $S'$ alone would not give any information on the other pieces; see Remark~\ref{rem:width}. In this case we find a curve on another piece that is homotopic in $M$ to a curve of $P$ and that becomes short. This is impossible on the pieces in $I$ and $J$. On a piece in $K$ its intersection number with the fixed lamination $b'(h_1)|_K$ would tend to zero, so that its holonomy for $h_1$ would be loxodromic, whereas the holonomy of the curves of $P$ is parabolic. So the width of the cusps is bounded and tends to zero. The convex core cannot continue beyond $S'$ and collapses to a surface, and either $\partial M\setminus P$ is connected or $M=S\times\R$ and the limit is Fuchsian. Both possibilities are excluded by the assumptions.

That a convex core whose limit is contained in a plane belongs to an interval bundle is used by Bonahon and Otal and by Lecuire for sequences of metrics whose holonomies converge on $\pi_1(M)$; see Section~\ref{sec:collapse}. The treatment of the annulus and disc conditions follows ideas of Bonahon and Otal, Keen and Series, Lecuire, Lecuire and Schlenker, Mesbah, and Series; the places are given in Section~\ref{sec:compactness}. Here the metric is controlled only on the pieces in $I$ and $J$, and we have to show that this control, together with the fixed lamination on $K$, leads to the collapse of the whole core if it is close to a plane near a single piece. For the discs we also need the limiting case, in which the intersection number is equal to $2\pi$.

For metrics with degenerate ends we approximate by geometrically finite metrics $g_n$ and keep the conformal structure of $g_n$ on the degenerating pieces $\mathcal E_n$ fixed when $g$ is deformed. The contribution of $\mathcal E_n$ to the form $G_{g_n}$ then has a favourable sign, and Theorem~\ref{thm:infform} follows from Theorem~\ref{thm:form} in the limit. The convergence is locally uniform on the deformation space. This follows from the convergence of a single sequence, because the limit set of $g$ has measure zero and quasiconformal deformations over $\mathcal E_n$ have no influence on the limit. Part~(a) of Theorem~\ref{thm:infmixed} is then a consequence of the theorem of Bridgeman and Canary on the distance of $c$ and $m$. For part~(b) we approximate the map by the corresponding maps for the metrics with the conformal structure of $g_n$ on $\mathcal E_n$. These are injective by Theorem~\ref{thm:mixed}(a), and we use that the local degree is $\pm1$.

\subsection{What stays open}\label{sec:openintro}
The uniqueness theorems for geometrically finite metrics are complete with respect to the three kinds of data $c$, $m$ and $b'$. If laminations are prescribed on some of the pieces and other data on the remaining ones, we do not determine which laminations occur. By Corollary~\ref{cor:image} this is a question on the laminations on $K$ alone. We also do not determine the image of the map in Theorem~\ref{thm:infmixed}(b) if $K\neq\emptyset$; see Section~\ref{sec:image}. The cases of equality in~\eqref{eq:minimum} for Fuchsian $g$ are not all determined. This does not affect the uniqueness theorems; see Section~\ref{sec:equalityopen}.

For the role of the general ending lamination theorem see Sections~\ref{sec:infintro} and~\ref{sec:openinfinite}.

\subsection{Results on which the proofs depend}\label{sec:depend}
Several of the results that we use are contained in recent preprints. From~\cite{DS26} we use the second variation formula (Lemma~4.4), the properties of the norm (Prop.~4.3) and Korn's inequality~(28), the normalization of paths of metrics (Lemma~4.5), the regularity of the map $g\mapsto dL_{b(g)}(m(g))$ (Lemma~5.2), the convergence for $k\to-1$ (Lemma~5.3) and Theorem~1.1. From~\cite{Dul26} we use the convergence of Dehn fillings, parts of the proof of the convergence of the metrics and the bending laminations on the boundary of the convex core, which is treated in Section~\ref{sec:boundaryconvergence} together with the markings for compressible boundary, the parametrization of $\GF(M)$ by conformal structures and by bending laminations, and the realization and properness results that are quoted there from~\cite{BO04,Lec06b,Lec25}. From~\cite{TomS} we use, for convex co-compact metrics, the minimum principle (Theorem~1.4) and Lemmas~4.2, 4.3 and~6.1. The last of these is proved in~\cite{TomR}. The papers~\cite{TomR,TomS} are preprints of the author. All theorems in this introduction depend on~\cite{DS26}, \cite{Dul26} and~\cite{TomS}. Lemma~6.1 of~\cite{TomS} is used only for the results that involve conformal data and for Theorems~\ref{thm:infmetric} to~\ref{thm:infmixed}, in whose proofs conformal structures are fixed on the approximating manifolds. Theorem~\ref{thm:product}(b), and with it Corollary~\ref{cor:image}, Theorem~\ref{thm:mixed} and Theorem~\ref{thm:product}(a) in the case in which $I$ and $K$ are not empty, and Theorem~\ref{thm:infmixed}(b) and~(c) for $K\neq\emptyset$, depends in an essential way on~\cite[Thm.~5.20]{Dul26} and on the properness of the bending map~\cite[Thm.~1.2]{Lec25}. In the proof of Theorem~\ref{thm:mixed} we also use the convexity of the length functions along Weil--Petersson geodesics~\cite{Wol87}. All statement numbers refer to the versions given in the list of references.

Theorems~\ref{thm:infmetric} to~\ref{thm:infmixed} use, in addition, the tameness theorem~\cite{Ago04,CG06} and the fact that the limit set has measure zero if the domain of discontinuity is not empty~\cite{Can93}, the parametrization of $\mathcal{QC}(g)$ in the form of~\cite[Thm.~2.8]{Dul26}, the density theorem~\cite[Cor.~10.1]{BCM12} for incompressible pieces and the theorem of Anderson and Canary on strong convergence~\cite[Thm.~3.1]{AC00}. For metrics with compressible pieces the density theorem of~\cite{Ohs11,NS12} and the results of~\cite{BBES03} take the place of~\cite[Cor.~10.1]{BCM12}. The ending lamination theorem enters in two ways. It is used in the proof of the density theorems, and it is used directly for the comparison of two metrics in Theorem~\ref{thm:infmetric} and in part~(c) of Theorem~\ref{thm:infmixed}. For compressible pieces the general form is needed, with the exception explained in Section~\ref{sec:infintro}. The proofs of Theorems~\ref{thm:metric} to~\ref{thm:form} given here do not use the tameness theorem, the density theorems or the ending lamination theorem.
\space
\section{Preliminaries}\label{sec:prelim}

\subsection{Strata of geometrically finite metrics}\label{sec:strata}
We use the strong topology on $\GF(M)$, for which convergence means convergence of the holonomies together with geometric convergence, with markings up to isotopy; see~\cite[Sec.~2.2 and 2.11]{Dul26}. A multicurve $P$ is the parabolic locus of some $g\in\GF(M)$ if and only if it is \emph{pinchable}. In particular the curves of $P$ are then not contractible in $M$, no two of them are homotopic in $M$, and none is homotopic into a torus of $\partial\overline M$; see~\cite[Def.~2.5 and Thm.~2.6]{Dul26}. We write $\MP(M)=\GF(M;\emptyset)$ for the metrics without cusps of rank one. If $\overline M$ has no boundary tori, then these are the convex co-compact metrics, and we write $\CC(M)$, or $\CC$.

By the theorem of Ahlfors and Bers and its extensions by Marden, Kra, Maskit and Sullivan, $c\colon\GF(M;P)\to\T(\partial M\setminus P)$ is a homeomorphism; see~\cite[Thms.~2.8 and~5.6]{Dul26}. We use it to define the structure of a complex manifold on $\GF(M;P)$. Its complex dimension is $N=\dim_\C\T(\partial M\setminus P)$, and it is a cell. More generally, the map $c$ is a homeomorphism from $\GF(M)$ onto the union of the strata of the augmented Teichm\"uller space of $\partial M$ that belong to pinchable multicurves~\cite[Thm.~5.6]{Dul26}. If $g_n\to g$ strongly, then the metrics $m(g_n)$ converge to $m(g)$ on $\partial M\setminus P$, where $P$ is the parabolic locus of $g$; see Section~\ref{sec:boundaryconvergence}, where we also explain how the markings are treated if $\partial M$ is compressible. Convergence on $\partial M\setminus P$ means here that the lengths of all closed curves in $\partial M\setminus P$ converge. The lengths of the curves of $P$ converge to zero.

If $g\in\F$, then $M$ is an interval bundle over the surface $\Sigma=C(g)$, which may be non-orientable, has finite area and may have a geodesic boundary. There are no boundary tori. The boundary $\partial\Sigma$ of the compact surface whose interior is homeomorphic to that of $\Sigma$ consists of the curves that correspond to the cusps, which form $P$, and of the geodesic boundary, which we denote by $\gamma$. They are regarded as curves on $\partial M$. The bending lamination is $b'(g)=\pi\gamma$ and $b(g)=\pi(\gamma\cup P)=\pi\,\partial\Sigma$. If $\partial\Sigma\ne\emptyset$, then $\partial M$ is connected, since it is the double of $\Sigma$, or a quotient of it in the non-orientable case. The surface $\partial M\setminus P$ is disconnected if and only if $\Sigma$ is orientable and $\gamma=\emptyset$. In this case it consists of two copies of $\Sigma$, and $M=\Sigma\times\R$.

A lamination $b\in\ML(\partial M)$ is called \emph{realizable} if it has no closed leaf of weight larger than $\pi$ and satisfies the following two conditions. There is $\eta>0$ such that $i(\partial A,b)\ge\eta$ for every essential annulus $A$ (annulus condition), and $i(\partial D,b)>2\pi$ for every essential disc $D$ (disc condition). A properly embedded disc in $\overline M$ is \emph{essential} if its boundary is contained in $\partial M$ and not contractible there, and a properly embedded annulus is \emph{essential} if it is incompressible and not homotopic into $\partial\overline M$ relative to its boundary. By Bonahon, Otal and Lecuire~\cite[Thm.~2.18]{Dul26} the realizable laminations are the laminations $b(g)$ with $g\in\GF(M)\setminus\F$. The closed leaves of weight $\pi$ form the parabolic locus of $g$. Consequently every closed leaf of $b'(g)$ has weight less than $\pi$ if $g\notin\F$. The set of realizable laminations carries the \emph{tubular topology} of Lecuire~\cite[Def.~5.12]{Dul26}: a lamination $\mu$ is close to $b$ if its measure is close to that of $b$ on finitely many arcs that do not meet the leaves of weight $\pi$, and larger than $\pi-\eps$ on short arcs that cross such a leaf once. We use the following theorem.

\begin{theorem}[{\cite[Thm.~5.20 and Lemma~5.17]{Dul26}}]\label{thm:Dular}
The map $b$ is a homeomorphism from $\GF(M)\setminus\F$ onto the set of realizable laminations with the tubular topology. If $b$ is realizable, if the laminations $b_n\in\ML(\partial M)$ converge to $b$ in the tubular topology and if all closed leaves of $b_n$ have weight at most $\pi$, then $b_n$ is realizable for large $n$.
\end{theorem}

The continuity of $b$ is a result of Lecuire~\cite[Thm.~5.14]{Dul26}.

\subsection{Pleated surfaces with cusps}\label{sec:pleated}
Let $S$ be an oriented surface of finite type with $\chi(S)<0$. It may have punctures and several components. By $\T(S)$ we denote the space of hyperbolic metrics of finite area, by $\ML(S)$ the space of measured laminations with compact support, and by $\cR(S)$ the space of conjugacy classes of representations of the fundamental groups of the components in $\PSL_2(\C)$ that send peripheral elements to parabolic ones. The space $\cP(S)$ of complex projective structures of cusp type at the punctures is homeomorphic to $\T(S)\times\ML(S)$ by Thurston's theorem~\cite{KT92}. A pair $(m,b)$ corresponds to the pleated surface with the metric $m$ and the bending lamination $b$. Its holonomy defines a map
\[
\varphi\colon\T(S)\times\ML(S)\to\cR(S),
\]
which is a local homeomorphism, and the holonomy map $\cP(S)\to\cR(S)$ is a local diffeomorphism, which is holomorphic for the standard complex structures; see~\cite[Introduction and Sec.~4]{Bon98}. Bonahon's paper~\cite{Bon98} deals with surfaces of finite type and with arbitrary hyperbolic $3$-manifolds with finitely generated fundamental group, and we use the following results from it.
\begin{enumerate}[label=(B\arabic*)]
\item\label{B1} The map $\varphi$ has a one-sided tangent map everywhere, which is injective. For a maximal compact lamination $\lambda$ that contains the support of $b$, it agrees on $T_m\T(S)$ and on the face of $T_b\ML(S)$ that belongs to $\lambda$ with the differential of the map $\varphi_\lambda$ defined by pleated surfaces with pleating locus in $\lambda$~\cite[Cor.~6 and Prop.~10]{Bon98}.
\item\label{B2} The metric $m$, regarded as a function on $\cP(S)$, is of class $C^1$. The image $\Pi$ of $T_m\T(S)\times0$ under the tangent map of $\varphi$ is a real linear subspace, the image of $0\times T_b\ML(S)$ is $i\Pi$, and $T\cR(S)=\Pi\oplus i\Pi$~\cite[Prop.~12 and its proof]{Bon98}.
\item\label{B3} Thurston's homeomorphism $\T(S)\times\ML(S)\to\cP(S)$ and its inverse have one-sided tangent maps everywhere~\cite[Thm.~3]{Bon98}.
\end{enumerate}
A map $f$ between open sets of vector spaces has the tangent map $T_xf$ at $x$ if $(f(x+sv)-f(x))/s\to T_xf(v)$ for $s\to0^+$, uniformly for $v$ in compact sets. For $\ML(S)$ one uses the piecewise linear charts.

For $g\in\GF(M;P)$ let $Z(g)\in\cP(\partial M\setminus P)$ be the projective structure at infinity.

\begin{lemma}\label{lem:ends}
The coordinates of $Z(g)$ are $m(g)$ and $b'(g)$, also if $g\in\F$. On $\GF(M;P)$ the map $m$ is of class $C^1$, and $b'$ is continuous and has a one-sided tangent map everywhere.
\end{lemma}
\begin{proof}
Let $\Omega_0$ be a component of the domain of discontinuity of the holonomy group and $S'$ the corresponding component of $\partial M\setminus P$. In Thurston's construction~\cite{KT92} the pleated surface of the projective structure on $S'$ is defined by the maximal round discs in the universal covering of $\Omega_0$. They are the lifts of the maximal round discs in $\Omega_0$. The pleated surface consists of the convex hulls, in the planes bounded by the boundary circles of these discs, of the points of the limit set $\Lambda$ on the circles. So only the discs matter whose boundary circle contains at least two points of $\Lambda$. Conversely, every round disc in $\Omega_0$ with this property is maximal, because two different discs, one of which contains the other, have at most one common boundary point. For such a disc the hyperbolic plane bounded by this circle is a support plane of the convex hull of $\Lambda$. All support planes that face $\Omega_0$ are of this kind. So the pleated surface is the boundary component of the convex hull that faces $\Omega_0$. If the convex hull has interior points, this proves the first statement.

Let $g\in\F$, and let $E$ be the plane that contains the convex hull of $\Lambda$. If the core of $g$ has no geodesic boundary, then $\Lambda$ is the boundary circle of $E$, the maximal discs are the two components of its complement, and the two pleated surfaces are the two sides of $E$ without bending. Suppose that the core has the geodesic boundary $\gamma\neq\emptyset$. Then $\Omega_0$ is the complement of $\Lambda$, and the maximal discs are the two open discs bounded by the boundary circle of $E$ and the discs in $\Omega_0$ whose boundary circle meets $\Lambda$ exactly in the endpoints of a lift of a curve of $\gamma$. The discs of the second kind belong to the planes obtained from $E$ by rotations about this lift. The pleated surface therefore consists of the two sides of the convex hull in $E$, which are joined along the lifts of $\gamma$ with the bending angle $\pi$. Its quotient is the double of the core, the metric is $m(g)$, and the bending lamination is $\pi\gamma=b'(g)$.

The map $Z\colon\GF(M;P)\to\cP(\partial M\setminus P)$ is holomorphic, since the holonomy of $Z(g)$ is the restriction of that of $g$ and the holonomy map is a local biholomorphism, and since $Z$ is continuous. For the continuity we note that the metrics near $g$ are quasiconformal deformations of $g$ by normalized maps that depend continuously on the conformal structure, and that these maps, composed with the uniformizations of the domains of discontinuity, define the developing maps. By~\ref{B2} and the first statement, $m$ is of class $C^1$. By Thurston's homeomorphism $b'$ is continuous, and by~\ref{B3} it has a one-sided tangent map.
\end{proof}

If $C(g)$ is not a surface with geodesic boundary, the second statement is also contained in~\cite[Thms.~1 and~2]{Bon98}.

\begin{lemma}\label{lem:splitting}
Let $\rho=\varphi(m,b)$, and let $Au\in T_\rho\cR(S)$ be the image of $(u,0)$ under the tangent map of $\varphi$, for $u\in T_m\T(S)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every $v\in T_\rho\cR(S)$ has a unique decomposition $v=Au+iAt$ with $u,t\in T_m\T(S)$. Here $u=u(v)$ is the derivative of $m$, and $t(v)=-u(iv)$.
\item If $\dot b\in T_b\ML(S)$ is the one-sided derivative of $b$ in the direction $v$, then $iAt(v)$ is the image of $(0,\dot b)$. The map $\mathfrak B\colon\dot b\mapsto t$ is a homeomorphism from $T_b\ML(S)$ onto $T_m\T(S)$. Here $T_b\ML(S)$ is the space of tangent vectors in the piecewise linear charts, which is homeomorphic to a vector space. In particular $t(v)=t(w)$ if and only if $b$ has the same one-sided derivative in the directions $v$ and $w$.
\end{enumerate}
\end{lemma}
\begin{proof}
By~\ref{B1} the image of $(u,\dot b)$ under the tangent map is the sum of the images of $(u,0)$ and $(0,\dot b)$. By~\ref{B2} the first one lies in $\Pi$ and the second one in $i\Pi$, and $A\colon T_m\T(S)\to\Pi$ is an isomorphism. This proves the decomposition and the first statement in~(b). Since $iv=-At+iAu$, we have $u(iv)=-t(v)$. The map $\mathfrak B$ is continuous and injective, because the tangent map of $\varphi$ has these properties, and it is onto by~\ref{B2}. It is positively homogeneous, hence proper, and therefore a homeomorphism.
\end{proof}

We now define the symplectic form $\omega$. On the Teichm\"uller space of a closed surface it is the Weil--Petersson form, normalized such that
\begin{equation}\label{eq:wolpert}
\omega=\sum_adL_a\wedge d\tau_a
\end{equation}
for every pants decomposition with the lengths $L_a$ and the twist parameters $\tau_a$, up to the sign convention for the twist. This is possible by Wolpert's theorem~\cite{Wol83,Wol85}. If $S'$ has punctures, we define $\omega$ on $\T(S')$ by the same formula, where the sum is over the curves of a pants decomposition of $S'$, without the punctures.

This does not depend on the pants decomposition. To see this, we regard $S'$ as a component of $S\setminus P$ for a closed surface $S$ and a multicurve $P$, which is possible, for example, if a one-holed torus is glued to each puncture. For $\eps>0$ consider the metrics in $\T(S)$ for which all curves of $P$ have length $\eps$. On this submanifold the terms in~\eqref{eq:wolpert} with $a\in P$ vanish. So the restriction of $\omega$ is the sum of the forms~\eqref{eq:wolpert} for the components of $S\setminus P$ with boundary curves of length $\eps$. As the restriction does not depend on the pants decompositions of the components, neither does the form~\eqref{eq:wolpert} for $S'$ with boundary curves of length $\eps$. The coordinate changes between the coordinates $(L_a,\tau_a)$ for two pants decompositions of $S'$ are analytic functions of these coordinates and of $\eps$, also at $\eps=0$. Indeed, the matrices of the holonomy, suitably normalized, are analytic functions of $(L_a,\tau_a)$ and $\eps$, since each pair of pants has a boundary curve that is not peripheral in $S'$, and $L_a$ and $\tau_a$ for another decomposition are analytic functions of these matrices, as is explained at the end of the proof of Proposition~\ref{prop:pinching}. For $\eps\to0$ we obtain the assertion for $S'$. The form $\omega$ is non-degenerate. We do not use that it is the Weil--Petersson form of $S'$.

For $b\in\ML(S)$ and $m\in\T(S)$ let $e_b(m)$ be the infinitesimal left earthquake along $b$. With the appropriate sign convention for $\tau_a$ we have $\omega(e_b,\cdot)=dL_b$. If $b$ is a simple closed curve, this follows from~\eqref{eq:wolpert} for a pants decomposition that contains it. The general case follows by continuity, since the weighted multicurves are dense in $\ML(S)$ and $e_b$ and $dL_b$ depend continuously on $b$~\cite{Ker85}. In~\ref{B1} and in the following sections the orientations are chosen as in~\cite[Sec.~4.1]{TomS}, such that bending along $b$ corresponds to $i$ times the left earthquake along $b$.

\begin{lemma}\label{lem:lengthinjective}
For $m\in\T(S)$ the map $b\mapsto dL_b(m)$ from $\ML(S)$ to $T_m^*\T(S)$ is injective.
\end{lemma}
\begin{proof}
At $b_0=0$ the tangent space $T_0\ML(S)$ is $\ML(S)$, and the derivative of the path $s\mapsto\varphi(m,sb)$ at $s=0$ is $iAe_b(m)$. Since the tangent map of $\varphi$ at $(m,0)$ is injective by~\ref{B1}, the map $b\mapsto e_b(m)$ is injective. The form $\omega$ is non-degenerate.
\end{proof}

Let $g\in\GF(M;P)$. The ends of $(M,g)$ that face the components of $\partial M\setminus P$ carry projective structures of cusp type with the coordinates $m(g)$ and $b'(g)$. Hence every $v\in T_g\GF(M;P)$ defines vectors $u(v),t(v)\in T_{m(g)}\T(\partial M\setminus P)$ as in Lemma~\ref{lem:splitting}, and the form
\[
G_g(v,v')=\omega(t(v),u(v'))
\]
is defined, where $\omega$ is the sum of the forms of the components. It depends continuously on $g$, because $m$ is of class $C^1$ and $t(v)=-u(iv)$.

\subsection{Parabolic cohomology}\label{sec:cohomology}
Let $g\in\GF(M;P)$ have the holonomy $\rho$, and let $\Ad$ denote the $\pi_1(M)$-module $\mathfrak{sl}_2(\C)$ defined by the adjoint representation and $\rho$. Let $PH^1(M)\subset H^1(M;\Ad)$ be the space of the classes whose restriction to every cyclic subgroup of $\pi_1(M)$ generated by a parabolic element is zero. For a cyclic group $\langle p\rangle$ with $\rho(p)$ parabolic, $H^1(\langle p\rangle;\Ad)$ is the cokernel of $1-\Ad\rho(p)$. It has dimension one, and a class is zero if and only if the corresponding variation of $\tr\rho(p)$ is zero, where the trace is defined by a local lift to $\mathrm{SL}_2(\C)$.

\begin{lemma}\label{lem:PH}
The tangent space $T_g\GF(M;P)$ is equal to $PH^1(M)$. Its dimension is $N$.
\end{lemma}
\begin{proof}
A tangent vector of $\GF(M;P)$ is a variation of $\rho$ that preserves parabolic elements, and it is trivial only if the variation of the conjugacy class of $\rho$ is trivial, by the theorem of Ahlfors and Bers. So $T_g\GF(M;P)$ is a subspace of $PH^1(M)$ of dimension $N$, and we have to show that $\dim PH^1(M)\le N$. Let $S'_1,\dots,S'_q$ be the components of $\partial M\setminus P$.

We first show that the restriction $PH^1(M)\to\bigoplus_jH^1(S'_j;\Ad)$ is injective. Let $D$ be the covariant derivative of the flat bundle with fibre $\Ad$ over $(M,g)$. It carries a metric that is parallel for the direct sum of the Levi-Civita connection on $TM$ with itself, if $\mathfrak{sl}_2(\C)$ is identified with $T_xM\oplus iT_xM$ at every point $x$, where $T_xM$ is the space of infinitesimal translations and $iT_xM$ that of infinitesimal rotations. Let $z$ be a class with zero restriction to all $S'_j$, and let $\alpha$ be a closed form that represents $z$.

A cusp of rank one is isometric to the quotient $U$ of the horoball $\{(x,y,h):h>1\}$ in the upper half-space by the translation $x\mapsto x+1$, after a rescaling. If $U$ is small enough, then $C(g)\cap U=\{0\le y\le d\}$ for some $d\ge0$. We choose closed neighbourhoods $E_j$ of the ends that face the surfaces $S'_j$ with the following properties: the inclusion of $E_j$ in the component of $M\setminus C(g)$ that faces $S'_j$ is a homotopy equivalence, $M$ is the union of the $E_j$, of the cusps and of a compact set, and the intersection of $\bigcup_jE_j$ with every cusp $U$ of rank one is $U_+\cup U_-$ with $U_+=\{y\ge d+1\}$ and $U_-=\{y\le-1\}$. By assumption there are sections $s_j$ on $E_j$ with $\alpha=Ds_j$, and there is a section $s_U$ on $U$ with $\alpha=Ds_U$. On $U_\pm$ the difference of $s_j$ and $s_U$, where $E_j\supset U_\pm$, is a parallel section $\kappa_\pm$. It is invariant under the translation and hence of the form $\zeta\,\partial_z$ with $\zeta\in\C$ and $z=x+iy$. Let $\chi_+(y)$ be a smooth function that is $1$ for $y\ge d+1$ and $0$ for $y\le d+\frac12$, and let $\chi_-(y)$ be $1$ for $y\le-1$ and $0$ for $y\ge-\frac12$. The two indices are treated separately, also if $U_+$ and $U_-$ belong to the same $E_j$. We define a section $\tilde s$ of the bundle that equals $s_j$ on $E_j$ and $s_U+\chi_+\kappa_++\chi_-\kappa_-$ on $U$, and extend it smoothly to $M$. The form $\alpha'=\alpha-D\tilde s$ is zero on all $E_j$, and on $U$ it is equal to $-d\chi_+\otimes\kappa_+-d\chi_-\otimes\kappa_-$. At height $h$ the form $dy$ has the norm $h$, and the norm of $\partial_z$ is a constant times $1/h$. So $\alpha'$ is bounded on $U$, and it is supported on two strips $\{y_1\le y\le y_2\}$ of finite volume.

At a boundary torus let $p_1,p_2$ generate the fundamental group. After subtracting a coboundary, a cocycle that represents the restriction of $z$ is zero on $p_1$. As $p_1$ and $p_2$ commute, its value on $p_2$ is invariant under $\Ad\rho(p_1)$ and hence a multiple of $\partial_z$. The class is therefore represented on the cusp by the form $\beta\otimes\partial_z$, where $\beta$ is a complex linear combination of $dx$ and $dy$, and after a further modification of $\alpha'$ by the derivative of a section, $\alpha'$ has this form on the cusp. It is bounded, and the cusp has finite volume. We conclude that $\alpha'$ is in $L^2$.

On $1$-forms with values in the flat bundle the Laplacian $\Delta=DD^*+D^*D$ satisfies $\Delta\ge1$. This goes back to Weil and to Matsushima and Murakami~\cite{MM63}; see also~\cite[Sec.~1 and 2]{HK98}. We include the computation. Let $e_1,e_2,e_3$ be a local orthonormal frame, let $\nabla$ be the metric connection described above, and let $R_i$ be the adjoint action of the infinitesimal translation $e_i$. Then $D=\sum_i\eps_i(\nabla_i+R_i)$ and $D^*=\sum_i\iota_i(-\nabla_i+R_i)$, where $\eps_i$ is the exterior multiplication by $e_i$ and $\iota_i$ the interior multiplication. The $R_i$ are symmetric and parallel. Since $\eps_i\iota_j+\iota_j\eps_i=\delta_{ij}$, the mixed terms of $\Delta$ add up to $\sum_i(\nabla_iR_i-R_i\nabla_i)=0$. Hence $\Delta$ is the sum of the non-negative Laplacian of $\nabla$ and of the algebraic operator
\[
\sum_{i,j}(\eps_i\iota_jR_iR_j+\iota_j\eps_iR_jR_i)=\sum_iR_i^2+\sum_{i,j}\eps_i\iota_j[R_i,R_j].
\]
On each of the two copies of $TM$ the operators $[R_i,R_j]$ are infinitesimal rotations and $\sum R_i^2=2$. On $1$-forms with values in $TM$, that is, on endomorphisms of $TM$, the second sum is $-\sum_kX_kY_k$, where $X_k$ and $Y_k$ are the generators of the rotations of the two factors, normalized as spin operators. It has the eigenvalues $2$, $1$ and $-1$ on multiples of the identity, on antisymmetric and on traceless symmetric endomorphisms. So the algebraic operator has the eigenvalues $4$, $3$ and $1$. As $(M,g)$ is complete, $\Delta$ is essentially self-adjoint on forms with compact support, and $\Delta\ge1$ in $L^2$.

Therefore $\alpha'=\Delta\eta$ with $\eta$ in $L^2$. The minimal and the maximal closed extension of $D$ agree, because $(M,g)$ is complete, and so the kernel of $D$ is orthogonal to the range of $D^*$. From $D\alpha'=0$ it therefore follows that $D^*D\eta=0$, and $\alpha'=D(D^*\eta)$. The section $D^*\eta$ is smooth, and the class $z$ is zero.

Now consider the image of $PH^1(M)$ in $\bigoplus_jH^1(S'_j;\Ad)$. It is contained in the direct sum of the parabolic cohomology groups of the $S'_j$. If $S'_j$ has genus $g_{S'_j}$ and $n_j$ punctures, then its parabolic cohomology is a symplectic vector space of dimension $6g_{S'_j}-6+2n_j$ for the cup product and the Killing form~\cite{Gol84}. The sum of these dimensions is $2N$. We claim that the image is isotropic. Truncate $M$ at the cusps. The cup product of the restrictions of two classes to the boundary of the truncated manifold, evaluated on the fundamental class, is zero, since this class is a boundary. The boundary consists of the surfaces $S'_j$, truncated at the punctures, of annuli in the cusps of rank one and of tori. On the annuli both classes are zero, and the contributions are those of the parabolic cohomology groups. On a torus both classes have values in the line spanned by $\partial_z$, which is isotropic for the Killing form, and the contribution is zero. This proves the claim, and $\dim PH^1(M)\le N$.
\end{proof}

\subsection{Convergence of the metrics on the boundary of the convex core}\label{sec:boundaryconvergence}
We prove the convergence of the metrics on the boundary of the convex core for strongly convergent sequences. If $\partial M$ is compressible, then the holonomy does not determine the markings of the boundary surfaces up to isotopy, and the approximate isometries that define the strong convergence have to be used. We consider two cases.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The metrics $g_n\in\GF(M)$ converge strongly to $g\in\GF(M)$. We put $M_n=M$.
\item The manifold $M$ has boundary tori, $g\in\MP(M)$, and $g_n=F_n(g'_n)$ with $g'_n\to g$ in $\MP(M)$, where $F_n\colon\MP(M)\to\CC(M_n)$ is the map defined in Section~\ref{sec:ranktwo} for Dehn fillings $M_n$ along slopes that tend to infinity. Here $\partial M_n=\partial M$. The convergence of the holonomies and the geometric convergence alone would not be sufficient, since they do not change if $g_n$ is pulled back by a twist along an essential disc.
\end{enumerate}
Let $P$ be the parabolic locus of $g$ and $P_n$ that of $g_n$. In case~(ii) both are empty. We show in the proof of Lemma~\ref{lem:retractionclass} that $P_n\subset P$ for large $n$, up to isotopy.

Let $d$ and $d_n$ be the distances from $C(g)$ and from $C(g_n)$, and let $r_n$ be the nearest point retraction of $M_n$ to $C(g_n)$. If $C(g_n)$ is a surface, then $\partial C(g_n)$ denotes the surface formed by its two sides, and for a point $y$ outside of $C(g_n)$ we regard $r_n(y)$ as a point of the side from which the geodesic from $y$ arrives; if the nearest point lies on the geodesic boundary, it is a point of the corresponding curve. The same convention is used for $C(g)$. The map $r_n$ is continuous outside of $C(g_n)$ and does not increase the lengths of curves.

Fix $e\in(0,1)$ and let $D_0$ be the set $\{d\le e\}$ without small open neighbourhoods of all cusps, which is a compact core of $M$. Let $S'$ be a component of $\partial M\setminus P$, and let $B$ be a compact subsurface of the part of the surface $\{d=e\}$ that faces $S'$, such that $B$ does not meet the closed neighbourhoods of the cusps and that the complement of $B$ in $S'$ consists of annuli. Let $D'$ be a compact connected set that contains $D_0$ in its interior. By the definition of the strong topology in case~(i)~\cite[Sec.~2.2 and~2.11]{Dul26} and by~\cite[Cor.~4.4]{Dul26} in case~(ii) there are for large $n$ embeddings $\Phi_n\colon D'\to M_n$ that are isotopic to the inclusion and for which the lifts to $\HH^3$ converge uniformly on compact sets to the inclusion, after a normalization of the holonomies; in particular they change distances on compact sets by an error that tends to zero. The convergence of the lifts is seen as follows. The maps in~\cite{Dul26} are defined on larger compact sets and change distances there by a factor close to $1$ and an additive error that tends to zero. If $r$ is small, then for $y\in D'$ the image of the ball of radius $r$ around $y$ is contractible in $M_n$, and by invariance of domain it contains the ball of radius $\frac r2$ around $\Phi_n(y)$. So the injectivity radius of $M_n$ at $\Phi_n(y)$ is bounded from below, and the lifts of $\Phi_n$ almost preserve the distances of points that are close to each other. After a normalization a subsequence of the lifts converges uniformly on compact sets to a local isometry, that is, to the restriction of an isometry of $\HH^3$, which preserves the orientation. We normalize such that it is the identity. By a theorem of McMullen~\cite[Thm.~4.1]{McM99} the convex cores converge as well, that is, $\Phi_n^{-1}(C(g_n))\to C(g)$ in the Hausdorff topology on $D'$. Hence $d_n\circ\Phi_n\to d$ uniformly on $D'$.

\begin{lemma}\label{lem:retractionclass}
For large $n$ we have $P_n\subset P$ up to isotopy, and the map $r_n\circ\Phi_n\colon B\to\partial C(g_n)$ is homotopic in $\partial C(g_n)$, which is identified with $\partial M\setminus P_n$ by the marking, to the inclusion of $B$.
\end{lemma}
\begin{proof}
By the extension of isotopies there is a homeomorphism $H_n$ of $M_n$ that is the identity near the ends, is isotopic to the identity and agrees with $\Phi_n$ on $D_0$. So the components of the complement of $\Phi_n(\operatorname{int}D_0)$ in $M_n$ that face $\partial M$ form a product $E_n=H_n(\partial M\times[0,\infty))$. In case~(ii) the other components are solid tori. The map $\Phi_n|_B$ is homotopic in $E_n\cup\partial M$ to the inclusion of $B$ in $\partial M=\partial M\times\{\infty\}$.

Choose $\eta>0$ such that the points at distance at most $\eta$ from $D_0$ lie in $D'$. For $x\in B$ let $x'$ be the point with $d(x')=e+\eta$ on the geodesic ray that starts at $x$ and leaves $C(g)$ orthogonally. The segments $[x,x']$ do not meet the interior of $D_0$, and so their images under $\Phi_n$ lie in $E_n$. For large $n$ we have $d_n>0$ on these images, and
\[
d_n(\Phi_n(x'))\ge e+\tfrac\eta2>\sup_{\Phi_n(D_0)}d_n .
\]
Let $\ell_x$ be the geodesic ray that starts at $\Phi_n(x')$ and leaves $C(g_n)$ orthogonally. Since $d_n$ increases along $\ell_x$, this ray does not meet $\Phi_n(D_0)$, and it is contained in $E_n$. The images of the segments and the rays $\ell_x$ define a homotopy in $E_n\cup\partial M$ from $\Phi_n|_B$ to a map $q_n$ from $B$ to the conformal boundary of $M_n$. Since $E_n\cup\partial M$ is a product, $q_n$ and the inclusion are homotopic as maps from $B$ to $\partial M$. On the other hand, $r_n(\Phi_n(x'))$ is the image of $q_n(x)$ under the retraction of the conformal boundary to $\partial C(g_n)$, which is compatible with the markings, and the images of the segments $[x,x']$ under $r_n\circ\Phi_n$ define a homotopy in $\partial C(g_n)$ between $x\mapsto r_n(\Phi_n(x'))$ and $r_n\circ\Phi_n|_B$. So $r_n\circ\Phi_n|_B$ is homotopic in $\partial M$ to the inclusion.

We show that $P_n\subset P$. We take $e=\frac12$ and a surface $B$ for every component $S'$ of $\partial M\setminus P$. By what we have shown, for large $n$ every closed curve on $\partial M\setminus P$ is homotopic in $\partial M$ to a curve that does not meet $P_n$. So $i(c,x)=0$ for every component $c$ of $P_n$ and every closed curve $x$ on $\partial M\setminus P$, including the curves of $P$. Hence $c$ is isotopic to a curve of $P$ or to a curve in some $S'$, and in the second case it is peripheral in $S'$, since otherwise a closed curve on $S'$ would cross it essentially.

If $P_n$ is empty, the lemma is proved. Otherwise the map $r_n\circ\Phi_n|_B$ and the inclusion have images in $\partial M\setminus P_n$ and are injective on the fundamental group of $B$, which is not abelian. The group $\pi_1(\partial M)$, for the component of $\partial M$ that contains $S'$, acts on the tree that is dual to the lift of $P_n$. The two maps define subgroups $G$ and $uGu^{-1}$ that are contained in stabilizers of vertices of this tree. The stabilizers of different vertices have a cyclic intersection. It follows that both maps go to the same component of $\partial M\setminus P_n$, that $u$ belongs to its fundamental group up to the choice of the base points, and that the maps are homotopic in this component.
\end{proof}

\begin{proposition}\label{prop:boundaryconvergence}
In both cases $m(g_n)\to m(g)$ on $\partial M\setminus P$, and the lengths of the curves of $P$ in $m(g_n)$ tend to zero. In case~\textup{(ii)} the bending laminations $b(g_n)$ converge to $b(g)$ in $\ML(\partial M)$.
\end{proposition}
\begin{proof}
It is enough to show that every sequence has a subsequence with these properties. Let $x$ be a closed curve on $S'$ that is not peripheral. We follow its geodesic representative for $m(g)$ on the surface $\{d=e\}$, where at the bending lines the arcs of the normals are added. In this way we obtain a closed curve in the class of $x$ of length at most $\cosh(e)L_x(m(g))+\sinh(e)\,i(x,b'(g))$, and it is contained in a surface $B$ as above. If we divide this curve into finitely many short arcs and replace their images under $\Phi_n$ by geodesic segments with the same endpoints, we obtain a curve in $M_n$ whose length exceeds that of the given curve by an error that tends to zero for $n\to\infty$. We choose the arcs shorter than $\frac e4$. For large $n$ the lifts of the image of an arc and of the corresponding segment lie in a ball of $\HH^3$ of radius $\frac e2$ that does not meet the convex hull, because $d_n\circ\Phi_n\to e$ on $B$. So the new curve is homotopic to the image of the given one outside of $C(g_n)$. Since $r_n$ is continuous outside of $C(g_n)$, its image under $r_n$ is in the class of $x$ by Lemma~\ref{lem:retractionclass}. Since $r_n$ does not increase lengths, we get
\[
\limsup_{n\to\infty}L_x(m(g_n))\le\cosh(e)L_x(m(g))+\sinh(e)\,i(x,b'(g)) .
\]
For $e\to0$ it follows that $\limsup_nL_x(m(g_n))\le L_x(m(g))$. For a curve in $P$ we use instead of the geodesic a horocycle of the surface $\{d=e\}$ whose length is as small as we like, and we find that its length in $m(g_n)$ tends to zero.

If we apply the inequality to finitely many curves that fill $S'$, we see that for a subsequence the metrics $m(g_n)$ converge on $S'$ to a metric $h\in\T(S')$, and $L_x(h)\le L_x(m(g))$ for all closed curves $x$. Both metrics have finite area, and by a theorem of Thurston~\cite[Thm.~3.1]{Thu98} they are equal.

In case~(ii) let $f_n$ and $f$ be the pleated surfaces that are defined by the universal coverings of the components of the boundaries of the convex hulls over a component $S$ of $\partial M$, parametrized by $\HH^2$ with the actions of $\pi_1(S)$ given by $m(g_n)$ and $m(g)$. By Lemma~\ref{lem:retractionclass} the lift of $r_n\circ\Phi_n$ to the universal covering of $B$ has the form $f_n\circ\psi_n$ with an equivariant map $\psi_n$ to $\HH^2$, and the lift of the retraction of $\{d=e\}$ to $\partial C(g)$ has the form $f\circ\psi$ with an equivariant map $\psi$. By~\cite[Cor.~4.4]{Dul26} the maps $\Phi_n$ are in case~(ii) bilipschitz with constants that tend to $1$. Since $r_n$ does not increase the lengths of curves, the maps $\psi_n$ are uniformly Lipschitz, and $f_n$ does not increase distances. For a subsequence we have $\psi_n\to\psi'$ and $f_n\to f'$ locally uniformly, and $f'\circ\psi'=f\circ\psi$. By the proof of~\cite[Prop.~4.9]{Dul26} there is an isometry $A$ of $\HH^2$ with $f'=f\circ A$. So $\psi$ and $A\circ\psi'$ differ by an element $\kappa$ of the group of the covering defined by $f$, which does not depend on the point by continuity: $\psi=\kappa\circ A\circ\psi'$. Both $\psi$ and $\psi'$ are equivariant with respect to the same action of $\pi_1(S)$, since $m(g_n)\to m(g)$. Therefore $\kappa\circ A$ commutes with this action, and it is the identity. Hence $f'=f\circ\kappa^{-1}=f$, and the bending laminations converge by~\cite[Prop.~2.15]{Dul26}.
\end{proof}

\begin{remark}\label{rem:conformalconvergence}
In case~(i) with $g\notin\F$ the convergence of the metrics on $\partial M\setminus P$, and that of the bending laminations on compact arcs in $\partial M\setminus P$, is contained in the proof of~\cite[Prop.~4.1]{Lec08}. The compatibility with the markings also follows from Lemma~\ref{lem:retractionclass}.

The same method applies to the conformal structures at infinity in case~(i). The limit sets converge, and so do the Poincar\'e metrics on compact subsets of the domain of discontinuity. Let $y$ be the closed geodesic on $S'$ for the metric $c(g)$ in the class of a closed curve $x$, or a short horocycle if $x$ is a curve of $P$. A lift of $y$ to the domain of discontinuity is approximated in $C^1$, on a fundamental domain, by curves that are invariant under the corresponding elements of the holonomy group of $g_n$. For large $n$ their projections $y_n$ are homotopic to the images under $q_n$ of a curve in $B$ in the class of $x$, because the lifts of the maps $q_n$ converge uniformly on compact sets. So $y_n$ is in the class of $x$ by the proof of Lemma~\ref{lem:retractionclass}, and its length for $c(g_n)$ converges to that of $y$. Hence $\limsup_nL_x(c(g_n))\le L_x(c(g))$, and as above $c(g_n)\to c(g)$ on $\partial M\setminus P$. This is the continuity of the map $c$ on $\GF(M)$ in Section~\ref{sec:strata}, with markings up to isotopy, also for compressible boundary.
\end{remark}
\space
\section{The quadratic form for convex co-compact metrics}\label{sec:bound}

In this section $\overline M$ has no boundary tori, and we consider convex co-compact metrics.

\subsection{The norm}\label{sec:normcc}
Let $g\in\CC\setminus\F$. A tangent vector $v$ of $\CC$ at $g$ is represented by symmetric $2$-tensors $\dot g$ on neighbourhoods of the convex core, which are defined up to the addition of Lie derivatives $\mathcal L_Xg$. Following~\cite[Def.~4.1]{DS26} we put
\[
\|v\|^2=\inf\int_{C(g)}|\dot g|^2\,dV ,
\]
where the infimum is over all tensors on the interior of $C(g)$ that represent $v$. By~\cite[Prop.~4.3]{DS26} this is a positive definite quadratic form on $T_g\CC$, it is a lower semicontinuous function of $(g,v)$, and on compact subsets of $\CC\setminus\F$ it is bounded from above and from below by multiples of the norm $|\cdot|$ of any fixed Riemannian metric on $\CC$. We denote by $d_{\CC}$ the corresponding distance on $\CC\setminus\F$, that is, the infimum of the lengths of piecewise $C^1$ paths.

\begin{proposition}\label{prop:boundcc}
Let $g\in\CC\setminus\F$. Then $-G_g(v,v)\ge\frac14\|v\|^2$ for all $v\in T_g\CC$.
\end{proposition}

For $k\in(-1,0)$ let $N_k(g)$ be the compact convex domain that contains $C(g)$ and is bounded by the surface $S_k(g)$ of constant curvature $k$, which exists by a theorem of Labourie~\cite{Lab91}. The hyperbolic metric proportional to the metric induced on $S_k(g)$ defines $\I_k(g)\in\T(\partial M)$. The map $\I_k\colon\CC\to\T(\partial M)$ is a diffeomorphism by results of Labourie and Schlenker~\cite{Lab92,Sch06}. We denote the inverse map by $J_k$. Let
\[
V_k^*(h)=V(N_k)-\frac12\int_{S_k}H\,da,\qquad h=\I_k(g),
\]
be the dual volume of $N_k=N_k(g)$ as a function on $\T(\partial M)$, where $B$ is the shape operator of $S_k=S_k(g)$ and $H=\tr B$. For $k\to-1$ the maps $\I_k$ converge to $m$, and
\begin{equation}\label{eq:dVlimit}
dV_k^*(\I_k(g))\to-\tfrac12\,dL_{b(g)}(m(g)),
\end{equation}
in both cases uniformly on compact subsets of $\CC$. This is~\cite[Lemma~5.3]{DS26}, which rests on the results of Mazzoli~\cite{Maz24}. Since the maps $\I_k$ and $m$ are homeomorphisms from $\CC$ onto $\T(\partial M)$~\cite[Thm.~1.1]{DS26}, the inverse maps $J_k$ converge to $m^{-1}$ uniformly on compact sets.

\subsection{Rational laminations}\label{sec:rational}
Let $g_0\in\CC\setminus\F$ have the bending lamination $b(g_0)=\sum_i\theta_ic_i$ with disjoint simple closed curves $c_i$ and $\theta_i\in(0,\pi)$. We put $m_0=m(g_0)$. In this case we determine the limit of the second derivative of $V_k^*$ up to a term with a sign.

\begin{lemma}\label{lem:hessian}
For every $\eta>0$ there are a neighbourhood $U$ of $g_0$ in $\CC\setminus\F$ and $k_1>-1$ with the following property. If $g\in U$, $k\in(-1,k_1)$, $h=\I_k(g)$ and $q\in T_h\T(\partial M)$, then
\begin{equation}\label{eq:hessian}
8\Hess V_k^*(q,q)\ \ge\ \|dJ_k(q)\|^2-4\Hess L_{b(g_0)}(q,q)-\eta|q|^2,
\end{equation}
where the Hessians are those of the Weil--Petersson metric, and $|q|$ is the Weil--Petersson norm.
\end{lemma}
\begin{proof}
\emph{Step 1. The second variation.} Let $\gamma$ be the Weil--Petersson geodesic with $\gamma(0)=h$ and $\dot\gamma(0)=q$. There is a path of hyperbolic metrics $h_t$ on $\partial M$ that represents $\gamma$ and satisfies $\partial_th_t=h_t(\sigma_t\cdot,\cdot)$ with endomorphisms $\sigma_t$ that are self-adjoint, traceless and divergence-free for $h_t$. Its existence is~\cite[Lemma~4.5]{DS26}. We also need that it is unique if $h_0$ is given, and that it depends smoothly on $h_0$ and $q$. This can be seen as follows. Let $\hat h_t$ be a path of hyperbolic metrics that represents $\gamma$, with $\hat h_0=h_0$, which may be chosen smoothly depending on $h_0$ and $q$. We look for isotopies $\psi_t$ with $h_t=\psi_t^*\hat h_t$. If $X_t$ is the vector field that generates $\psi_t$, then $\partial_th_t=\psi_t^*(\partial_t\hat h_t+\mathcal L_{X_t}\hat h_t)$. The condition that the traceless part of $\partial_t\hat h_t+\mathcal L_{X_t}\hat h_t$ is divergence-free is a linear elliptic equation for $X_t$. The operator is $\mathcal D^*\mathcal D$ up to a factor, where $\mathcal DX$ is the traceless part of $\mathcal L_X\hat h_t$. Its kernel consists of the conformal Killing fields and is zero, since the components of $\partial M$ have genus at least two. So there is exactly one solution $X_t$, and it depends smoothly on $\hat h_t$ and $\partial_t\hat h_t$. The trace $f$ of $\partial_t\hat h_t+\mathcal L_{X_t}\hat h_t$ is then zero as well. Indeed, this tensor is a variation through hyperbolic metrics, and if its traceless part is divergence-free, the linearized curvature equation is $\Delta f=2f$ with $\Delta=\operatorname{div}\nabla$, which has only the solution $f=0$. Thus the condition on $h_t$ determines $X_t$, and the isotopies $\psi_t$ are obtained by integration of a vector field that depends smoothly on all data. Let $\sigma=\sigma_0$ and $\dot\sigma=\partial_t\sigma_t|_{t=0}$. The second variation formula of Dular and Schlenker~\cite[Lemma~4.4]{DS26} says that
\begin{equation}\label{eq:second}
8\,(V_k^*\circ\gamma)''(0)=Q-\frac12\int_{S_k}H|\sigma|^2\,da+2\int_{S_k}\tr(\dot\sigma B)\,da ,
\end{equation}
where $Q$ is a sum of non-negative terms, one of which is the integral of $|\dot g|^2$ over $N_k(g)$ for a tensor $\dot g$ that represents $dJ_k(q)$. Hence $Q\ge\|dJ_k(q)\|^2$; see~\cite[(24), (27) and~(35)]{DS26}. The constant factor between $h$ and the induced metric does not affect $\sigma$ and $\dot\sigma$. Since $\gamma$ is a geodesic, the left side of~\eqref{eq:second} is $8\Hess V_k^*(q,q)$.

Suppose that the lemma is false for some $\eta>0$. As both sides of~\eqref{eq:hessian} are homogeneous of degree two, there are $g_j\to g_0$, $k_j\to-1$ and $q_j$ with $|q_j|=1$ for which~\eqref{eq:hessian} does not hold. We have $\I_{k_j}(g_j)\to m_0$ in $\T(\partial M)$. We represent $\I_{k_j}(g_j)$ and $m_0$ by hyperbolic metrics $h_j$ and $h_\infty$ on $\partial M$ such that $h_j\to h_\infty$ smoothly. After passing to a subsequence, $q_j\to q$, and the corresponding endomorphisms $\sigma_j$ and $\dot\sigma_j$ converge smoothly to those of $q$, which we call $\sigma$ and $\dot\sigma$. Let
\[
i_j\colon(\partial M,|k_j|^{-1}h_j)\to S_{k_j}(g_j)
\]
be the isometries that are compatible with the markings. We denote by $B_j$, $H_j$ and $da_j$ the shape operators, the mean curvatures and the area elements, regarded as objects on $\partial M$.

\emph{Step 2. Convergence of the surfaces.} We claim that the maps $i_j$ converge uniformly to the isometry $i\colon(\partial M,h_\infty)\to\partial C(g_0)$ that is compatible with the markings. Here the metrics $g_j$ are represented on a fixed neighbourhood of the convex core by metrics that converge smoothly.

Let $S$ be a component of $\partial M$. The image of $\pi_1(S)$ in $\pi_1(M)$ is not elementary. Otherwise the corresponding covering of $M$ would be a ball or the interior of a solid torus, since there are no parabolic elements, and $S$ would lift to a boundary component of a compact core of it and have genus at most one. As the holonomies converge and the maps $i_j$ are uniformly Lipschitz, the lifts of $i_j$ to the universal covering of $S$ map a base point to a bounded set. By the theorem of Arzel\`a and Ascoli, a subsequence of the lifts converges locally uniformly. The limit descends to a map $i\colon(\partial M,h_\infty)\to\partial C(g_0)$ that does not increase lengths.

If the boundary of $M$ is compressible, then the equivariance does not imply that $i$ is compatible with the markings, and we give an argument. Fix $\kappa\in(-1,0)$. The surfaces $S_\kappa(g_j)$ converge smoothly to $S_\kappa(g_0)$, together with their markings. For large $j$ let $r_j\colon S_\kappa(g_j)\to S_{k_j}(g_j)$ be the nearest point retraction onto the boundary of $N_{k_j}(g_j)$. It is compatible with the markings and does not increase lengths. As the convex sets $N_{k_j}(g_j)$ converge to $C(g_0)$, the maps $r_j$ converge to the retraction $r_0\colon S_\kappa(g_0)\to\partial C(g_0)$. The maps $\phi_j=i_j^{-1}\circ r_j$ are uniformly Lipschitz and belong to the homotopy class defined by the markings. A subsequence converges to a map $\phi$ in the same class, and $i\circ\phi=r_0$. Since $\phi$ and $r_0$ are compatible with the markings, so is $i$.

The surfaces $(\partial M,h_\infty)$ and $\partial C(g_0)$ are isometric by an isometry in the class of the marking, and $i$ belongs to this class and does not increase lengths. So $i$ maps every closed geodesic to a closed curve that is homotopic to the corresponding closed geodesic and not longer, hence to this geodesic, up to a translation along it. In the universal covering two axes that cross each other are mapped to the corresponding axes, and the intersection point is mapped to the intersection point. As these points are dense, $i$ is the isometry. Every subsequence of $(i_j)$ has a subsequence that converges to $i$, and the claim follows. The map $i$ is a homeomorphism onto the embedded surface $\partial C(g_0)$, because $g_0\notin\F$.

\emph{Step 3. The shape operators.} We show that, as measures on $\partial M$ with values in the endomorphisms,
\begin{equation}\label{eq:shape}
B_j\,da_j\ \to\ \sum_i\theta_i\,\nu\otimes\nu\,dl|_{c_i}
\end{equation}
weakly, where $c_i$ also denotes the geodesic for $h_\infty$, $\nu$ is its unit normal vector and $dl$ its length element.

In the universal covering the convex sets defined by $N_{k_j}(g_j)$ converge locally to the convex hull of the limit set of $g_0$. The mean curvature measures of convex sets are locally determined and depend continuously on the convex set for the weak topology; see~\cite{Koh91} and~\cite[Thm.~3]{Ver19}. The boundary of the convex hull consists of pieces of planes that meet along the lifts of the geodesics $i(c_i)$ with the exterior angles $\theta_i$, and its mean curvature measure is $\theta_i\,dl$ on these lifts and zero elsewhere. Since the $i_j$ are homeomorphisms that converge uniformly to a homeomorphism, $H_j\,da_j\to\sum_i\theta_i\,dl|_{c_i}$ weakly on $\partial M$.

The operators $P_j=H_j\id-B_j$, which are not to be confused with the parabolic locus, are divergence-free by the Codazzi equation. Since $B_j\ge0$, we have $P_j\ge0$ and $|P_j|\le H_j$. After passing to a subsequence, $P_j\,da_j$ converges weakly to a measure $\mu$ with values in the symmetric endomorphisms, which is supported on $\bigcup_ic_i$. For a smooth vector field $X$ on $\partial M$ the integrals of $\langle P_j,\nabla X\rangle$, formed with the Levi-Civita connection of $h_j$, are zero. These connections converge smoothly, and it follows that $\int\langle\nabla X,d\mu\rangle=0$. Near $c_i$ let $s$ be the signed distance from $c_i$, let $\nu=\nabla s$, and let $f$ be a function with support in a small neighbourhood of $c_i$. For $X=fs\nu$ we have $\nabla X=f\,\nu\otimes\nu$ on $c_i$, and hence $\int f\,d\mu_{\nu\nu}=0$. So the component $\mu_{\nu\nu}$ is zero. Let $\tau$ be a unit vector field orthogonal to $\nu$. Since $(P_j)_{\nu\nu}=(B_j)_{\tau\tau}$, up to terms that tend to zero uniformly relative to $H_j$, the measures $(B_j)_{\tau\tau}\,da_j$ converge to zero near $c_i$. As $B_j$ is non-negative, $|(B_j)_{\tau\nu}|\le(B_j)_{\tau\tau}^{1/2}(B_j)_{\nu\nu}^{1/2}$, and by the Cauchy--Schwarz inequality $(B_j)_{\tau\nu}\,da_j\to0$. Finally $(B_j)_{\nu\nu}\,da_j$ has the same limit as $H_j\,da_j$. This proves~\eqref{eq:shape}.

\emph{Step 4. The limit of the second variation.} On $c_i$ let $a=\sigma_{\tau\tau}=-\sigma_{\nu\nu}$ and $\beta=\sigma_{\tau\nu}$, so that $|\sigma|^2=2(a^2+\beta^2)$. Since $\tr\sigma_t=0$ for all $t$, we have $\tr\dot\sigma=0$ and $\dot\sigma_{\nu\nu}=-\dot\sigma_{\tau\tau}$ for the endomorphism $\dot\sigma$. By~\eqref{eq:shape} the two integrals in~\eqref{eq:second} satisfy
\begin{equation}\label{eq:limitterms}
-\frac12\int H_j|\sigma_j|^2\,da_j+2\int\tr(\dot\sigma_jB_j)\,da_j\ \to\ -\sum_i\theta_i\int_{c_i}(a^2+\beta^2+2\dot\sigma_{\tau\tau})\,dl .
\end{equation}

We compare this with the second derivative of the length of $c_i$ along the limit path $h_t$ with $h_0=h_\infty$. We have $\partial_th_t(\tau,\tau)=a$ and $\partial_t^2h_t(\tau,\tau)=|\sigma\tau|^2+\dot\sigma_{\tau\tau}=a^2+\beta^2+\dot\sigma_{\tau\tau}$ at $t=0$. The second derivative of the length of the fixed curve $c_i$ is therefore
\[
\int_{c_i}\Bigl(\tfrac12(a^2+\beta^2+\dot\sigma_{\tau\tau})-\tfrac14a^2\Bigr)dl=\int_{c_i}\Bigl(\tfrac14a^2+\tfrac12\beta^2+\tfrac12\dot\sigma_{\tau\tau}\Bigr)dl .
\]
The geodesic for $h_t$ in the class of $c_i$ is obtained from $c_i$ by a normal displacement $ty\nu+O(t^2)$, up to a reparametrization. The second derivative of the length with respect to a normal displacement $y$ in the metric $h_\infty$ of curvature $-1$ is $\int(y'^2+y^2)\,dl$. The mixed second derivative of the length in the direction of the variation of the metric and of the displacement $y$ is
\[
\int_{c_i}\Bigl(\tfrac12y\,(\nabla_\nu\sigma)_{\tau\tau}+y'\beta\Bigr)dl .
\]
The first term is the derivative of $\frac12\sigma(\tau,\tau)$ in the direction $\nu$, and the second one comes from the change of the tangent vector by $y'\nu$. A symmetric traceless tensor in dimension two that is divergence-free satisfies the Codazzi equation. Thus $(\nabla_\nu\sigma)_{\tau\tau}=(\nabla_\tau\sigma)_{\nu\tau}=\beta'$, and after an integration by parts the mixed derivative is $\frac12\int y'\beta\,dl$. The length $\ell_i(t)$ of the geodesic in the class of $c_i$ is the minimum over the closed curves near $c_i$, and we obtain
\begin{equation}\label{eq:lengthsecond}
\ell_i''(0)=\int_{c_i}\Bigl(\tfrac14a^2+\tfrac12\beta^2+\tfrac12\dot\sigma_{\tau\tau}\Bigr)dl-E_i,\qquad -E_i=\min_y\int_{c_i}\bigl(y'^2+y^2+y'\beta\bigr)dl .
\end{equation}
From $y'^2+y'\beta\ge-\frac14\beta^2$ it follows that
\[
E_i\le\frac14\int_{c_i}\beta^2\,dl .
\]
The path $t\mapsto h_t$ represents a Weil--Petersson geodesic, and hence $\Hess L_{b(g_0)}(q,q)=\sum_i\theta_i\ell_i''(0)$. With~\eqref{eq:lengthsecond} the right side of~\eqref{eq:limitterms} is equal to
\[
-4\Hess L_{b(g_0)}(q,q)+\sum_i\theta_i\Bigl(\int_{c_i}\beta^2\,dl-4E_i\Bigr)\ \ge\ -4\Hess L_{b(g_0)}(q,q).
\]
By~\eqref{eq:second} we conclude that
\[
\liminf_{j\to\infty}\bigl(8\Hess V_{k_j}^*(q_j,q_j)-\|dJ_{k_j}(q_j)\|^2+4\Hess L_{b(g_0)}(q_j,q_j)\bigr)\ge0 .
\]
This contradicts the choice of $g_j$, $k_j$ and $q_j$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:boundcc}}\label{sec:proofcc}
The map $b\colon\CC\setminus\F\to\ML(\partial M)$ is continuous and injective by~\cite[Thm.~2.22]{Dul26}. Both spaces are manifolds of the same dimension, and by invariance of domain $b$ is an open map. The weighted multicurves are dense in $\ML(\partial M)$, and therefore the metrics whose bending laminations are weighted multicurves are dense in $\CC\setminus\F$. The form $G_g$ is continuous in $g$ and the norm is lower semicontinuous. If the inequality holds for metrics $g_j\to g$ and vectors $v_j\to v$, then it holds for $g$ and $v$. It is thus enough to consider $g_0$ as in Section~\ref{sec:rational}. The weights are smaller than $\pi$, since $g_0\notin\F$ has no cusps.

Let $v\in T_{g_0}\CC$, and let $g_s$, $0\le s\le s_0$, be a smooth path in $\CC$ with $g_s=g_0$ for $s=0$ and with the velocity $v$ there. Let $\eta>0$, and let $U$ and $k_1$ be as in Lemma~\ref{lem:hessian}. For small $s$ and $k$ close to $-1$ let $\gamma_k\colon[0,1]\to\T(\partial M)$ be the Weil--Petersson geodesic from $\I_k(g_0)$ to $\I_k(g_s)$. As $J_k\to m^{-1}$ uniformly on compact sets, the path $J_k\circ\gamma_k$ stays in $U$ if $s$ is small and $k$ is close to $-1$, where the bound for $k$ may depend on $s$. It joins $g_0$ to $g_s$ in $\CC\setminus\F$, so that
\[
\int_0^1\|dJ_k(\dot\gamma_k)\|^2\,dr\ \ge\ d_{\CC}(g_0,g_s)^2 .
\]
We integrate~\eqref{eq:hessian} for $q=\dot\gamma_k(r)$ over $r\in[0,1]$, and let $k\to-1$ for fixed $s$. By~\eqref{eq:dVlimit}, and since the geodesics $\gamma_k$ converge to the geodesic $\gamma$ from $m_0$ to $m(g_s)$ together with their derivatives, we obtain
\begin{equation}\label{eq:integrated}
\begin{aligned}
-4\bigl(dL_{b(g_s)}(\dot\gamma(1))-dL_{b(g_0)}(\dot\gamma(0))\bigr)\ \ge\ {}&d_{\CC}(g_0,g_s)^2-4\int_0^1\Hess L_{b(g_0)}(\dot\gamma,\dot\gamma)\,dr\\
&-\eta\,d_{\mathrm{WP}}(m_0,m(g_s))^2 .
\end{aligned}
\end{equation}

The map $\Theta\colon\CC\to T^*\T(\partial M)$, $\Theta(g)=dL_{b(g)}(m(g))$, is of class $C^1$ by~\cite[Lemma~5.2]{DS26}, which is based on~\cite[Lemma~1.1]{KS09}. By the proof of~\cite[Lemma~4.3]{TomS} the difference of $\Theta$ and of the map $g\mapsto dL_{b(g_0)}(m(g))$ has the derivative $\omega(t(v),\cdot)$ at $g_0$ in the direction $v$. The covariant derivative of the second map is $\Hess L_{b(g_0)}(u,\cdot)$ with $u=u(v)$. So the covariant derivative of $\Theta$ in the direction $v$ is
\[
\Hess L_{b(g_0)}(u,\cdot)+\omega(t(v),\cdot).
\]
We have $\dot\gamma(0)=su+o(s)$, also if $u=0$, and $\dot\gamma(1)$ is obtained from $\dot\gamma(0)$ by parallel transport along $\gamma$. The bracket on the left side of~\eqref{eq:integrated} is therefore
\[
s^2\bigl(\Hess L_{b(g_0)}(u,u)+\omega(t(v),u)\bigr)+o(s^2),
\]
and the integral on the right side is $s^2\Hess L_{b(g_0)}(u,u)+o(s^2)$. After division by $s^2$ the Hessians cancel, and for $s\to0$ we get
\begin{equation}\label{eq:almost}
-4G_{g_0}(v,v)\ \ge\ \liminf_{s\to0}\frac{d_{\CC}(g_0,g_s)^2}{s^2}-\eta|u|^2 .
\end{equation}

It remains to show that the lower limit of $d_{\CC}(g_0,g_s)/s$ is at least $\|v\|$. We work in a chart around $g_0$ and identify the tangent spaces. Let $\delta>0$. By the lower semicontinuity of the norm and the compactness of the unit sphere there is a neighbourhood $U'$ of $g_0$ such that $\|w\|_g\ge\|w\|_{g_0}-\delta|w|$ for all $g\in U'$ and all $w$, and there is a constant $c_0$ that does not depend on $\delta$ with $|w|\le c_0\|w\|_g$. Hence $\|w\|_{g_0}\le(1+c_0\delta)\|w\|_g$, and a path in $U'$ from $g_0$ to $g_s$ has at least the length $(1+c_0\delta)^{-1}\|g_s-g_0\|_{g_0}$. A path from $g_0$ that leaves $U'$ has a length that is bounded from below by a positive constant. It follows that the lower limit is at least $(1+c_0\delta)^{-1}\|v\|$ for every $\delta>0$. With~\eqref{eq:almost} we have $-4G_{g_0}(v,v)\ge\|v\|^2-\eta|u|^2$ for every $\eta>0$, which proves the proposition.\qed

\begin{remark}\label{rem:rigiditycc}
If $u(v)=0$ or $t(v)=0$, then $G_g(v,v)=0$ and hence $v=0$. For $u(v)=0$ this is the infinitesimal rigidity theorem of Dular and Schlenker~\cite[Thm.~1.2]{DS26}. The proposition also shows that $G_g$ is definite, which was derived in~\cite[Prop.~4.4]{TomS} from this theorem and from the minimum principle.
\end{remark}
\space
\section{Shear-bend coordinates near a cusp}\label{sec:shear}

Bonahon~\cite{Bon96} describes representations by complex transverse cocycles of a maximal lamination. For surfaces with punctures~\cite[Sec.~12.3]{Bon96} these coordinates parametrize representations that send peripheral elements to parabolic ones. We need them also for representations in a neighbourhood for which the peripheral elements may become loxodromic. In this section we prove the statements that are needed.

\subsection{Laminations and cocycles}\label{sec:cocycles}
Let $S'$ be a connected oriented surface of finite type with $\chi(S')<0$, genus $g_{S'}$ and $n$ punctures. Suppose first that $S'$ is not a sphere with three punctures. Let $\lambda^c$ be a maximal compact lamination on $S'$. The components of $S'\setminus\lambda^c$ are ideal triangles and annuli around the punctures whose boundary consists of one geodesic with one spike~\cite[Sec.~2]{Bon98}. For every puncture $c$ we add a leaf $l_c$ in this annulus that goes from the spike to the cusp. If the annulus is cut along $l_c$, it becomes an ideal triangle. The resulting lamination is denoted by $\lambda$. If $S'$ is a sphere with three punctures, then it contains no non-empty compact lamination without peripheral leaves, and $\ML(S')=0$. We put $\lambda^c=\emptyset$ and let $\lambda$ consist of three disjoint leaves that join the punctures pairwise. In all cases the components of $S'\setminus\lambda$ are ideal triangles. Their lifts to the universal covering are called \emph{plaques}.

A transverse cocycle $\alpha\in\cH(\lambda;\C)$ assigns to any two plaques $R$ and $Q$ a complex number $\alpha(R,Q)$, invariantly under $\pi_1(S')$ and additively, that is, $\alpha(R,Q)=\alpha(R,R')+\alpha(R',Q)$ if $R'$ separates $R$ from $Q$, and $\alpha(R,Q)=\alpha(Q,R)$. For a puncture $c$ let $\res_c(\alpha)$ be the sum of the weights of the ends of leaves of $\lambda$ that go to $c$. If $\lambda^c\ne\emptyset$, this is the weight of $l_c$. Let $\cH_0\subset\cH(\lambda;\C)$ be the space of the cocycles with $\res_c(\alpha)=0$ for all punctures $c$. If $\lambda^c\neq\emptyset$, we have $\cH_0=\cH(\lambda^c;\C)$.

\begin{lemma}\label{lem:dimension}
The complex dimensions of $\cH(\lambda;\C)$ and $\cH_0$ are $6g_{S'}-6+3n$ and $6g_{S'}-6+2n$.
\end{lemma}
\begin{proof}
For the sphere with three punctures the weights of the three leaves are arbitrary, and they are determined by the three residues. Suppose that $\lambda^c\ne\emptyset$. Transverse cocycles correspond to the weights on the edges of a trivalent train track that carries $\lambda$ and has as complementary regions one triangle for each of the $2|\chi(S')|$ ideal triangles. Here $n$ edges, one for each leaf $l_c$, go to the punctures. The triangles have $6|\chi(S')|$ vertices. Every switch of the train track contributes one vertex, and in addition the end of every annulus that is cut along $l_c$ contributes a vertex at the puncture. So there are $v=6|\chi(S')|-n$ switches, and $\frac12(3v+n)$ edges, because an edge to a puncture has only one end at a switch. There is one linear relation for every switch. We show that these relations are linearly independent. In a linear relation between them, the coefficients at the two ends of an edge are equal up to a sign that is determined by the side of the switch at which the edge arrives, and the train track is connected. Therefore all coefficients vanish if one of them does. The coefficient at the switch of an edge that goes to a puncture is zero. If there are no punctures, a relation with non-zero coefficients would define an orientation of the train track, which does not exist because of the triangles. The dimension of $\cH(\lambda;\C)$ is thus $\frac12(3v+n)-v=\frac12(v+n)=3|\chi(S')|=6g_{S'}-6+3n$. Now consider the train track without the edges to the punctures, which carries $\lambda^c$. Its complementary regions are $2|\chi(S')|-n$ triangles and $n$ annuli with one spike, and it has $v'=6|\chi(S')|-2n$ switches and $\frac32v'$ edges. It is connected, and it is not orientable: along the boundary of a triangle, and also along the boundary of an annulus with one spike, a continuous orientation would arrive at a spike on one side and leave it on the other one. If $S'$ is a sphere with four punctures, there are only regions of the second kind. So the relations are independent, and the dimension of $\cH(\lambda^c;\C)$ is $\frac12v'=3|\chi(S')|-n=6g_{S'}-6+2n$. This also follows from the local diffeomorphism $\varphi_\lambda$ in~\cite[Sec.~2]{Bon98}.
\end{proof}

If $S'$ is a component of $\partial M\setminus P$, or more generally of $S\setminus P$ for a closed surface $S$ and a multicurve $P$, we complete the laminations $\lambda$ of all components of $S\setminus P$ to a maximal lamination $\hat\lambda$ of $S$. It consists of $P$ and of the leaves of the laminations $\lambda$, where the ends that go to a cusp are replaced by ends that spiral around the corresponding curve of $P$, in an arbitrarily chosen direction. A cocycle of $\hat\lambda$ defines cocycles of the laminations $\lambda$ by restriction to plaques that can be joined without crossing $P$.

\subsection{Deformations}\label{sec:deformations}
For a geodesic $l$ in $\HH^3$ with an orientation and $a\in\C$ let $T_l^a$ be the isometry that preserves $l$ and has the complex translation length $a$, that is, a translation by $\re a$ composed with a rotation by the angle $\im a$. Let $m_0\in\T(S')$, and realize $\lambda$ by geodesics of $m_0$. We regard the universal covering $\HH^2$ of $(S',m_0)$ as a plane in $\HH^3$ and denote by $\rho_{m_0}\colon\pi_1(S')\to\PSL_2(\C)$ the holonomy. Let $R$ and $Q$ be plaques and $k$ a geodesic arc from a point of $R$ to a point of $Q$. For $\alpha\in\cH(\lambda;\C)$ let
\begin{equation}\label{eq:product}
E_{RQ}(\alpha)=\Bigl[\prod_{R'}T_{l'(R')}^{\alpha(R,R')}\,T_{l''(R')}^{-\alpha(R,R')}\Bigr]\,T_{l'(Q)}^{\alpha(R,Q)},
\end{equation}
where $R'$ runs through the plaques that separate $R$ from $Q$, in their order along $k$, and $l'(R')$ and $l''(R')$ are the sides of $R'$ that face $R$ and $Q$. The geodesics are oriented to the left as seen from $R$. For $Q=R$ we put $E_{RR}=1$. The product is in general infinite and is understood as the limit over the finite sets of plaques $R'$, ordered by inclusion.

We fix a trivalent train track that carries $\lambda$, with one complementary triangle for every component of $S'\setminus\lambda$ as in the proof of Lemma~\ref{lem:dimension}, and lift it to $\HH^2$. The arc $k$ can be deformed, without changing the way in which it crosses the leaves, such that it crosses finitely many edges of the lifted track along transverse arcs. Let $R'$ be a plaque that separates $R$ from $Q$. The sides $l'(R')$ and $l''(R')$ have a common ideal vertex, and on the other side of $k$ they diverge. Suppose that $R'$ crosses $k$ within an edge of the track. Starting from this edge $e_0$, the two sides follow the same edges $e_0,e_1,\dots,e_r$ in the direction in which they diverge, and they separate at the end of $e_r$. The number $r(R')=r$ is called the \emph{divergence radius} of $R'$ with respect to $k$. For the finitely many plaques $R'$ whose complementary triangle is crossed by $k$ we put $r(R')=0$. This is a variant of the divergence radius in~\cite[Sec.~1]{Bon96}, where the returns to $k$ are counted, and the following lemma corresponds to~\cite[Lemmas~4--6]{Bon96}. We give a proof, since the dependence of the constants is important. Let $|\alpha|$ be the maximum of the absolute values of the weights that $\alpha$ assigns to the edges of the track.

\begin{lemma}\label{lem:radius}
There are constants $C,\kappa>0$ with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The distance between $l'(R')$ and $l''(R')$ near $k$ is at most $Ce^{-\kappa r(R')}$.
\item The number of the plaques $R'$ with $r(R')=r$ is at most $C$ for every $r$.
\item For $\alpha\in\cH(\lambda;\C)$
\begin{equation}\label{eq:growth}
|\alpha(R,R')|\le C|\alpha|+r(R')|\alpha|,\qquad|\re\alpha(R,R')|\le C|\re\alpha|+r(R')|\re\alpha| .
\end{equation}
\end{enumerate}
The constant $\kappa$ depends only on $m_0$ and the track, and $C$ depends also on $k$.
\end{lemma}
\begin{proof}
(a) On one side of $k$ the two geodesics are asymptotic. On the other side they follow the same $r=r(R')$ edges. The lengths of the edges, measured along leaves of $\lambda$, are bounded from below by a positive constant, except that an edge that goes to a puncture is a ray. So the two geodesics have a bounded distance from each other over a length of at least a constant times $r$ on this side. In the hyperbolic plane this implies~(a).

(b) A plaque $R'$ with $r(R')=r\geq1$ crosses $k$ in one of its three spikes. The surface $S'$ contains $2|\chi(S')|$ triangles, which have $6|\chi(S')|$ spikes. The sides of a given spike of a triangle follow a sequence of edges of the track in $S'$, and $R'$ crosses $k$ in the edge of this sequence with the number $r+1$, counted from the end of the spike at the triangle. The projection of $k$ to $S'$ crosses every edge at most a certain number of times. This proves~(b).

(c) We say that a leaf in the edge $e_i$ lies on the left if it is on the side of $R'$ on which $R$ lies. Let $R_i$ be the plaque that belongs to the complementary triangle that is adjacent to $e_i$ on the left, and let $w_i=\alpha(R_i,R')$ be the weight of the leaves in $e_i$ on the left of $R'$. At the switch between $e_i$ and $e_{i+1}$, for $i<r$, there is one further edge $f_i$. If it is on the right, then $w_{i+1}=w_i$. If it is on the left and joins $e_i$ in $e_{i+1}$, then $w_{i+1}=w_i+\alpha(f_i)$, and if it is on the left and branches off from $e_i$, then $w_{i+1}=w_i-\alpha(f_i)$. This follows from the additivity of $\alpha$, applied to an arc that crosses the two edges close to the switch and the plaque with a spike there. At the end of $e_r$ the two sides of $R'$ separate, the spike at this switch belongs to $R'$, and $w_r$ is the weight of the edge into which the leaves on the left continue. It follows that
\[
|\alpha(R_0,R')|=|w_0|\le(r+1)|\alpha| .
\]
The plaque $R_0$ is one of the finitely many plaques whose complementary triangles are crossed by $k$, or $R$ itself, and $\alpha(R,R_0)$ is the sum of the weights of the edges that $k$ crosses between them, up to the parts at the ends of $k$, which are fixed. This proves the first inequality. The second one is the first one for the cocycle $\re\alpha$.
\end{proof}

After an enlargement of $C$ we may write the right sides of~\eqref{eq:growth} as $C(1+r(R'))|\alpha|$ and $C(1+r(R'))|\re\alpha|$. The coefficient of $r(R')$ is equal to $|\re\alpha|$ in the second case and does not depend on $k$. In the following estimates, $C\delta r$ in an exponent stands for a multiple of $\delta r$ with a factor that does not depend on $k$.

\begin{lemma}\label{lem:deformation}
There is $\delta>0$ such that for $\alpha\in\cH(\lambda;\C)$ with $|\re\alpha|<\delta$ and for all plaques $R$ and $Q$ the product~\eqref{eq:product} converges, locally uniformly in $\alpha$. It is a holomorphic function of $\alpha$.
\end{lemma}
\begin{proof}
The factor of $R'$ in~\eqref{eq:product} is
\[
1+\bigl(T_{l'}^a-T_{l''}^a\bigr)T_{l''}^{-a},\qquad a=\alpha(R,R'),\quad l'=l'(R'),\ l''=l''(R').
\]
The geodesics $l'$ and $l''$ meet a fixed compact set, and the matrices $T_l^{a}$ depend on $\im a$ periodically. The norm of $T_{l'}^a-T_{l''}^a$ is therefore at most a constant times $e^{|\re a|}$ times the distance between $l'$ and $l''$ near $k$. By~\eqref{eq:growth} the factor differs from $1$ by at most
\[
C'\exp\bigl(-\kappa r(R')+C(1+r(R'))\delta\bigr),
\]
after a change of the constants. If $\delta$ is small, the exponent is at most $-\frac12\kappa r(R')+C\delta$, and the sum of these numbers over all $R'$ is finite. Hence the product converges absolutely and uniformly for $|\re\alpha|<\delta$ and $\im\alpha$ in a compact set. The finite products are holomorphic, and so is the limit.
\end{proof}

Let $b\in\ML(S')$ have its support in $\lambda^c$, and let $\alpha_r\in\cH(\lambda;\R)$ be small. Suppose that $\sigma_0+\alpha_r$ is the shear cocycle of a hyperbolic structure $m$ on $S'$, where $\sigma_0$ is the shear cocycle of $m_0$. Here we admit structures for which an end is not a cusp but the neighbourhood of a geodesic boundary curve, from which the boundary curve is removed, and the ends of leaves that go to this end spiral around the boundary curve in a given direction. We call such a structure with the choice of a direction for each geodesic boundary curve an \emph{enhanced} structure. Let $f\colon\HH^2\to\HH^3$ be the pleated surface with the metric $m$ and the bending cocycle $b$, equivariant with respect to $\rho$. For $b=0$ it is totally geodesic. For every plaque $R$ let $A_R\in\PSL_2(\C)$ be the element that maps the ideal triangle $R\subset\HH^2\subset\HH^3$ of $m_0$ to the ideal triangle $f(R)$, with the same marking of the vertices.

\begin{lemma}\label{lem:comparison}
Let $b\in\ML(S')$ have its support in $\lambda^c$. If the enhanced structure $m$ is sufficiently close to $m_0$, then $A_R^{-1}A_Q=E_{RQ}(\alpha)$ for $\alpha=\alpha_r+ib$ and all plaques $R$ and $Q$.
\end{lemma}
\begin{proof}
We may assume that $A_R=1$. Let $k$ be the arc from $R$ to $Q$ considered above, and for a positive integer $r$ let $R=R_0,R_1,\dots,R_p=Q$ be $R$, $Q$ and the plaques between them of divergence radius at most $r$, in their order along $k$. Then $p\le C(1+r)$ by Lemma~\ref{lem:radius}(b). Let $s_j$ be the side of $R_j$ that faces $Q$ and $l_j=l'(R_{j+1})$ the side of $R_{j+1}$ that faces $R$. The leaves of $\lambda$ that cross $k$ between $R_{j}$ and $R_{j+1}$, including $s_j$ and $l_j$, follow the same path of the train track over $r$ edges on both sides of $k$. Otherwise two of these leaves would be separated by the spike of a plaque at a switch on this path, and this plaque would cross $k$ between $R_j$ and $R_{j+1}$ and have a divergence radius less than $r$. As in Lemma~\ref{lem:radius}(a), they are therefore $Ce^{-\kappa r}$-close to each other near $k$, for $m_0$ as well as in the image of $f$. The constants $C$ and $\kappa$ can be chosen uniformly for all $m$ close to $m_0$. We put
\[
a_j=\alpha(R_j,R_{j+1}),\qquad\beta_j=\alpha(R,R_j),\qquad X_j=A_{R_j},
\]
so that $\beta_0=0$ and $a_j=\beta_{j+1}-\beta_j$. The elements $X_j$ are in general not bounded for $r\to\infty$, and we have to control their growth.

\emph{Step 1. The growth of $X_j$.} We claim that for every $\eta>0$ there is a constant $C$ with
\begin{equation}\label{eq:Xgrowth}
\|X_j\|+\|X_j^{-1}\|\le Ce^{\eta r}
\end{equation}
if $m$ is close enough to $m_0$. Consider the spike of $R_j$ that is crossed by $k$. Along a side of $R_j$, the distance from $k$ to the centre of $R_j$ is, up to a bounded error, the sum of the lengths of at most $r(R_j)+C$ segments that follow the edges of the train track. There are finitely many edges, and for $m$ close to $m_0$ the length of each segment changes by at most a small number. So the distances for $m_0$ and for $m$ differ by at most $\eta r+C$. Let $x$ be a point of $k\cap R_j$. Then $X_j(x)$ is the point of $f(R_j)$ that has the same position relative to the centre of the triangle as $x$ in $R_j$. Hence its distance from a fixed compact set, a neighbourhood of the image under $f$ of the arc $k$, is at most $\eta r+C$. This implies~\eqref{eq:Xgrowth} after a change of the constants.

\emph{Step 2. One gap.} Let $\sigma^0_j$ and $\sigma_j$ be the shears between $R_j$ and $R_{j+1}$ for $m_0$ and for $m$, so that $a_j=\sigma_j-\sigma_j^0+ib(R_j,R_{j+1})$. The horocyclic foliation of the region between $s_j$ and $l_j$ defines an isometry from $s_j$ onto $l_j$ for the metric $m_0$. It extends to an element $h_0\in\PSL_2(\R)$ that preserves the sides. As $s_j$ and $l_j$ are $Ce^{-\kappa r}$-close near $k$, this isometry moves the points of $s_j$ near $k$ by at most $Ce^{-\kappa r}$, and hence $h_0=1+O(e^{-\kappa r})$. Let $R'_j$ be the ideal triangle in $\HH^2$ adjacent to $R_j$ along $s_j$ for which the shear between $R_j$ and $R_j'$ is zero. By the definition of the shear
\begin{equation}\label{eq:gapzero}
R_{j+1}=h_0\,T_{s_j}^{\sigma_j^0}(R'_j).
\end{equation}

We describe $f(R_{j+1})$ in the same way. In the plane that contains $f(R_j)$ we continue the metric $m$ without bending. There the triangle that corresponds to $R_{j+1}$ is $h_1T_{f(s_j)}^{\sigma_j}(X_jR'_j)$, where $h_1=1+O(e^{-\kappa r})$ is defined by the horocyclic foliation for $m$. The triangle $f(R_{j+1})$ is obtained from it by the bending between $R_j$ and $R_{j+1}$, that is, by a limit of products of rotations about geodesics that are $Ce^{-\kappa r}$-close to $f(s_j)$ near $f(k)$. The sum of the angles of these rotations is $b(R_j,R_{j+1})$, which is bounded by the measure of $k$. If we replace all these geodesics by $f(s_j)$, the product becomes the rotation about $f(s_j)$ by the angle $b(R_j,R_{j+1})$, and the error is $O(e^{-\kappa r})$. This rotation commutes with the translations along $f(s_j)$. Therefore
\begin{equation}\label{eq:gapone}
f(R_{j+1})=h\,T_{f(s_j)}^{\sigma_j+ib(R_j,R_{j+1})}(X_jR'_j),\qquad h=1+O(e^{-\kappa r}).
\end{equation}
From~\eqref{eq:gapzero}, \eqref{eq:gapone} and $T_{f(s_j)}^aX_j=X_jT_{s_j}^a$ we obtain $X_{j+1}=h\,X_j\,T_{s_j}^{a_j}\,h_0^{-1}$. Since $h_0(s_j)=l_j$, we have $T_{s_j}^{a_j}h_0^{-1}=h_0^{-1}T_{l_j}^{a_j}$, and with~\eqref{eq:Xgrowth}
\begin{equation}\label{eq:onegap}
X_j^{-1}X_{j+1}=(X_j^{-1}hX_j)\,h_0^{-1}\,T_{l_j}^{a_j}=(1+\zeta_j)\,T_{l_j}^{a_j},\qquad|\zeta_j|\le Ce^{-(\kappa-2\eta)r}.
\end{equation}

\emph{Step 3. The partial products.} Let $Y_0=1$ and
\[
Y_j=\prod_{i=0}^{j-1}T_{l_i}^{a_i}=\Bigl[\prod_{i=1}^{j-1}T_{l_{i-1}}^{\beta_i}\,T_{l_i}^{-\beta_i}\Bigr]T_{l_{j-1}}^{\beta_j},\qquad 1\le j\le p,
\]
where the second expression follows from $a_i=\beta_{i+1}-\beta_i$. We have $l_{i-1}=l'(R_i)$, and $l_i$ is $Ce^{-\kappa r}$-close to $s_i=l''(R_i)$ near $k$. As $r(R_i)\le r$, the distance between $l_{i-1}$ and $l_i$ near $k$ is at most $Ce^{-\kappa r(R_i)}$. As in the proof of Lemma~\ref{lem:deformation}, the factor with the index $i$ in the bracket differs from $1$ by at most $C\exp(-(\kappa-C\delta)r(R_i))$, and the sum of these numbers is bounded independently of $r$ if $\delta$ is small. So the bracket and its inverse are bounded, and by~\eqref{eq:growth}
\begin{equation}\label{eq:Ygrowth}
\|Y_j\|+\|Y_j^{-1}\|\le Ce^{C\delta r}.
\end{equation}

\emph{Step 4. Conclusion.} From~\eqref{eq:onegap} and $Y_{j+1}=Y_jT_{l_j}^{a_j}$ it follows that
\[
X_{j+1}Y_{j+1}^{-1}=X_jY_j^{-1}\bigl(1+Y_j\zeta_jY_j^{-1}\bigr).
\]
Hence $X_pY_p^{-1}$ is a product of $p\le C(1+r)$ factors, which by~\eqref{eq:Ygrowth} differ from $1$ by at most $Ce^{-(\kappa-2\eta-C\delta)r}$. If $\eta$ and $\delta$ are small, this product converges to $1$ for $r\to\infty$. The partial product of~\eqref{eq:product} over the plaques $R_1,\dots,R_{p-1}$ is obtained from $Y_p$ if the axis $l_i$ of the second element in the factor with the index $i$ is replaced by $l''(R_i)$. This changes each of the at most $C(1+r)$ factors by $O(e^{-(\kappa-C\delta)r})$, and the last element $T_{l_{p-1}}^{\beta_p}=T_{l'(Q)}^{\alpha(R,Q)}$ is the same. The products of the factors are bounded. The element $\beta_p$ does not depend on $r$, and it follows that $Y_p\to E_{RQ}(\alpha)$ for $r\to\infty$. Since $X_p=A_Q$ does not depend on $r$, we conclude that $A_Q=E_{RQ}(\alpha)$.
\end{proof}

\begin{proposition}\label{prop:shear}
There is $\delta>0$ such that for every $\alpha\in\cH(\lambda;\C)$ with $|\re\alpha|<\delta$
\[
\rho_\alpha(\gamma)=E_{R,\gamma R}(\alpha)\,\rho_{m_0}(\gamma),\qquad\gamma\in\pi_1(S'),
\]
defines a representation of $\pi_1(S')$, which is holomorphic in $\alpha$ and depends on the plaque $R$ only up to conjugation. It has the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every sufficiently small $\alpha_r\in\cH(\lambda;\R)$ is the difference of the shear cocycle of an enhanced structure and that of $m_0$. If $b\in\ML(S')$ has its support in $\lambda^c$, then $\rho_{\alpha_r+ib}$ is the holonomy of the pleated surface with this enhanced structure and the bending $b$.
\item The complex length of a peripheral element that belongs to the puncture $c$ is $\pm\res_c(\alpha)$. For real $\alpha$ the end $c$ is a cusp if $\res_c(\alpha)=0$, and otherwise it is a geodesic boundary curve of length $|\res_c(\alpha)|$.
\item Let $b\in\ML(S')$ have its support in $\lambda^c$. The differential of $\alpha\mapsto[\rho_\alpha]$ at $\alpha=ib$, restricted to $\cH_0$, is an isomorphism onto the parabolic cohomology group $H^1_{\mathrm{par}}(S';\Ad\rho_{ib})$.
\end{enumerate}
\end{proposition}
\begin{proof}
The space of enhanced structures is a manifold of dimension $6g_{S'}-6+3n$, with the Fenchel--Nielsen coordinates and the signed lengths of the boundary curves as coordinates. The shear cocycle of an enhanced structure depends continuously on it. By Lemma~\ref{lem:comparison} with $b=0$, enhanced structures near $m_0$ with the same shear cocycle have the same holonomy, and since the residues have the same signs they are equal. Hence the shear cocycle defines a continuous injective map between manifolds of the same dimension, by Lemma~\ref{lem:dimension}, and it is open by invariance of domain. This is the first statement in~(a).

For small real $\alpha$, Lemma~\ref{lem:comparison} with $b=0$ gives $E_{RQ}(\alpha)=A_R^{-1}A_Q$, where $A_R$ is defined by an enhanced structure with the holonomy $\rho$. From $A_{\gamma R}=\rho(\gamma)A_R\rho_{m_0}(\gamma)^{-1}$ it follows that $\rho_\alpha(\gamma)=A_R^{-1}\rho(\gamma)A_R$. So $\rho_\alpha$ is a representation for small real $\alpha$, and a change of $R$ conjugates it. For small real $\alpha$ we also have $E_{RQ}(\alpha)E_{QT}(\alpha)=E_{RT}(\alpha)$ for all plaques $R$, $Q$ and $T$. These equations are holomorphic in $\alpha$, and by the identity theorem they hold on the connected set $\{|\re\alpha|<\delta\}$. The definition~\eqref{eq:product} implies $E_{\gamma R,\gamma Q}(\alpha)=\rho_{m_0}(\gamma)E_{RQ}(\alpha)\rho_{m_0}(\gamma)^{-1}$. From the two equations it follows that $\rho_\alpha$ is a representation for all $\alpha$ with $|\re\alpha|<\delta$ and that a change of $R$ conjugates it. The second statement in~(a) follows from Lemma~\ref{lem:comparison} in the same way, for the given $b$.

For~(b) let $\gamma$ be the peripheral element that fixes the ideal vertex $\xi$ of $R$ belonging to $c$. The plaques $R$ and $\gamma R$ have this vertex in common, and only finitely many plaques separate them, all of which have the vertex $\xi$. In the upper half-space with $\xi=\infty$ the element $\rho_{m_0}(\gamma)$ is a translation of $\C$. All geodesics in the finite product $E_{R,\gamma R}(\alpha)$ end in $\infty$. In each of the factors of~\eqref{eq:product} in brackets the two multipliers cancel, and the last one has the multiplier $e^{\pm\alpha(R,\gamma R)}$. Since $\alpha(R,\gamma R)=\res_c(\alpha)$, the element $\rho_\alpha(\gamma)$ acts by $z\mapsto e^{\pm\res_c(\alpha)}z+\mathrm{const}$. This is the first statement, and the second one is the case of real $\alpha$.

We prove~(c). For $\alpha\in\cH_0$ the peripheral elements of $\rho_{ib+s\alpha}$ have trace $\pm2$ by~(b), so that the image of the differential is contained in the parabolic cohomology. Its dimension is $6g_{S'}-6+2n$, as is that of $\cH_0$, and it suffices to prove injectivity. Let $\dot\alpha\in\cH_0$ be in the kernel, and let $\alpha_s=ib+s\dot\alpha$. For real $s$ the ideal triangles $f_s(R)=A_{R,s}(R)$, with $A_{R,s}=E_{R_0R}(\alpha_s)$ for a fixed plaque $R_0$, are defined, and $f_s(\gamma R)=\rho_{\alpha_s}(\gamma)f_s(R)$. After conjugating $\rho_{\alpha_s}$ and applying the same elements to the triangles, we may assume that the derivative of $\rho_{\alpha_s}(\gamma)$ at $s=0$ is zero for all $\gamma$. Let $X_R\in\mathfrak{sl}_2(\C)$ be the derivative of the position of $f_s(R)$ at $s=0$, regarded as a Killing field. Then
\begin{equation}\label{eq:equivariantX}
X_{\gamma R}=\Ad\rho_{ib}(\gamma)X_R,
\end{equation}
because the derivative of $\rho_{\alpha_s}(\gamma)$ is zero.

We need a bound for $X_R$ for the infinitely many plaques $R$ that meet a given compact set $D_0\subset\HH^2$. All but finitely many of these plaques cross one of finitely many geodesic arcs that start in $R_0$, since every point of $D_0$ on a leaf of the lifted lamination lies in the interior of such an arc that is transverse to this leaf. For a plaque $R$ that crosses one of these arcs, let $r(R)$ be its divergence radius with respect to the arc. The product in brackets in~\eqref{eq:product} for the pair $(R_0,R)$ is bounded for $|\re\alpha|<\delta$ and $\im\alpha$ in a compact set, uniformly in $R$, by the proof of Lemma~\ref{lem:deformation}. By Cauchy's estimate its derivative at $\alpha=ib$ is bounded as well. The last element $T_{l'(R)}^{\alpha_s(R_0,R)}$ is for $s=0$ a rotation about a geodesic that meets a fixed compact set, and the norm of its derivative with respect to $s$ is at most $C|\dot\alpha(R_0,R)|$. The conjugation that normalizes $\rho_{\alpha_s}$ adds a fixed Killing field to all $X_R$. With~\eqref{eq:growth} we obtain
\begin{equation}\label{eq:Xbound}
|X_R|\le C(1+r(R))
\end{equation}
for all plaques $R$ that meet $D_0$, where $r(R)$ is replaced by $0$ for the finitely many plaques that do not cross the arcs.

We show that $X_R$ vanishes at the ideal vertices of $f(R)$, where $f=f_0$. Let $\xi$ be a vertex of $R$, and suppose first that the sides of $R$ that end in $\xi$ project to rays that stay in a compact part of $S'$. For $L>0$ let $p_L$ be the point at distance $L$ from a base point on one of these sides. There is $\gamma\in\pi_1(S')$ such that $\gamma^{-1}p_L$ belongs to a fixed compact set $D_0$. For large $L$ the plaque $\gamma^{-1}R$ is thin near $\gamma^{-1}p_L$, and an arc that crosses it there crosses the two sides that end in $\gamma^{-1}\xi$. In the opposite direction these sides diverge after a distance of at most $L+C$, so that $r(\gamma^{-1}R)\le C(1+L)$. By~\eqref{eq:equivariantX} and~\eqref{eq:Xbound}, the vector field $X_R$ has at the point $f(\xi)$ of the sphere at infinity a norm of at most $C(1+L)$, measured in the visual metric from the point $f(p_L)$. Since $f$ is isometric on $R$, this visual metric is at $f(\xi)$ equal to $e^{L}$ times the visual metric from the base point. So the norm of $X_R(f(\xi))$ in the latter metric is at most $C(1+L)e^{-L}$ for every large $L$, and $X_R(f(\xi))=0$. If $\xi$ belongs to a puncture $c$, then $f_s(\xi)$ is a fixed point of $\rho_{\alpha_s}(\gamma)$ for a peripheral element $\gamma$. By~(b) and $\res_c(\alpha_s)=0$ this element is parabolic, and $f_s(\xi)$ is its only fixed point. The derivative of $\rho_{\alpha_s}(\gamma)$ is zero, and so is that of the fixed point. This holds for all vertices of plaques, because every end of a leaf of $\lambda$ either goes to a puncture or stays in a compact part of $S'$.

A Killing field that vanishes at three points of the sphere at infinity is zero, and hence $X_R=0$ for all $R$. Let $R$ and $Q$ be plaques, and let $R_0,\dots,R_p$ be as in the proof of Lemma~\ref{lem:comparison}. The derivative of $E_{R_jR_{j+1}}(\alpha_s)$ at $s=0$ is zero. By the proof of Lemma~\ref{lem:deformation}, applied to the plaques between $R_j$ and $R_{j+1}$, and by Cauchy's estimate for the derivative of holomorphic functions, this derivative differs from that of $T_{l_j}^{\alpha_s(R_j,R_{j+1})}$ by at most $Ce^{-\kappa'r}$ with some $\kappa'>0$, since the divergence radii of these plaques are larger than $r$. Thus $|\dot\alpha(R_j,R_{j+1})|\le Ce^{-\kappa'r}$. We sum over the $p\le C(1+r)$ values of $j$ and let $r\to\infty$, and find $\dot\alpha(R,Q)=0$.
\end{proof}

\begin{remark}\label{rem:residue}
The statement (c) would be false for $\cH(\lambda;\C)$ in place of $\cH_0$, because the trace of a peripheral element is critical at the points with $\res_c(\alpha)=0$. For $\alpha\in\cH_0$ the numbers $\alpha(R,Q)$ are the coordinates of Bonahon for representations in $\cR(S')$; see~\cite[proof of Lemma~13]{Bon98}.
\end{remark}

\subsection{Pinching}\label{sec:pinching}
Let $S$ be a closed oriented surface of genus at least two, let $P$ be a multicurve on $S$ and $S'=S\setminus P$, which may be disconnected. Let $(m,b)\in\T(S')\times\ML(S')$ and $(m_n,b_n)\in\T(S)\times\ML(S)$ be such that
\[
b_n=b+w_nP,\quad 0\le w_n<\pi,\qquad m_n\to m\ \text{on }S',\qquad L_c(m_n)\to0\ \text{for all }c\in P .
\]
Let $\rho_n=\varphi(m_n,b_n)\in\cR(S)$ and let $\rho\in\cR(S')$ be the holonomy of $(m,b)$. Since the support of $b$ is compact in $S'$, a curve $c\in P$ is an isolated leaf of the support of $b_n$ if $w_n>0$, and it is disjoint from this support if $w_n=0$. In both cases the pleated surface maps $c$ to a closed geodesic, and it is totally geodesic on each of the two sides of $c$ near $c$. The element $\rho_n(c)$ is a pure translation, and its length is $L_c(m_n)$. Let $\lambda_c$ be the complex length of $c$, a holomorphic function near $\rho_n$ on $\cR(S)$.

\begin{proposition}\label{prop:pinching}
Let $v_n,v'_n\in T_{\rho_n}\cR(S)$ be such that $d\lambda_c(v_n)=0=d\lambda_c(v'_n)$ for all $c\in P$, and suppose that the restrictions of $v_n$ and $v'_n$ to $\pi_1(S')$ converge to classes $v$ and $v'$ in $H^1(S';\Ad\rho)$. Then $v$ and $v'$ are tangent to $\cR(S')$, and
\[
\omega(t(v_n),u(v'_n))\to\omega(t(v),u(v')),
\]
where on the left side $\omega$, $t$ and $u$ refer to $S$ and on the right side to $S'$.
\end{proposition}
\begin{proof}
We first consider the vectors $v_n$. The derivative of the trace of $\rho_n(c)$ in the direction $v_n$ is zero, since the trace is $\pm2\cosh(\frac12\lambda_c)$. So the derivative of the trace of $\rho(c)$ in the direction $v$ is zero, and $v$ is a parabolic class. The representation $\rho$ is irreducible on every component of $S'$, and $v$ is a tangent vector of $\cR(S')$.

On every component of $S'$ that is not a sphere with three punctures we choose a maximal compact lamination $\lambda^c$ that contains the support of $b$, and we define $\lambda$ and $\hat\lambda$ as in Section~\ref{sec:cocycles}. We apply Proposition~\ref{prop:shear} with $m_0=m$. The restriction of $m_n$ to $S'$, with the direction in which the ends of the leaves of $\hat\lambda$ spiral around $P$, is an enhanced structure. It converges to $m$, and the shear cocycles of $m_n$ with respect to $\lambda$ converge to that of $m$, because they are defined by compact arcs. Therefore
\[
\rho_n|_{\pi_1(S')}=\rho_{\alpha_n+ib}\quad\text{with }\alpha_n\in\cH(\lambda;\R),\ \alpha_n\to0,
\]
up to conjugation. By~\ref{B1} and Lemma~\ref{lem:splitting}, applied to $S$ and the lamination $\hat\lambda$, which contains the support of $b_n$, the vector $Au(v_n)$ is the derivative of the representations for a real variation of the cocycle on $\hat\lambda$, namely the variation of the shear cocycle that belongs to $u(v_n)$. The vector $iAt(v_n)$ belongs to $i$ times the variation of the shear cocycle that belongs to $t(v_n)$, since the shear-bend coordinates are holomorphic. The restriction to $\pi_1(S')$ corresponds to the restriction of cocycles from $\hat\lambda$ to $\lambda$: this holds for real cocycles by Proposition~\ref{prop:shear}(a), and for complex ones because both sides are holomorphic. We restrict to $S'$ and find that the restriction of $v_n$ is the image of a cocycle $\dot\alpha_n\in\cH(\lambda;\C)$ under the differential of $\alpha\mapsto\rho_\alpha$ at $\alpha_n+ib$, where $\re\dot\alpha_n$ and $\im\dot\alpha_n$ are the variations of the shear cocycle on $S'$ that belong to $u(v_n)$ and $t(v_n)$.

Proposition~\ref{prop:shear}(b) implies $\res_c(\dot\alpha_n)=\pm d\lambda_c(v_n)=0$ on both sides of every curve $c\in P$, so that $\dot\alpha_n\in\cH_0$. The real and the imaginary part of the residue are the derivatives of $\pm L_c$ in the directions $u(v_n)$ and $t(v_n)$. Hence
\begin{equation}\label{eq:lengthszero}
dL_c(u(v_n))=0=dL_c(t(v_n)),\qquad c\in P .
\end{equation}
The differentials at $\alpha_n+ib$ converge to the differential at $ib$, because $\rho_\alpha$ is holomorphic in $\alpha$. The latter is injective on $\cH_0$ by Proposition~\ref{prop:shear}(c). As the images of $\dot\alpha_n$ converge to $v$, the cocycles $\dot\alpha_n$ converge to the cocycle $\dot\alpha\in\cH_0$ with the image $v$. The real and imaginary part of $\dot\alpha$ belong to $u(v)$ and $t(v)$, by the same argument for $S'$. On a sphere with three punctures $\cH_0=0$, and both $\dot\alpha_n$ and $\dot\alpha$ are zero there.

All this holds in the same way for $v'_n$ and $v'$. Let $P\cup P^*$ be a pants decomposition of $S$. By~\eqref{eq:wolpert} we have $\omega=\sum_{a\in P\cup P^*}dL_a\wedge d\tau_a$, where $\tau_a$ is the twist parameter of $a$, measured as a length. The terms with $a\in P$ vanish on $(t(v_n),u(v'_n))$ for every $n$ by~\eqref{eq:lengthszero} for $v_n$ and $v'_n$. No information on the variation of $\tau_a$ is needed for this. The curves $a\in P^*$ lie on components of $S'$ that are not spheres with three punctures, and there $L_a$ and $\tau_a$ are real analytic functions of $\alpha\in\cH(\lambda;\R)$ near $0$. For $L_a$ this follows from the trace of $\rho_\alpha(a)$. The twist $\tau_a$ is defined by the feet on the axis of $a$ of the common perpendiculars to neighbouring boundary elements of the adjacent pairs of pants. If the axis of $a$ joins $0$ to $\infty$ in the upper half-plane and the neighbouring element has the fixed points $x_+$ and $x_-$, which may coincide, then the foot is the point at the height $(x_+x_-)^{1/2}$. The product $x_+x_-$ is a quotient of matrix entries of the element and does not depend on the order of the fixed points. So it is analytic also at the points where the element is parabolic. It follows that the terms with $a\in P^*$ converge to the corresponding terms for $S'$, $t(v)$ and $u(v')$. Their sum is the value of $\omega$ on $S'$ by the definition in Section~\ref{sec:pleated}.
\end{proof}
\space
\section{The quadratic form for metrics with cusps}\label{sec:cusps}

\subsection{The norm}\label{sec:norm}
Let $g\in\GF(M;P)\setminus\F$ and $v\in T_g\GF(M;P)$. For a compact connected domain $D$ with smooth boundary in the interior of $C(g)$ such that $\pi_1(D)\to\pi_1(M)$ is onto, let
\[
\|v\|_D^2=\inf\int_D|\dot g|^2\,dV ,
\]
where the infimum is over the tensors on $D$ that represent $v$. If $D\subset D'$, then $\|v\|_D\le\|v\|_{D'}$. We put
\[
\|v\|=\sup_D\|v\|_D .
\]
It is sufficient to take the supremum over an exhaustion of the interior of $C(g)$ by domains of this kind. The following lemma is a version of~\cite[Lemma~4.2]{DS26}, which is stated there for convex co-compact metrics. We give the proof, since we need it for metrics with cusps.

\begin{lemma}\label{lem:weak}
Let $D$ be a compact connected $3$-manifold with smooth boundary and $\iota\colon\pi_1(D)\to\pi_1(M)$ a surjective homomorphism. Let $h_n\to h$ be hyperbolic metrics on $D$, smooth up to the boundary and converging smoothly, whose holonomies are $\rho_n\circ\iota$ and $\rho\circ\iota$ with $\rho_n\to\rho$, where the image of $\rho$ is not elementary. Let $\tau_n\to\tau$ be smoothly converging symmetric tensors on $D$ that are variations of $h_n$ and $h$ through hyperbolic metrics, and suppose that the corresponding variations of the holonomies are $v_n\circ\iota$ and $v\circ\iota$, with classes $v_n\in H^1(\pi_1(M);\Ad\rho_n)$ and $v\in H^1(\pi_1(M);\Ad\rho)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $X_n$ be vector fields of class $H^1$ on $D$ such that the tensors $\tau_n+\mathcal L_{X_n}h_n$ are bounded in $L^2$. Then a subsequence of $(X_n)$ converges weakly in $H^1$ to a vector field $X$, and
\[
\int_D|\tau+\mathcal L_Xh|^2\,dV\le\liminf_{n\to\infty}\int_D|\tau_n+\mathcal L_{X_n}h_n|^2\,dV .
\]
\item If $\tau+\mathcal L_Xh=0$ for a vector field $X$ of class $H^1$, then $v=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
We use Korn's inequality: there is a constant $C$ with
\begin{equation}\label{eq:korn}
\int_D|\nabla X|^2\,dV\le C\int_D\bigl(|\mathcal L_Xh|^2+|X|^2\bigr)\,dV
\end{equation}
for all $X$ of class $H^1$ on $D$; see~\cite[(28)]{DS26} and the references there. A vector field $Y$ of class $H^1$ with $\mathcal L_Yh=0$ is a smooth Killing field. Let $\widetilde D$ be the universal covering of $D$ and $\mathrm{dev}\colon\widetilde D\to\HH^3$ a developing map for $h$.

We first show that $\mathcal L_Yh=0$ implies $Y=0$. The lift of $Y$ to $\widetilde D$ corresponds under $\mathrm{dev}$ to a Killing field $a$ of $\HH^3$, since $\widetilde D$ is connected. As the lift is invariant under $\pi_1(D)$ and $\iota$ is surjective, $a$ is invariant under $\Ad\rho(\pi_1(M))$. The image of $\rho$ is not elementary, and hence $a=0$ and $Y=0$.

(a) Suppose that the norms $t_n$ of $X_n$ in $H^1$ are not bounded. After passing to a subsequence, $t_n\to\infty$. For $Y_n=X_n/t_n$ the tensors $\mathcal L_{Y_n}h_n$ converge to zero in $L^2$, because $\tau_n/t_n\to0$. Since $h_n\to h$ smoothly and $Y_n$ is bounded in $H^1$, also $\mathcal L_{Y_n}h\to0$ in $L^2$. A subsequence of $(Y_n)$ converges weakly in $H^1$ and strongly in $L^2$ to some $Y$ with $\mathcal L_Yh=0$, and $Y=0$. By~\eqref{eq:korn} for $Y_n$ the norm of $Y_n$ in $H^1$ tends to zero, although it is equal to $1$. This is a contradiction. So a subsequence of $(X_n)$ converges weakly in $H^1$ to some $X$. The tensors $\tau_n+\mathcal L_{X_n}h_n$ converge weakly in $L^2$ to $\tau+\mathcal L_Xh$, and the inequality follows.

(b) By elliptic regularity $X$ is smooth in the interior of $D$. Let $h_s$ be a path of hyperbolic metrics with $h_0=h$ and the derivative $\tau$ at $s=0$, with developing maps $\mathrm{dev}_s$ and holonomies $\rho_s$ on $\pi_1(D)$. Let $\widehat X$ be the vector field on $\widetilde D$ with
\[
d\,\mathrm{dev}(\widehat X)=\frac{d}{ds}\Big|_{s=0}\mathrm{dev}_s+d\,\mathrm{dev}(\widetilde X),
\]
where $\widetilde X$ is the lift of $X$. The Lie derivative of the lift of $h$ in the direction $\widehat X$ is the lift of $\tau+\mathcal L_Xh=0$. So $\widehat X$ corresponds to a Killing field $a$ of $\HH^3$. Differentiating the equation $\mathrm{dev}_s\circ\gamma=\rho_s(\gamma)\circ\mathrm{dev}_s$ and using the invariance of $\widetilde X$ we get
\[
a=\Ad\rho(\iota(\gamma))a+\dot\rho(\gamma),\qquad\gamma\in\pi_1(D),
\]
where $\dot\rho(\gamma)$ is the Killing field defined by the derivative of $\rho_s(\gamma)\rho_0(\gamma)^{-1}$. By assumption $\dot\rho$ is, up to a coboundary, the composition of $\iota$ with a cocycle in the class $v$. As $\iota$ is surjective, this cocycle is a coboundary, and $v=0$.
\end{proof}

For a domain $D$ as in the definition of the norm the infimum $\|v\|_D$ is attained, by Lemma~\ref{lem:weak}(a) for constant sequences $h_n=h$ and $\tau_n=\tau$. For convex co-compact metrics $\|v\|$ is the norm of Section~\ref{sec:normcc}: if $\dot g_j$ are minimizing tensors on the domains $D_j$ of an exhaustion, then by Lemma~\ref{lem:weak}(a), applied on every $D_i$, and a diagonal argument a subsequence converges weakly on all $D_i$ to a tensor that represents $v$, and the $L^2$ norm of the limit is at most $\sup_j\|v\|_{D_j}$.

If $\|v\|=0$, then the zero tensor represents $v$ on $D$. By Lemma~\ref{lem:weak}(b) the class of $v$ in $H^1(M;\Ad)$ is zero, and $v=0$ by Lemma~\ref{lem:PH}.

\begin{lemma}\label{lem:lsc}
Let $M_n$ be hyperbolic $3$-manifolds with geometrically finite metrics $g_n$, let $\psi_n\colon\pi_1(M)\to\pi_1(M_n)$ be surjective homomorphisms, and let $\rho_n$ be the composition of $\psi_n$ with the holonomy of $g_n$. Suppose that $\rho_n\to\rho$, the holonomy of $g$, and that every compact subset of the interior of $C(g)$ is, for large $n$, embedded in the interior of $C(g_n)$ by maps that induce $\psi_n$ and are arbitrarily close to isometries. If tangent vectors $v_n$ at $g_n$ define variations of $\rho_n$ that converge to the variation of $\rho$ defined by $v$, then $\|v\|\le\liminf_n\|v_n\|$.
\end{lemma}
\begin{proof}
Let $D$ be as above. There are hyperbolic metrics on a neighbourhood of $D$ with the holonomies $\rho_n$ that converge smoothly to $g$, and tensors that represent $v_n$ on this neighbourhood and converge smoothly to a tensor that represents $v$; this is the Ehresmann--Thurston principle~\cite[I.1.7]{CEG87} for the compact manifold $D$, see~\cite[Sec.~2.6]{DS26} for the convex co-compact case. The developing maps of these metrics converge to the developing map of $(D,g)$, which is the lift of the inclusion $D\to M$, and induce local isometries from $D$ to $M_n$. These are close to the given embeddings: the lifts of the embeddings are equivariant for the same representations, and a limit of these lifts differs from the lift of the inclusion by an isometry that commutes with the holonomy and is therefore the identity. So the local isometries are injective for large $n$, and their images are contained in the interior of $C(g_n)$. Then every tensor on the interior of $C(g_n)$ that represents $v_n$ restricts to a tensor on $D$ that represents $v_n$ there. Lemma~\ref{lem:weak}(a), applied to minimizing tensors for $\|v_n\|_D$, shows that $\|v\|_D\le\liminf_n\|v_n\|_D\le\liminf_n\|v_n\|$.
\end{proof}

\subsection{Cusps of rank two}\label{sec:ranktwo}
Suppose that $\overline M$ has boundary tori, and let $M_n$ be the Dehn fillings of $M$ along slopes that tend to infinity on every torus. For large $n$ they carry convex co-compact metrics, and $\partial M_n=\partial M$. We denote by
\[
F_n\colon\MP(M)\to\CC(M_n)
\]
the homeomorphism that preserves the conformal structure at infinity~\cite[Sec.~4]{Dul26}. If $g_n\to g$ in $\MP(M)$, then $F_n(g_n)\to g$ strongly in the sense of convergence of the holonomies $\pi_1(M)\to\pi_1(M_n)\to\PSL_2(\C)$ and of geometric convergence~\cite[Cor.~4.4]{Dul26}. The metrics $m(F_n(g_n))$ converge to $m(g)$ and the laminations $b(F_n(g_n))$ to $b(g)$ by Proposition~\ref{prop:boundaryconvergence}; see also~\cite[Prop.~4.9]{Dul26}. There are no Fuchsian metrics in $\MP(M)$. If $U$ is a compact subset of $\MP(M)$, then $F_n(U)\cap\F=\emptyset$ for large $n$; see~\cite[proof of Thm.~4.1]{Dul26}.

\begin{proposition}\label{prop:ranktwo}
Let $g\in\MP(M)$, where $\overline M$ has boundary tori. Then $G_g$ is symmetric and $-G_g(v,v)\ge\frac14\|v\|^2$ for all $v\in T_g\MP(M)$.
\end{proposition}
\begin{proof}
We regard $T_g\MP(M)$ and $T_{F_n(g)}\CC(M_n)$ as the tangent space of $\T(\partial M)$ at $c(g)$ and denote by $v_n$ the vector at $F_n(g)$ that corresponds to $v$. Let $Z_n,Z\colon\T(\partial M)\to\cP(\partial M)$ be the maps that assign to a conformal structure the projective structure at infinity of the corresponding metric in $\CC(M_n)$ and in $\MP(M)$. They are holomorphic. By the convergence of $m$ and $b$ and the continuity of Thurston's homeomorphism $\T(\partial M)\times\ML(\partial M)\to\cP(\partial M)$, the maps $Z_n$ converge to $Z$ uniformly on compact sets. By Cauchy's estimates their derivatives converge as well. Since $m$ is a $C^1$ function on $\cP(\partial M)$ by~\ref{B2}, we have $u(v_n)\to u(v)$. The derivatives of $Z_n$ are complex linear, so that $t(v_n)=-u(iv_n)\to-u(iv)=t(v)$. Consequently
\[
G_{F_n(g)}(v_n,v'_n)\to G_g(v,v')
\]
for all $v,v'$. The forms on the left side are symmetric by~\cite[Lemma~4.2]{TomS}, and so is $G_g$.

The assumptions of Lemma~\ref{lem:lsc} are satisfied for the metrics $F_n(g)$. We normalize the holonomies $\rho_n\colon\pi_1(M)\to\PSL_2(\C)$ by the fixed points of two loxodromic elements. Their matrix entries are then holomorphic functions on $\T(\partial M)$ that converge uniformly on compact sets, and hence their derivatives converge. The embeddings exist by the strong convergence and the convergence of the convex cores~\cite[Thm.~4.1]{McM99}. For large $n$ we have $F_n(g)\notin\F$, and Proposition~\ref{prop:boundcc} yields
\[
-G_g(v,v)=\lim_n\bigl(-G_{F_n(g)}(v_n,v_n)\bigr)\ge\tfrac14\liminf_n\|v_n\|^2\ge\tfrac14\|v\|^2 .\qedhere
\]
\end{proof}

\subsection{Cusps of rank one}\label{sec:rankone}
We now prove Theorem~\ref{thm:form}. For $P=\emptyset$ the inequality is contained in Propositions~\ref{prop:boundcc} and~\ref{prop:ranktwo}, and the symmetry in~\cite[Lemma~4.2]{TomS} and Proposition~\ref{prop:ranktwo}. Let $P\ne\emptyset$ and $g\in\GF(M;P)\setminus\F$.

\begin{lemma}\label{lem:approximation}
For large $n$ there are metrics $g_n\in\MP(M)\setminus\F$ with the bending laminations
\[
b(g_n)=b'(g)+\bigl(\pi-\tfrac1n\bigr)P .
\]
They converge strongly to $g$. The metrics $m(g_n)$ converge to $m(g)$ on $\partial M\setminus P$, and the lengths of the curves of $P$ in $m(g_n)$ tend to zero.
\end{lemma}
\begin{proof}
The laminations $b'(g)+(\pi-\frac1n)P$ converge to $b(g)$ in the tubular topology. The closed leaves of $b'(g)$ have weight less than $\pi$, because $g\notin\F$. The existence and the strong convergence follow from Theorem~\ref{thm:Dular}. As there are no closed leaves of weight $\pi$, the metrics $g_n$ have no cusps of rank one. The last statement is Proposition~\ref{prop:boundaryconvergence}.
\end{proof}

\begin{lemma}\label{lem:subspaces}
Let $g_n$ be as in Lemma~\ref{lem:approximation}, and let $W_n\subset T_{g_n}\MP(M)$ be the space of the vectors $v$ with $d\lambda_c(v)=0$ for all $c\in P$, where $\lambda_c$ is the complex length of $c$. For every $v\in T_g\GF(M;P)$ there are $v_n\in W_n$ whose classes in $H^1(M;\Ad\rho_n)$ converge to the class of $v$, where $\rho_n$ is the holonomy of $g_n$.
\end{lemma}
\begin{proof}
We describe cohomology classes by cocycles on a finite set of generators of $\pi_1(M)$. The coboundaries form a space of dimension three for all $\rho_n$ and for $\rho$, since these representations are not elementary, and this space depends continuously on the representation. So convergence of classes and of subspaces of the cohomology groups is well-defined, and every sequence of subspaces of a fixed dimension has a convergent subsequence, whose limit is a subspace of $H^1(M;\Ad\rho)$ of the same dimension.

The complex dimension of $T_{g_n}\MP(M)$ is $\dim_\C\T(\partial M)=N+|P|$. Hence $\dim W_n\ge N$. Let $W$ be the limit of a subsequence of $(W_n)$. The derivative of $\tr\rho_n(c)$ in the direction of a vector of $W_n$ is zero for $c\in P$, because the trace is $\pm2\cosh(\frac12\lambda_c)$. So the derivative of $\tr\rho(c)$ vanishes on $W$. At the boundary tori the vectors in $W_n$ preserve parabolic elements, and therefore the derivatives of the traces of all parabolic elements of $\rho$ vanish on $W$. By Section~\ref{sec:cohomology} we have $W\subset PH^1(M)=T_g\GF(M;P)$, which has dimension $N$ by Lemma~\ref{lem:PH}. It follows that $W=T_g\GF(M;P)$. This holds for the limit of every convergent subsequence, and the spaces $W_n$ converge to $T_g\GF(M;P)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:form}]
Let $v\in T_g\GF(M;P)$ and let $v_n\in W_n$ be as in Lemma~\ref{lem:subspaces}. We apply Proposition~\ref{prop:pinching} to every component $S$ of $\partial M$ that meets $P$, with the data $(m(g),b'(g))$ on $S\setminus P$ and $(m(g_n),b(g_n))$ on $S$, and with $v'_n=v_n$. The restrictions of $v_n$ to $\pi_1(S\setminus P)$ converge to that of $v$. On a component $S$ of $\partial M$ that does not meet $P$ we have $m(g_n)\to m(g)$ by Lemma~\ref{lem:approximation} and $b(g_n)=b'(g)$. So the projective structures converge in $\cP(S)$, the variations $v_n$ of the holonomies converge to $v$, and $u$ and $t$ converge by~\ref{B2}. Taking the sum over all components, we get
\[
G_{g_n}(v_n,v_n)\to G_g(v,v).
\]
Let $v'\in T_g\GF(M;P)$ be another vector, with $v'_n\in W_n$ as in Lemma~\ref{lem:subspaces}. The forms $G_{g_n}$ are symmetric. From Proposition~\ref{prop:pinching} for the sequences $v_n$ and $v'_n$ we get $G_{g_n}(v_n,v'_n)\to G_g(v,v')$ and $G_{g_n}(v'_n,v_n)\to G_g(v',v)$. Hence $G_g$ is symmetric.

Because of the strong convergence, the metrics $g_n$ and vectors $v_n$ satisfy the assumptions of Lemma~\ref{lem:lsc} with $M_n=M$. From Propositions~\ref{prop:boundcc} and~\ref{prop:ranktwo} for $g_n$ we obtain $-G_g(v,v)\ge\frac14\|v\|^2$. By Section~\ref{sec:norm} the form $G_g$ is negative definite. If $u(v)=0$, then $G_g(v,v)=0$ and $v=0$. So the differential of $m$ at $g$ is injective, and it is an isomorphism, since $\GF(M;P)$ and $\T(\partial M\setminus P)$ have the same dimension.
\end{proof}

Since $t(v)=-u(iv)$, the map $v\mapsto t(v)$ is an isomorphism as well. By Lemma~\ref{lem:splitting} this means that a non-zero vector $v$ does not preserve the bending lamination $b'$ to first order. The assumption $g\notin\F$ is necessary. If $M=S\times\R$ and $g\in\QF(S)$ is Fuchsian, then the vectors $u(v)$ on the two sides of $S$ agree, and so do the vectors $t(v)$. As the orientations are opposite, $G_g=0$.
\space
\section{The minimum principle, and uniqueness for metrics and laminations}\label{sec:minimum}

\subsection{The inequality}\label{sec:minimumproof}
We prove the inequality~\eqref{eq:minimum}. Let $g\in\GF(M;P)$, $g_0\in\GF(M;P_0)$ and $b_0=b(g_0)$. If $b_0$ crosses a curve of $P$, then the left side of~\eqref{eq:minimum} is infinite. We assume that $i(P,b_0)=0$. Then
\begin{equation}\label{eq:bzero}
b_0=\sum_{c\in P}w_cc+b_0'',\qquad 0\le w_c\le\pi,\quad b_0''\in\ML(\partial M\setminus P),
\end{equation}
and $L_{b_0}(m(g))=L_{b_0''}(m(g))$ is finite.

If $\overline M$ has no boundary tori and $P=P_0=\emptyset$, then the inequality is~\cite[Thm.~1.4]{TomS}. Fuchsian metrics are included there. In all other cases we choose sequences $g_n\to g$ and $g_{0,n}\to g_0$ for which the inequality is known, such that
\begin{equation}\label{eq:threelimits}
V^*(g_n)\to V^*(g),\qquad V(C(g_{0,n}))\to V(C(g_0)),\qquad L_{b(g_{0,n})}(m(g_n))\to L_{b_0}(m(g)).
\end{equation}

\emph{Boundary tori, $P=P_0=\emptyset$.} We take $F_n(g)$ and $F_n(g_0)$ in place of $g_n$ and $g_{0,n}$, with $F_n$ as in Section~\ref{sec:ranktwo}. The convergence of $m$ and $b$ implies that of the lengths. It remains to prove that the volumes of the convex cores converge. Outside the $\eps$-thin tubes around the short geodesics that are created by the filling, the convex cores converge to the part of $C(g)$ outside the $\eps$-thin cusps, by McMullen's theorem~\cite[Thm.~4.1]{McM99}; see~\cite[proof of Prop.~4.9]{Dul26}. A tube of radius $r$ around a geodesic of length $\ell$ has the volume $\pi\ell\sinh^2r$, which is at most half the area $2\pi\ell\sinh r\cosh r$ of its boundary. For fixed $\eps$ the area of the boundary converges to the area of the boundary of the $\eps$-thin cusp, and this area tends to zero for $\eps\to0$. Hence $V(C(F_n(g)))\to V(C(g))$, and the same holds for $g_0$. This proves the inequality for all $g,g_0\in\MP(M)$.

\emph{Cusps of rank one, $g,g_0\notin\F$.} If $P=\emptyset$, let $g_n=g$, and otherwise let $g_n$ be the metrics in Lemma~\ref{lem:approximation}. In the same way we define $g_{0,n}$ with $b(g_{0,n})=b'(g_0)+(\pi-\frac1n)P_0$. These metrics belong to $\MP(M)$, where the inequality has been proved. Since $m(g_n)\to m(g)$ on $\partial M\setminus P$ and the lengths of the curves of $P$ tend to zero,
\[
L_{b(g_n)}(m(g_n))\to L_{b'(g)}(m(g)).
\]
The components of $b(g_{0,n})$ that are curves of $P$ have bounded weights, and their lengths in $m(g_n)$ tend to zero. The other components are those of $b_0''$, and the weights converge if the component is a curve of $P_0$ and are constant otherwise. So $L_{b(g_{0,n})}(m(g_n))\to L_{b_0''}(m(g))$.

We show that $V(C(g_n))\to V(C(g))$. For the boundary tori we argue as before. Let $c\in P$, and let $T_n$ be the $\eps$-thin tube around the closed geodesic $c$ in $(M,g_n)$, of radius $r_n$, where $\eps$ is so small that the $\eps$-thin cusps of the surface $\partial C(g)$ do not meet the support of $b'(g)$. The geodesic $c$ lies on the boundary of $C(g_n)$, and the boundary is bent along $c$ with the exterior angle $\pi-\frac1n$. So $C(g_n)\cap T_n$ is contained in a wedge with the edge $c$ and the interior angle $\frac1n$, and
\begin{equation}\label{eq:wedge}
V(C(g_n)\cap T_n)\le\frac1{2n}L_c(m(g_n))\sinh^2r_n\le\frac12\,\mathrm{Area}(\text{wedge}\cap\partial T_n).
\end{equation}
The two faces of the wedge contain the flat annuli of $\partial C(g_n)$ on the two sides of $c$. For small $\eps$ and large $n$ these annuli reach $\partial T_n$, because the leaves of $b'(g)$ do not enter the $\eps$-thin part. The two boundary curves of the strip $\text{wedge}\cap\partial T_n$ are thus contained in $\partial C(g_n)$. By the strong convergence they converge, in a fixed lift, to the corresponding curves on $\partial C(g)$. In the cusp of $(M,g)$ defined by $c$, normalized such that the parabolic element is $z\mapsto z+1$ in the upper half-space, $C(g)$ lies between two parallel vertical planes at a Euclidean distance $d$. The horosphere on which the parabolic element translates by the distance $\eps$ has the height $1/\eps$, and the strip on it has the area $d\eps^2$. Here $d>0$, because $C(g)$ has interior points. It follows that the right side of~\eqref{eq:wedge} converges to $\frac12d\eps^2$ for $n\to\infty$. The volume of the part of $C(g)$ in the $\eps$-thin cusp also tends to zero for $\eps\to0$. Outside the thin parts the convex cores converge as above. We first let $n\to\infty$ for fixed $\eps$ and then $\eps\to0$, and obtain $V(C(g_n))\to V(C(g))$. The same argument applies to $g_{0,n}$. Hence~\eqref{eq:threelimits} holds. A related estimate for the thin part of a convex core is used in~\cite[Lemma~5.13]{Sto07}.

\emph{Fuchsian metrics.} If $g$ or $g_0$ is Fuchsian, then $\overline M$ has no boundary tori. Let $g\in\F$ and $\Sigma=C(g)$, with $\partial\Sigma=P\cup\gamma$ as in Section~\ref{sec:strata}. We choose convex co-compact Fuchsian metrics $g_n$ on the same interval bundle, whose cores $\Sigma_n$ have a geodesic boundary such that the curves of $P$ have length $\frac1n$ and $\Sigma_n\to\Sigma$. If $P=\emptyset$, we take $g_n=g$. Then $b(g_n)=\pi(P\cup\gamma)$, the metrics $m(g_n)$ converge to $m(g)$ on $\partial M\setminus P$, and
\[
V^*(g_n)=-\frac\pi2L_{P\cup\gamma}(m(g_n))\to-\frac\pi2L_\gamma(m(g))=V^*(g).
\]
If $g_0\in\F$, we choose $g_{0,n}$ in the same way. Then $b(g_{0,n})=b_0$ and $V(C(g_{0,n}))=0=V(C(g_0))$. For the metrics among $g$ and $g_0$ that are not Fuchsian we take the sequences from the previous case. In all cases~\eqref{eq:threelimits} is satisfied, and the inequality for $g_n,g_{0,n}\in\CC$ is~\cite[Thm.~1.4]{TomS}. This completes the proof of~\eqref{eq:minimum}.

\subsection{The case of equality}\label{sec:equality}

\begin{lemma}\label{lem:schlaefli}
On $\GF(M;P)$ the function $V^*$ is of class $C^1$, and $dV^*=-\frac12dL_{b'(g)}\circ dm$ at $g$.
\end{lemma}
\begin{proof}
For $g,g'\in\GF(M;P)$ let $p(g,g')=\frac12L_{b'(g')}(m(g))$. The inequality~\eqref{eq:minimum} for the pairs $(g,g')$ and $(g',g)$ says that
\begin{equation}\label{eq:sandwich}
p(g',g')-p(g,g')\ \le\ V^*(g)-V^*(g')\ \le\ p(g',g)-p(g,g).
\end{equation}
The function $L_b(m)$ is continuously differentiable in $m$, and the derivative depends continuously on $(m,b)$, since the length functions are real analytic in $m$ and depend continuously on $b$, uniformly on compact subsets of a complex neighbourhood; see~\cite{Ker85}. By~Lemma~\ref{lem:ends} the map $m$ is of class $C^1$ and $b'$ is continuous. In a chart both bounds in~\eqref{eq:sandwich} are therefore equal to $-d_1p(g',g')(g-g')+o(|g-g'|)$ for $g\to g'$, where $d_1$ is the derivative with respect to the first argument. So $V^*$ is differentiable with the derivative $-d_1p(g',g')$ at $g'$, which is continuous.
\end{proof}

This is a dual form of Bonahon's Schl\"afli formula~\cite{Bon98b} for the convex core; see also~\cite{KS09,Maz21}.

\begin{proof}[Proof of the statement on equality in Theorem~\ref{thm:minimum}]
Let $g\in\GF(M;P)\setminus\F$ and suppose that equality holds in~\eqref{eq:minimum}. In particular $i(P,b_0)=0$, and we use the notation~\eqref{eq:bzero}. The function $V^*+\frac12L_{b_0''}\circ m$ on $\GF(M;P)$ has a minimum at $g$. By Lemma~\ref{lem:schlaefli} its derivative at $g$ is
\[
-\tfrac12\bigl(dL_{b'(g)}-dL_{b_0''}\bigr)\circ dm=0 .
\]
The differential of $m$ is onto by Theorem~\ref{thm:form}, and $b'(g)=b_0''$ by Lemma~\ref{lem:lengthinjective}. The length terms in~\eqref{eq:minimum} cancel, and the equality becomes $V(C(g))=V(C(g_0))$. This number is positive, so that $g_0\notin\F$. We have
\[
b(g)=b_0''+\pi P,\qquad b_0=b_0''+\sum_{c\in P}w_cc .
\]
If $w_c=\pi$ for all $c\in P$, then $b(g)=b(g_0)$, and $g=g_0$ by Theorem~\ref{thm:Dular}.

Suppose that $w_c<\pi$ for some $c\in P$, and let $b_1=\frac12(b_0+b(g))$. Then $b_1\ge b_0$, and the annulus condition and the disc condition for $b_1$ follow from those for $b_0$. The closed leaves of $b_1$ have weight at most $\pi$. Hence there is a metric $g_1\in\GF(M)\setminus\F$ with $b(g_1)=b_1$. Since the closed leaves of $b_0''=b'(g)$ have weight less than $\pi$, the parabolic locus of $g_1$ is $P_1=\{c\in P:w_c=\pi\}$. We apply~\eqref{eq:minimum} to the pair $(g,g_1)$. The length of $b_1$ in $m(g)$ is that of $b_0''$, and we get $V(C(g))\ge V(C(g_1))$. For the pair $(g_1,g_0)$ we have $i(P_1,b_0)=0$, and~\eqref{eq:minimum} says that
\[
V(C(g_1))\ge V(C(g_0))+\tfrac12L_{b_1}(m(g_1))-\tfrac12L_{b_0}(m(g_1))=V(C(g_0))+\frac14\sum_{c\in P\setminus P_1}(\pi-w_c)L_c(m(g_1)).
\]
The last sum is positive, because the curves $c\in P\setminus P_1$ have positive length in $m(g_1)$. This is a contradiction to $V(C(g))=V(C(g_0))$.
\end{proof}

\subsection{Proof of Theorems~\ref{thm:metric} and~\ref{thm:metricbending}}\label{sec:metricbending}
Theorem~\ref{thm:metric} is the case $K=\emptyset$ of Theorem~\ref{thm:metricbending}. Let $g$ and $g'$ satisfy the assumptions of Theorem~\ref{thm:metricbending}. Since the parabolic loci are equal, all terms in~\eqref{eq:minimum} for the pairs $(g,g')$ and $(g',g)$ are finite. The sum of the two inequalities is
\[
L_{b'(g')}(m(g))+L_{b'(g)}(m(g'))\ \ge\ L_{b'(g)}(m(g))+L_{b'(g')}(m(g')).
\]
Every component of $\partial M\setminus P$ contributes equally to the two sides: on $J$ the metrics agree, and on $K$ the laminations. Hence both inequalities are equalities. If $g\notin\F$ or $g'\notin\F$, then $g=g'$ by Theorem~\ref{thm:minimum}.

Let $g,g'\in\F$ and $J\ne\emptyset$, and let $\Sigma=C(g)$ and $\Sigma'=C(g')$ with $\partial\Sigma=P\cup\gamma$ and $\partial\Sigma'=P\cup\gamma'$. Suppose first that $\partial M\setminus P$ is disconnected. By Section~\ref{sec:strata} it consists of two copies of the orientable surface $\Sigma$, and $\gamma=\gamma'=\emptyset$. The fundamental group of each of the two components is mapped isomorphically to $\pi_1(M)$. The metric $m$ on a component in $J$ determines the holonomy of $g$ and thus also $m$ on the other component. For Fuchsian metrics without geodesic boundary $c=m$. So $c(g)=c(g')$ and $g=g'$.

Suppose that $\partial M\setminus P$ is connected. Then $m(g)=m(g')$, and we write $m$ for this metric. We have $b'(g)=\pi\gamma$ and $b'(g')=\pi\gamma'$, and the equality in~\eqref{eq:minimum} for $(g,g')$ and $V^*(g)=-\frac\pi2L_\gamma(m)$ give $L_{\gamma'}(m)=L_\gamma(m)$. Consequently $\gamma$ and $\gamma'$ are both empty or both non-empty. In the second case we show that $\gamma=\gamma'$. For convex co-compact metrics this is~\cite[Lemma~6.2]{TomS}, and we repeat the argument, since the cusps have to be taken into account. The complement of $\gamma$ in $(\partial M\setminus P,m)$ is the double covering of the interior of $\Sigma$ by its two sides. Almost every geodesic of $m$ is cut by $\gamma$ into arcs of finite length. They are the lifts $a_+$ and $a_-$ to the two sides of geodesic arcs $a$ in $\Sigma$ with endpoints on $\gamma$. Let $D(a)=a_+\cup a_-$. This is a compact closed curve in $\partial M\setminus P$. The length of a geodesic multicurve is a universal multiple of the flux of the geodesic flow through it. If $\nu$ is the Liouville measure on the set of the arcs $a$, then the flux through $\gamma$ is $2\nu(\{a\})$, and the flux through $\gamma'$ is $\int\#(D(a)\cap\gamma')\,d\nu(a)$, where a crossing at a common endpoint of two arcs is counted with the factor $\frac12$ for each of them.

The curve $D(a)$ bounds the disc in $\overline M$ that lies over $a$, and it is not contractible on $\partial M$. The manifold $\overline M$ is also an interval bundle over the compact surface $\Sigma'$, and the complement of $\partial\Sigma'=P\cup\gamma'$ in $\partial M$ is the double covering of the interior of $\Sigma'$, whose fundamental groups are embedded in $\pi_1(M)$. So $D(a)$ meets $\partial\Sigma'$. If it met $\partial\Sigma'$ only once, then it would project to a closed path in $\Sigma'$ that starts at a boundary point and is contractible. The lift of such a path to the double covering is closed, whereas $D(a)$ joins the two sides over this boundary point. Therefore $D(a)$ crosses $\partial\Sigma'$ at least twice. As it does not meet $P$, it crosses $\gamma'$ at least twice, and $L_{\gamma'}(m)\ge L_\gamma(m)$.

Suppose that $\gamma'\ne\gamma$. Not every component of $\gamma'$ is a component of $\gamma$. Otherwise $\gamma'$ would be a proper part of $\gamma$, and for an essential arc $a$ in $\Sigma$ with both endpoints on a component of $\gamma\setminus\gamma'$ the curve $D(a)$ would not meet $\gamma'$. So a component of $\gamma'$ contains a geodesic segment $\beta$ in the complement of $\gamma$. Let $\alpha$ be a closed geodesic of $\Sigma$ that crosses the image of $\beta$. There is an open set of arcs $a$ with endpoints on $\gamma$ that follow $\alpha$ for three periods, since almost every geodesic of $\Sigma$ that is close to $\alpha$ over three periods meets $\gamma$ in both directions. For these arcs $D(a)$ crosses $\beta$ at least three times. Hence $L_{\gamma'}(m)>L_\gamma(m)$, a contradiction. Thus $\gamma=\gamma'$ and $b'(g)=b'(g')$. The metric $m$ and the lamination $b'$ determine the projective structure at infinity, and we get $c(g)=c(g')$ and $g=g'$. If $\gamma$ and $\gamma'$ are empty, then $b'(g)=0=b'(g')$, and the last argument applies as well.\qed

\subsection{The parabolic locus as a part of the data}\label{sec:locus}
Suppose that the data are prescribed on the components of $\partial M$: a point of $\T(S\setminus P)$, which is the metric $m$ or the conformal structure $c$, on some components $S$, and the lamination $b$ on the others.

\begin{lemma}\label{lem:locus}
If $g,g'\in\GF(M)$ have the same data, then they have the same parabolic locus, or only laminations are prescribed and $g,g'\in\F$.
\end{lemma}
\begin{proof}
On a component with the data $c$ or $m$ the cusps are determined by the data. On the other components the curves of the parabolic locus are the closed leaves of weight $\pi$ of $b$, if the metric is not Fuchsian. This proves the lemma if $g,g'\notin\F$. Let $g\in\F$. If $\partial M$ is disconnected, then the core $\Sigma$ of $g$ is a closed surface by Section~\ref{sec:strata}, the parabolic locus of $g$ is empty and $b(g)=0$. Then $g'$ has no cusps on the components with the data $c$ or $m$, and no closed leaves of $b(g')$ on the others, and its parabolic locus is empty. If $\partial M$ is connected, there is only one kind of data. For $c$ or $m$ the statement is clear. If $b(g)=b(g')$ and $g\in\F$, then either $b(g)=0$, or $b(g)=\pi\,\partial\Sigma$ with $\partial\Sigma\ne\emptyset$. In the second case let $a$ be an essential arc in $\Sigma$ with endpoints on $\partial\Sigma$. The disc in $\overline M$ over $a$ has the intersection number $2\pi$ with $b(g)$, and $b(g)$ does not satisfy the disc condition. So $g'\in\F$. If $b(g)=0$, then $b(g')=0$. In this case $\overline M$ is an interval bundle over a closed surface. If $g'$ is not Fuchsian, then its convex core has a totally geodesic boundary and positive volume, and the parabolic loci of $g$ and $g'$ are empty. By~\eqref{eq:minimum} for the pair $(g,g')$ we would have $0=V^*(g)\ge V(C(g'))>0$. Hence $g'\in\F$.
\end{proof}

If only laminations are prescribed and $g,g'\in\F$, then the parabolic loci may be different, since $\pi\,\partial\Sigma$ does not distinguish between the cusps and the geodesic boundary of $C(g)$.
\space
\section{Conformal data: infinitesimal rigidity and the local degree}\label{sec:conformal}

\subsection{One end with a fixed conformal structure}\label{sec:oneend}
For a surface $S'$ of finite type and $Z\in\cP(S')$ let $c(Z)\in\T(S')$ be the underlying conformal structure. If $S'$ is a closed surface, then
\begin{equation}\label{eq:closedconformal}
\omega(t(v),u(v))\ge0\qquad\text{for }v\in T_Z\cP(S'),\ dc(v)=0 ,
\end{equation}
by~\cite[Lemma~6.1]{TomS}. The proof in~\cite[Lemma~13.7]{TomR} uses the theorem of Kawai~\cite{Kaw96} that the kernel of $dc$ is Lagrangian for the complex symplectic form of $\cR(S')$, and the theorem of Scannell and Wolf~\cite{SW02} on grafting along a fixed lamination, both for closed surfaces. The case of surfaces with punctures follows by approximation. We do not need the case of equality.

\begin{lemma}\label{lem:conformal}
Let $S$ be a closed oriented surface of genus at least two, let $P$ be a multicurve on $S$ and $S'=S\setminus P$. The inequality~\eqref{eq:closedconformal} holds for all $Z\in\cP(S')$.
\end{lemma}
\begin{proof}
Let $(m,b)\in\T(S')\times\ML(S')$ be the coordinates of $Z$. Let $m_n\in\T(S)$ be metrics with $m_n\to m$ on $S'$ for which the curves of $P$ have length $\frac1n$, and let $Z_n\in\cP(S)$ have the coordinates $(m_n,b)$. The support of $b$ is compact in $S'$, and the projective structures $Z_n$ converge to $Z$ on compact subsets of $S'$. The underlying conformal structures $c_n=c(Z_n)$ converge to $c(Z)$ on $S'$, and the curves of $P$ are pinched, since the collars of these curves for $m_n$ are not changed by the grafting along $b$, up to a neighbourhood of the ends of the collars.

The kernel of $dc$ at $Z_n$ is the space $Q(c_n)$ of the holomorphic quadratic differentials of $(S,c_n)$. For $q\in Q(c_n)$ let $v_q$ be the corresponding variation of the holonomy. Let
\[
Q_n=\{q\in Q(c_n):d\lambda_c(v_q)=0\text{ for all }c\in P\},
\]
where $\lambda_c$ is the complex length. This is a complex subspace of dimension at least $\dim Q(c_n)-|P|$, which is the dimension of the space $Q(S')$ of the integrable holomorphic quadratic differentials of $(S',c(Z))$. These are the differentials that have at most simple poles at the punctures, and $Q(S')$ is the kernel of $dc$ at $Z$.

We claim that the spaces $Q_n$ converge to $Q(S')$, in the sense of uniform convergence on compact subsets of $S'$. Let $B\subset S'$ be a compact subsurface whose complement in $S$ consists of annuli around the curves of $P$. For large $n$ we regard $B$ as a subset of $(S,c_n)$. Choose a basis of a subspace of $Q_n$ of the dimension of $Q(S')$ that is orthonormal for the $L^2$ product on $B$. Every component of the complement of $B$ is contained in an annulus whose boundary circles lie in the interior of $B$ and which is conformally equivalent to $\{r_n<|z|<1\}$ with $r_n\to0$. If $q=q(z)\,dz^2$ there, then $z^2q(z)$ is holomorphic, and by the maximum principle its absolute value is bounded by its values on the two boundary circles, which are controlled by the $L^2$ norm on $B$, because the circles have a positive distance from the boundary of $B$. We conclude that the differentials of the basis are bounded on compact subsets of $S'$, that a subsequence converges uniformly on compact sets to holomorphic quadratic differentials on $S'$, for which $z^2q(z)$ is bounded at the punctures, and that the limits are linearly independent. So the limits have at most double poles. Let $q$ be one of the limits. For a projective structure on a punctured disc whose Schwarzian derivative is $(\frac{1-r^2}{2z^2}+O(\frac1z))dz^2$, the trace of the holonomy around the puncture is $\pm2\cos(\pi r)$. For $Z$ we have $r=0$, and the derivative of $\cos(\pi r)$ with respect to $r^2$ at $r=0$ is $-\frac12\pi^2\ne0$. The variation of the trace in the direction $v_q$ is the limit of the variations of the traces for the elements of $Q_n$, which are zero, since the trace is $\pm2\cosh(\frac12\lambda_c)$. Hence $q$ has no double poles, and $q\in Q(S')$. As the dimensions agree, the limits form a basis of $Q(S')$, which proves the claim.

Let $v\in T_Z\cP(S')$ with $dc(v)=0$. By the claim $v=v_q$ with $q=\lim q_n$ and $q_n\in Q_n$. The variations of the holonomy of $\pi_1(S')$ that are defined by $q_n$ converge to $v$, because they are given by integrals over loops in compact sets. We apply Proposition~\ref{prop:pinching} with $b_n=b$, that is, $w_n=0$, and with $v_n=v'_n=v_{q_n}$. The numbers $\omega(t(v_n),u(v_n))$ are non-negative by~\eqref{eq:closedconformal}, and they converge to $\omega(t(v),u(v))$.
\end{proof}

For convex co-compact metrics the following theorem is~\cite[Thm.~1.3]{TomS}.

\begin{theorem}\label{thm:infinitesimal}
Let $g\in\GF(M;P)\setminus\F$, and let the set of components of $\partial M\setminus P$ be the disjoint union of $I$, $J$ and $K$. If $v\in T_g\GF(M;P)$ preserves the conformal structure at infinity on $I$, the metric $m$ on $J$ and the bending lamination $b'$ on $K$ to first order, then $v=0$.
\end{theorem}
\begin{proof}
The number $G_g(v,v)$ is the sum of the contributions $\omega(t(v),u(v))$ of the components of $\partial M\setminus P$. On the components in $J$ we have $u(v)=0$, and on those in $K$ we have $t(v)=0$ by Lemma~\ref{lem:splitting}(b). For a component $S'$ in $I$ let $S$ be the component of $\partial M$ that contains it. We apply Lemma~\ref{lem:conformal} to $S\setminus P$ and to the vector that is equal to the restriction of $v$ on $S'$ and zero on the other components of $S\setminus P$. This is possible, since the lemma concerns only projective structures on $S\setminus P$ and not the manifold $M$. So the contribution of $S'$ is non-negative. We obtain $G_g(v,v)\ge0$, and $v=0$ by Theorem~\ref{thm:form}.
\end{proof}

\subsection{The local degree}\label{sec:degree}
Let $I\sqcup J\sqcup K$ be the set of components of $\partial M\setminus P$ as in Theorem~\ref{thm:infinitesimal}, and consider the continuous map
\[
\Psi_P\colon\GF(M;P)\to\T(I)\times\T(J)\times\ML(K),\qquad\Psi_P(g)=\bigl(c(g)|_I,\,m(g)|_J,\,b'(g)|_K\bigr).
\]
Here $\T(I)$ is the product of the Teichm\"uller spaces of the components in $I$, and similarly for $J$ and $K$. Both sides are manifolds of real dimension $2N$, and we choose orientations.

\begin{proposition}\label{prop:degree}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every $g\in\GF(M;P)\setminus\F$ is an isolated point of its fibre, and the local degree of $\Psi_P$ at $g$ is $1$ or $-1$.
\item The local degree is constant on every connected component of $\GF(M;P)\setminus\F$. The restriction of $\Psi_P$ to $\GF(M;P)\setminus\F$ is a local homeomorphism.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) The map $c$ is holomorphic, $m$ is of class $C^1$, and $b'$ has a tangent map in the piecewise linear charts by~Lemma~\ref{lem:ends}. Let $x$ denote vectors in a chart of $\GF(M;P)$ around $g$, and let
\begin{equation}\label{eq:tangentmap}
\mathcal L(v)=\bigl(dc(v)|_I,\,u(v)|_J,\,\dot b(v)|_K\bigr),
\end{equation}
where $\dot b(v)$ is the one-sided derivative of $b'$ in the direction $v$. In suitable charts
\begin{equation}\label{eq:uniform}
\frac1s\bigl(\Psi_P(g+sx)-\Psi_P(g)\bigr)\to\mathcal L(x)\qquad(s\to0^+)
\end{equation}
uniformly for $|x|\leq 1$. So $\mathcal L$ is continuous and positively homogeneous. It is injective: if $\mathcal L(v)=\mathcal L(w)$, then $t(v)=t(w)$ on $K$ by Lemma~\ref{lem:splitting}(b), and $v-w$ preserves $c$ on $I$, $m$ on $J$ and $b'$ on $K$ to first order, since $t$ is linear. By Theorem~\ref{thm:infinitesimal} $v=w$. A continuous, injective and positively homogeneous map from $\R^{2N}$ to itself is open by invariance of domain and proper, and therefore a homeomorphism. Its degree is $1$ or $-1$. On the unit sphere $|\mathcal L|$ has a positive minimum. By~\eqref{eq:uniform} there is $s_0>0$ such that for $0<s\le s_0$ the maps $x\mapsto\frac1s(\Psi_P(g+sx)-\Psi_P(g))$ and $\mathcal L$ are homotopic on the unit sphere as maps to $\R^{2N}\setminus\{0\}$. So $g$ is isolated in its fibre, and the local degree of $\Psi_P$ at $g$ is that of $\mathcal L$.

(b) By Lemma~\ref{lem:splitting}(b) we have $\mathcal L=(\id\times\id\times\mathfrak B^{-1})\circ\mathcal L'$ with the linear map
\[
\mathcal L'(v)=\bigl(dc(v)|_I,\,u(v)|_J,\,t(v)|_K\bigr),
\]
which is an isomorphism and depends continuously on $g$. The sign of its determinant is locally constant. We show that the degree of the homeomorphism $\mathfrak B\colon T_b\ML(S')\to T_m\T(S')$ is constant on $\T(S')\times\ML(S')$ for every component $S'$ in $K$. The map $\varphi$ is a local homeomorphism between oriented manifolds, and $\T(S')\times\ML(S')$ is connected, so that its local degree is constant. As in the proof of~(a), the local degree of $\varphi$ is the degree of its tangent map $(u,\dot b)\mapsto Au+iA\,\mathfrak B(\dot b)$. The orientation of $T\cR(S')$ for which the isomorphism $(u,t)\mapsto Au+iAt$ preserves the orientation differs from the orientation as a complex vector space by a sign that depends only on the dimension. So the degree of $\mathfrak B$ is constant.

Let $g\in\GF(M;P)\setminus\F$ and let $\epsilon$ be the local degree at $g$. There is a small ball around $g$ that does not meet $\F$, contains no other point of the fibre in its closure, and on which the local degree is $\epsilon$. Values close to $\Psi_P(g)$ have preimages in this ball with the total degree $\epsilon$. As each of them contributes $\epsilon$, there is exactly one. So $\Psi_P$ is injective near $g$ and hence a local homeomorphism.
\end{proof}
\space
\section{Conformal structures and metrics}\label{sec:global}

\subsection{Short curves and quasiconformal maps}\label{sec:short}
Let $(M,g)=\HH^3/\Gamma$ with $g\in\GF(M)$, let $\Lambda$ be the limit set of $\Gamma$ and $\Omega$ its complement in the sphere at infinity. The surface $\Omega/\Gamma$ is the conformal boundary at infinity. By a theorem of Bridgeman and Canary~\cite[Cor.~1.9]{BC10} there is a function $K_0\colon(0,\infty)\to(1,\infty)$ such that the following holds. If $\nu>0$ is a lower bound for the injectivity radius of $\Omega$ in its Poincar\'e metric, then there is a $K_0(\nu)$-quasiconformal map from $\Omega/\Gamma$ to the boundary of the convex core that is homotopic to the nearest point retraction. In particular the Teichm\"uller distance satisfies
\begin{equation}\label{eq:qc}
d_\T(c(g),m(g))\le\tfrac12\log K_0(\nu).
\end{equation}

We need a lower bound for the injectivity radius in terms of the metric $m(g)$.

\begin{lemma}\label{lem:injectivity}
For every $\delta>0$ there is $\nu>0$ with the following property. Let $g\in\GF(M;P)$, let $S'$ be a component of $\partial M\setminus P$ and $\Omega_0$ a component of $\Omega$ that lies over $S'$. Suppose that every closed curve on $S'$ that is contractible in $M$ but not on $S'$ has length at least $\delta$ in $m(g)$. Then the injectivity radius of $\Omega_0$ is at least $\nu$.
\end{lemma}
\begin{proof}
The limit set $\Lambda$ is perfect, and $\Omega_0$ has no punctures. If the injectivity radius of $\Omega_0$ is small at some point, then there is a short primitive closed geodesic in $\Omega_0$. It is simple by the collar lemma, and its collar is an annulus $A\subset\Omega_0$ of large modulus. Both components of the complement of $A$ in the sphere contain points of $\Lambda$, since the geodesic is not contractible in $\Omega_0$. We normalize such that these components $X_1$ and $X_2$ contain $0$ and $\infty$, respectively. Let $r_1$ be the maximum of $|z|$ on $X_1$ and $r_2$ the minimum of $|z|$ on $X_2$. By Teichm\"uller's theorem on extremal ring domains~\cite[Ch.~4]{Ahl73} the modulus of $A$ is bounded by a function of $r_2/r_1$ if $r_2\geq r_1$, and by a constant otherwise. So $r_2/r_1$ is large, and we put $r_2/r_1=\varrho^2$. The round annulus $\{r_1<|z|<r_2\}$ is contained in $A$ and hence in $\Omega_0$.

Let $E$ be the hyperbolic plane whose boundary is the circle $|z|=(r_1r_2)^{1/2}$. The convex hull of $\Lambda$ is contained in the convex hull of $\{|z|\le r_1\}\cup\{|z|\ge r_2\}$, whose intersection with $E$ is a disc around the point on the axis from $0$ to $\infty$. Indeed, for every $\phi$ the convex hull of $\Lambda$ does not meet the half-space over the open round disc that has the segment from $r_1e^{i\phi}$ to $r_2e^{i\phi}$ as a diameter, because this disc is contained in $\{r_1<|z|<r_2\}$. If $r_1r_2=1$, these half-spaces cover the points of the unit hemisphere $E$ whose Euclidean distance from the axis is larger than $2(\varrho+\varrho^{-1})^{-1}$. So the hyperbolic radius of the disc is at most $C/\varrho$ with a universal constant $C$. Let $X$ be the intersection of $E$ with the convex hull of $\Lambda$. It is compact and convex, and not empty, because $\Lambda$ has points on both sides of $E$. The boundary of $X$ has length at most $C'/\varrho$, where a segment is counted twice if $X$ has no interior points in $E$. If $X$ were a point, then the convex hull would be contained in a geodesic, and $\Gamma$ would be elementary.

The set $E\setminus X$ is connected and disjoint from the convex hull of $\Lambda$, and its boundary at infinity is a circle in $\Omega_0$. So $\partial X$ is contained in the component of the boundary of the convex hull that faces $\Omega_0$. This closed curve separates points of $\Lambda$ in the sphere that consists of $\Lambda$ and of the boundary of the convex hull, and it is not contractible in this component of the boundary. If the convex hull is contained in a plane, the boundary is again understood as two copies of the hull. The projection of $\partial X$ to $M$ is a closed curve on the boundary of the convex core in the part that belongs to $S'$. It is contractible in $M$, but not on $S'$. By assumption $\delta\le C'/\varrho$. So $\varrho$ and the modulus of $A$ are bounded, and the length of the short geodesic is bounded from below.
\end{proof}

\begin{proposition}\label{prop:proper}
Let the set of components of $\partial M\setminus P$ be the disjoint union of $I$ and $J$. The map $(c|_I,m|_J)\colon\GF(M;P)\to\T(\partial M\setminus P)$ is proper.
\end{proposition}
\begin{proof}
Let $g_n\in\GF(M;P)$ be such that $c(g_n)|_I$ and $m(g_n)|_J$ stay in compact sets. A closed curve on a component $S'$ in $J$ that is contractible in $M$ but not on $S'$ is not homotopic to a multiple of a puncture, since the curves of $P$ are not contractible in $M$ and have infinite order in $\pi_1(M)$. The lengths of these curves in $m(g_n)$ are bounded from below, and by Lemma~\ref{lem:injectivity} so are the injectivity radii of the components of $\Omega$ over the components in $J$. A short closed geodesic in a component of $\Omega$ over a component $S'$ in $I$ projects to a closed geodesic on $S'$ of the same length, for the hyperbolic metric in the conformal class $c(g_n)$. These lengths are bounded from below as well. So the injectivity radius of $\Omega$ is bounded from below uniformly in $n$, and by~\eqref{eq:qc} the distances of $c(g_n)$ and $m(g_n)$ in $\T(\partial M\setminus P)$ are bounded. Hence $c(g_n)$ stays in a compact set, and so does $g_n$ by the theorem of Ahlfors and Bers.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:homeo}}\label{sec:proofhomeo}
Let $\Psi=(c|_I,m|_J)$. It is a proper map of class $C^1$ by Proposition~\ref{prop:proper} and~Lemma~\ref{lem:ends}. At $g\in\GF(M;P)\setminus\F$ its differential is injective by Theorem~\ref{thm:infinitesimal}, and $\Psi$ is a local diffeomorphism there. The spaces $\GF(M;P)$ and $\T(\partial M\setminus P)$ are cells of the same dimension.

If $\GF(M;P)\cap\F=\emptyset$, then $\Psi$ is a proper local diffeomorphism between connected manifolds and hence a covering. As the target is simply connected, $\Psi$ is a diffeomorphism.

Suppose that $\GF(M;P)$ contains a Fuchsian metric and that $J=\emptyset$ or $I=\emptyset$. In the first case $\Psi=c$, and the statement is the theorem of Ahlfors and Bers. In the second case $\Psi=m$ is injective by Theorem~\ref{thm:metric}. It is an open map by invariance of domain, and it is proper. Hence it is a homeomorphism, and off $\F$ it is a diffeomorphism onto its image.

Suppose finally that $\GF(M;P)$ contains a Fuchsian metric and that $I$ and $J$ are not empty. Then $\partial M\setminus P$ is disconnected. By Section~\ref{sec:strata} we have $M=S\times\R$, where the punctures of $S$, if there are any, define $P$, and $\partial M\setminus P$ consists of the two copies $S_+$ and $S_-$ of $S$. We may assume that $I=\{S_+\}$ and $J=\{S_-\}$. The Fuchsian metrics in $\GF(M;P)$ are those with core $S$, by the same section. We show that the differential of $\Psi$ is an isomorphism also at $g\in\F$. The holonomy $\rho$ of $g$ is the holonomy of the pleated surface $\varphi(m,0)$ with $m=m(g)$, and the tangent space $T_g\GF(M;P)$ is identified with $T_\rho\cR(S)$. Let $v=Au+iAt$ be the decomposition in Lemma~\ref{lem:splitting} for the projective structure on $S_+$. For the end that faces $S_-$, the pleated surface is parametrized by $S$ with the opposite orientation. This corresponds to the complex conjugate representation, for which the vector $v$ is replaced by $\bar v=Au-iAt$, as $A$ is real at the point $(m,0)$. Hence
\[
dm|_{S_-}(v)=u .
\]
Near the Fuchsian structure of $m$ the map $c|_{S_+}$ is a holomorphic function on $\cR(S)$ whose restriction to the totally real submanifold $\T(S)$ is the identity. If $\mathcal J$ denotes the complex structure of $\T(S)$ for the orientation of $S_+$, then
\[
dc|_{S_+}(v)=u+\mathcal Jt .
\]
The map $v\mapsto(u+\mathcal Jt,u)$ is an isomorphism. So $\Psi$ is a proper local diffeomorphism on all of $\GF(M;P)$, and as before it is a covering of a cell and therefore a diffeomorphism.\qed
\space
\section{Bending laminations together with other data}\label{sec:product}

In this section we prove Theorems~\ref{thm:mixed} and~\ref{thm:product}. The main step is the compactness statement in Theorem~\ref{thm:product}(b). A sequence of metrics for which it fails would produce, near a piece in $I$ or $J$, two support planes of the convex hull that almost agree and have opposite normals, or a leaf along which the surface is folded. We show, using also the data on the other pieces, that then the whole convex core collapses to a surface, and that this is excluded by the lamination on $K$.

As in the introduction, the components of $\partial M\setminus P$ are called the pieces of $\partial M$. For $h\in\GF(M;P)\setminus\F$ let $\Gamma_h$ be the image of the holonomy $\rho_h$, and let $C_h\subset\HH^3$ be the convex hull of its limit set. It has interior points, and $\partial C_h/\Gamma_h$ is homeomorphic to $\partial M\setminus P$. Let $S'$ be a piece and $Y$ a component of $\partial C_h$ that lies over $S'$. The path metric of $Y$ is the lift of the metric $m(h)|_{S'}$. The universal covering $f\colon\HH^2\to Y$ is a pleated surface with the metric $m(h)|_{S'}$ and the bending lamination $b'(h)|_{S'}$, and it is equivariant for the restriction of $\rho_h$ to $\pi_1(S')$. A closed curve on $S'$ that is contractible in $M$, but not on $S'$, is called a \emph{meridian} of $S'$. Since the curves of $P$ have infinite order in $\pi_1(M)$, a meridian is not homotopic to a multiple of a puncture. For a sequence $h_n$ we write $\rho_n$, $\Gamma_n$, $C_n$, $Y_n$ and $f_n$.

\subsection{Curves with small bending}\label{sec:smallbending}
The estimates in the following lemma are well known in similar forms; see~\cite[Lemmas~3.10 and~3.11]{Lec08} and~\cite[Prop.~5.1]{Ser05}. We include a proof.

\begin{lemma}\label{lem:smallbending}
There are constants $\eps_0>0$ and $C>0$ with the following property. Let $f$ be a pleated surface, let $\sigma$ be a complete geodesic of $\HH^2$, and suppose that the bending measure of every segment of $\sigma$ of length $1$ is at most $\eps\le\eps_0$. Let $\alpha(t)=f(\sigma(t))$, where $t$ is the arc length. Then
\[
d(\alpha(s),\alpha(t))\ge\tfrac12|s-t|
\]
for all $s,t$. The curve $\alpha$ has two different endpoints at infinity, it is contained in the neighbourhood of radius $C\eps$ of the geodesic $A$ that joins them, and every point of $A$ has distance at most $C\eps$ from $\alpha$. If $\alpha$ is invariant under an isometry $\varphi$ that acts on it as a translation by $l>0$, then $\varphi$ is loxodromic with the axis $A$, and its translation length is at least $\frac l2$.
\end{lemma}
\begin{proof}
The curve $\alpha$ is a locally uniform limit of polygons, parametrized by arc length, for which the sum of the exterior angles over a segment of length $1$ is at most $\frac{11}{10}\eps$; see~\cite{EM87} and~\cite[Prop.~4.6 and proof of Lemma~4.7]{Dul26}. So, after changing $C$ and $\eps_0$, it is sufficient to prove the inequalities for a polygon $\alpha$ for which these sums are at most $\eps$. Let $x=\alpha(s)$. For $t>s$ let $r(t)=d(x,\alpha(t))$, and let $\phi(t)$ be the angle between $\alpha'(t)$ and the gradient of the distance from $x$. On the edges we have $r'=\cos\phi$ and
\[
\phi'=-\coth(r)\sin\phi\le-\sin\phi ,
\]
and at a vertex $\phi$ increases at most by the exterior angle. Near $t=s$ we have $\phi=0$. We claim that $\phi\le3\eps$ for all $t>s$. Otherwise let $t$ be the first parameter at which this is false. Let $t_0$ be the supremum of the parameters in $(s,t]$ at which the left limit of $\phi$ is at most $\frac32\eps$. Between $t_0$ and $t$ we have $\frac32\eps\le\phi\le3\eps$ and hence $\sin\phi\ge\frac75\eps$, if $\eps_0$ is small. The jumps in $[t_0,t]$ add up to at most $\eps(t-t_0+1)$. So the value after the jump at $t$ is at most
\[
\tfrac32\eps+\eps(t-t_0+1)-\tfrac75\eps(t-t_0)\le\tfrac52\eps ,
\]
a contradiction. Therefore $r'\ge\cos3\eps\ge\frac12$, which proves the first inequality. In particular $\alpha$ is a quasi-geodesic and has two different endpoints at infinity.

If we apply the claim to the curve $\alpha$ with the opposite direction, starting at $\alpha(t)$, we see that the geodesic from $x$ to $\alpha(t)$ forms an angle of at most $3\eps$ with the right tangent vector of $\alpha$ at $x$. In the same way the geodesics from $x$ to the points $\alpha(t)$ with $t<s$ form an angle of at most $3\eps$ with the left tangent vector $-\alpha'(s^-)$. For $t\to\pm\infty$ we conclude that the two rays from $x$ to the endpoints of $\alpha$ form an angle $\psi\ge\pi-7\eps$. Since $\cosh d(x,A)=1/\sin\frac\psi2$, we obtain $d(x,A)\le C\eps$. The orthogonal projection of $\alpha$ to $A$ is continuous and joins the endpoints of $A$, so that it is onto. These estimates pass to the limit.

If $\alpha$ is invariant under $\varphi$ as in the last statement, then $d(x,\varphi^k(x))\ge\frac{kl}2$ for all $k>0$. So the translation length of $\varphi$ is at least $\frac l2$. The endpoints of $\alpha$ are the fixed points of $\varphi$, and $A$ is the axis.
\end{proof}

\begin{lemma}\label{lem:inscribed}
Let $f$ be a pleated surface and $\sigma$ a segment of a geodesic of $\HH^2$, or one period of a complete geodesic on which $f$ is periodic, so that $f(\sigma)$ is a closed curve. If a polygon is inscribed in the curve $f(\sigma)$, then the sum of its exterior angles is at most the bending measure of $\sigma$. Here the angles at the two ends of a segment are not counted. The sum of the exterior angles of a triangle is $2\pi$ plus its area.
\end{lemma}
\begin{proof}
Suppose that a vertex $v$ of a polygon with the neighbouring vertices $u$ and $w$ is left out. The exterior angle at $v$ is $\pi-\angle v\ge\angle u+\angle w$, where the angles are those of the triangle $uvw$, and the exterior angles at $u$ and $w$ increase by at most $\angle u$ and $\angle w$. So the sum of the exterior angles does not increase if vertices are left out. The curve $f(\sigma)$ is a limit of polygons for which the upper limit of the sums of the exterior angles is at most the bending measure of $\sigma$. A polygon inscribed in $f(\sigma)$ is a limit of polygons that are inscribed in them. This proves the first statement, and the second one is the theorem of Gauss and Bonnet.
\end{proof}

\subsection{Bounds for a single piece}\label{sec:onepiece}

\begin{lemma}\label{lem:thick}
Let $S'$ be a connected surface of finite type with $\chi(S')<0$. Let $x_n$ stay in a compact subset of $\T(S')$, let $y_n\in\T(S')$, and suppose that $\ell_{x_n}(a)\le C\ell_{y_n}(a)$ for all closed curves $a$ on $S'$, with a constant $C$. Then $y_n$ stays in a compact subset of $\T(S')$.
\end{lemma}
\begin{proof}
If $S'$ is a sphere with three punctures, then $\T(S')$ is a point. In the other cases the lengths of the closed curves that are not peripheral are bounded from below by a positive number for the metrics $x_n$, and hence also for the metrics $y_n$. By Mumford's compactness theorem~\cite{Mum71}, see~\cite{Ber72} for surfaces with punctures, there are mapping classes $\varphi_n$ of $S'$ such that $\varphi_n(y_n)$ stays in a compact subset of $\T(S')$. We choose finitely many simple closed curves $a_i$ on $S'$ such that a mapping class that fixes all $a_i$ belongs to a finite group. The numbers $\ell_{y_n}(\varphi_n^{-1}(a_i))=\ell_{\varphi_n(y_n)}(a_i)$ are bounded, and so are the numbers $\ell_{x_n}(\varphi_n^{-1}(a_i))$. As $x_n$ stays in a compact set, there are only finitely many curves among the $\varphi_n^{-1}(a_i)$. So there are only finitely many mapping classes among the $\varphi_n$.
\end{proof}

\begin{lemma}\label{lem:onepiece}
Let $h\in\GF(M;P)\setminus\F$, let $S'$ be a piece of $\partial M$ and $\Omega_0$ a component of the domain of discontinuity of $\Gamma_h$ that lies over $S'$. Let $m=m(h)|_{S'}$ and $c=c(h)|_{S'}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $\nu>0$ be a lower bound for the injectivity radius of $\Omega_0$. Then $\ell_m(a)\le C\ell_c(a)$ for all closed curves $a$ on $S'$, and the Schwarzian derivative of the projective structure at infinity on $S'$ with respect to the Fuchsian structure of $c$ is bounded by $C$ in the hyperbolic metric of $c$. The constant $C\ge1$ depends only on $\nu$.
\item There is a universal function $w$ with $w(\eps)\to0$ for $\eps\to0$ such that $\ell_m(\mu)\le w(\ell_c(\mu))$ for all simple meridians $\mu$ of $S'$ for which $\ell_c(\mu)$ is smaller than a universal constant.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The component of $\partial C_h$ that faces $\Omega_0$ is the boundary of the convex hull of the complement of $\Omega_0$. Indeed, both are defined by the round discs in $\Omega_0$ whose boundary circles contain at least two points of the limit set. By a theorem of Bridgeman and Canary~\cite[Cor.~1.2]{BC10} the nearest point retraction from $\Omega_0$ to this surface is Lipschitz for the Poincar\'e metric, with a constant that depends only on $\nu$. It is equivariant and induces the marking. This implies the first statement. The developing map of the projective structure is the universal covering of $\Omega_0$, and it is injective on every disc of radius $\nu$ in $\HH^2$. By Nehari's theorem~\cite{Neh49}, applied to such a disc, its Schwarzian derivative at the centre is bounded by a constant that depends only on $\nu$.

(b) The curve $\mu$ lifts to a simple closed curve in $\Omega_0$, and its geodesic representative in $\Omega_0$ has the length $\eps=\ell_c(\mu)$. As in the proof of Lemma~\ref{lem:injectivity} the collar of this geodesic contains a round annulus $\{r_1<|z|<r_2\}$ with $r_2/r_1=\varrho^2$, where $\varrho\to\infty$ for $\eps\to0$, and the plane $E$ over the circle $|z|=(r_1r_2)^{1/2}$ intersects $C_h$ in a compact convex set $X$, whose boundary has the length at most $C'/\varrho$. Since $C_h$ has interior points and the limit set has points on both sides of $E$, the set $X$ has interior points in $E$. The set $E\setminus X$ together with the circle is an annulus that does not meet the interior of $C_h$, and it is contained in the closure of the region that faces $\Omega_0$. The nearest point retraction to $C_h$ is defined and continuous on this annulus, and it is the identity on $\partial X$. So it defines a homotopy, in the component of $\partial C_h$ that faces $\Omega_0$, between $\partial X$ and the image of the circle. The circle separates the boundary components of the collar and is homotopic in it to the core. Therefore the projection of $\partial X$ to $S'$ is freely homotopic to $\mu$, and $\ell_m(\mu)\le C'/\varrho$.
\end{proof}

\begin{lemma}\label{lem:boundedbending}
Let $S'$ be a piece of $\partial M$, and let $h_n\in\GF(M;P)\setminus\F$ be such that $m(h_n)|_{S'}$ stays in a compact subset of $\T(S')$. Then $c(h_n)|_{S'}$ stays in a compact subset of $\T(S')$ and $b'(h_n)|_{S'}$ in a compact subset of $\ML(S')$.
\end{lemma}
\begin{proof}
The lengths of the meridians of $S'$ in $m(h_n)$ are bounded from below, since meridians are not peripheral. By Lemma~\ref{lem:injectivity}, which concerns a single component of the domain of discontinuity, the injectivity radii of the components over $S'$ are bounded from below. By Lemma~\ref{lem:onepiece}(a) we can apply Lemma~\ref{lem:thick} to $x_n=m(h_n)|_{S'}$ and $y_n=c(h_n)|_{S'}$. So $c(h_n)|_{S'}$ stays in a compact set. The bounded holomorphic quadratic differentials form vector spaces of finite dimension over the points of $\T(S')$, and it follows from the bound for the Schwarzian derivatives that the projective structures on $S'$ stay in a compact subset of $\cP(S')$. The assertion on $b'(h_n)$ follows from Thurston's homeomorphism $\cP(S')\to\T(S')\times\ML(S')$.
\end{proof}

\subsection{Limits of convex hulls}\label{sec:collapse}
We first describe the convex hull near a cusp of rank one. Let $h\in\GF(M;P)\setminus\F$ and let $p$ be a component of $P$. In a hyperbolic surface of finite area, compactly supported geodesic laminations do not meet the neighbourhood of a puncture that is bounded by the horocycle of length $1$, and the same is true for simple closed geodesics. So these neighbourhoods are not bent. We use the coordinates $(x,y,t)$ in the upper half-space, with $t>0$ and $z=x+iy$, and normalize $\rho_h$ such that a lift of $p$ has the holonomy $z\mapsto z+1$.

\begin{lemma}\label{lem:cusp}
After a further normalization by a translation of $z$, and by the rotation $z\mapsto-z$ if necessary, there is $d>0$ with the following properties. The half-planes $\{y=0,t\ge1\}$ and $\{y=d,t\ge1\}$ are contained in $\partial C_h$ and cover the neighbourhoods of the punctures on the two sides of $p$ that are bounded by the horocycles of length $1$. The planes $\{y=0\}$ and $\{y=d\}$ are support planes of $C_h$. Moreover
\[
\{0\le y\le d,\ t^2\ge1+\tfrac{d^2}4\}\ \subset\ C_h\cap\{t\ge1\}\ \subset\ \{0\le y\le d\} .
\]
\end{lemma}
\begin{proof}
The neighbourhood of the puncture on each side of $p$ is totally geodesic in $C_h$, and its lift at $\infty$ is a vertical half-plane that is invariant under $z\mapsto z+1$. The horocycle of length $1$ is at the height $t=1$. The two half-planes are different, since $C_h$ has interior points. This proves the first two statements and the second inclusion. Since $\infty$ belongs to the limit set, $C_h$ contains the vertical ray over each of its points. Let $(x,y,t)$ be a boundary point of $C_h$ with $0<y<d$. A support plane at this point is not vertical, because it would have the form $\{y=\mathrm{const}\}$ and separate the two half-planes in $\partial C_h$. So it is a hemisphere with a centre $z_0=x_0+iy_0$ and a radius $r$, and $C_h$ lies outside of it. As the points $(x_0,0,1)$ and $(x_0,d,1)$ belong to $C_h$, we have $r^2\le1+y_0^2$ and $r^2\le1+(d-y_0)^2$. If $y_0\le\frac d2$, then
\[
t^2\le r^2-(y-y_0)^2\le1+2yy_0-y^2\le1+y(d-y)\le1+\tfrac{d^2}4 .
\]
If $y_0\ge\frac d2$, we use the second bound for $r$ and exchange the roles of the two sides. So there are no boundary points of $C_h$ with $0<y<d$ and $t^2>1+\frac{d^2}4$, and the first inclusion follows.
\end{proof}

Let $h_n\in\GF(M;P)\setminus\F$, and let $S'$ be a piece of $\partial M$ such that $m(h_n)|_{S'}\to m_\infty$ in $\T(S')$ and $b'(h_n)|_{S'}\to b_\infty$ in $\ML(S')$. We can normalize the holonomies such that the pleated surfaces $f_n\colon\HH^2\to\partial C_n$ over $S'$ converge locally uniformly to the pleated surface $f_\infty$ defined by $(m_\infty,b_\infty)$. Then the representations $\rho_n|_{\pi_1(S')}$ converge to the holonomy $\rho_\infty$ of $f_\infty$. After passing to a subsequence, the sets $C_n$ converge to a closed convex set $C_\infty\subset\HH^3$, with respect to the Hausdorff distance on compact sets. It contains the image of $f_\infty$. If two sequences of support half-spaces of $C_n$ converge to half-spaces with the same boundary plane $E$ and opposite normals, then $C_\infty\subset E$.

The next lemma is close to a part of the proof of~\cite[Lemma~19]{BO04}.

\begin{lemma}\label{lem:fold}
In this situation let $l$ be a leaf of $b_\infty$ with the atomic weight $w\ge\pi$. Then $w=\pi$, and $C_\infty$ is contained in a plane $E$ and in one of the half-planes of $E$ that are bounded by $f_\infty(l)$.
\end{lemma}
\begin{proof}
We choose geodesic arcs $k_n$ in the surfaces with the metrics $m(h_n)|_{S'}$ that cross the geodesics close to $l$, such that the $b'(h_n)$-measure of $k_n$ converges to $w$ and the length of $k_n$ tends to zero, and we lift them to $\HH^2$. Consider the support planes of $C_n$ along $f_n(k_n)$, where at points on leaves with positive weight all intermediate support planes are included. They are obtained from the first one by the successive rotations about the images of the leaves that cross $k_n$. There are leaves that cross $k_n$ and converge to $l$. The other leaves that cross $k_n$ are disjoint from these, and the length of $k_n$ tends to zero, so that they converge to $l$ as well. Since the leaves are disjoint and $k_n$ is short, their directions, oriented from the right to the left of $k_n$, are close to each other as oriented directions, also if the angles with $k_n$ are small. Hence all rotations have the same sense. So the images of all these leaves converge to $f_\infty(l)$, and the sum of the angles converges to $w$. Therefore the support plane that is reached after a rotation by the total angle $\theta\in[0,w]$ converges to the plane obtained from the limit of the first one by the rotation about $f_\infty(l)$ by $\theta$. The set $C_\infty$ is contained in the limits of all corresponding half-spaces. If $w>\pi$, their intersection is $f_\infty(l)$, which is impossible, since $C_\infty$ contains the image of $f_\infty$. If $w=\pi$, their intersection is a half-plane that is bounded by $f_\infty(l)$.
\end{proof}

If the holonomies converge on the whole group $\pi_1(M)$, then the following statement is related to~\cite[Lemmas~19 and~20]{BO04} and~\cite[Lemma~4.4 and Claim~4.6]{Lec25}, where it is used that $M$ is an interval bundle if the image of a limit pleated surface, or the intersection of the limits of the support half-spaces, is contained in a plane. We assume only that the metric and the bending lamination converge on one piece, and that the convex hulls do not become arbitrarily wide in the cusps of this piece. The second assumption is necessary; see Remark~\ref{rem:width}.

\begin{lemma}\label{lem:collapse}
In the situation described before Lemma~\ref{lem:fold} suppose that $C_\infty$ is contained in a plane $E$, and that for every puncture of $S'$ the numbers $d$ in Lemma~\ref{lem:cusp} for the metrics $h_n$ are bounded. Then $\partial M\setminus P$ is connected, or $M=S\times\R$ for a surface $S$ whose punctures, if there are any, define $P$, the piece $S'$ is one of the two copies of $S$, and a subsequence of $h_n$ converges in $\GF(M;P)$ to a Fuchsian metric.
\end{lemma}
\begin{proof}
\emph{Step 1. The limit surface.} Let $x\in\HH^2$ be a point that is not on a leaf of $b_\infty$ of atomic weight at least $\pi$. Then a neighbourhood of $x$ is mapped by $f_\infty$ homeomorphically onto a graph over an open subset of a plane, since the outward normals at $x$ lie in an open half-space of the tangent space. The image is contained in $E$, and by invariance of domain it is open in $E$. As $f_\infty$ preserves the lengths of paths, it is a local isometry to $E$ near $x$, and $x$ does not belong to the support of $b_\infty$. So by Lemma~\ref{lem:fold} the lamination $b_\infty$ consists of leaves of atomic weight $\pi$, and these are closed. Hence $b_\infty=\pi\gamma$ with a multicurve $\gamma$ on $S'$, which may be empty.

Let $F$ be a component of the complement of $\gamma$ in $(S',m_\infty)$, completed by its geodesic boundary. If $\gamma=\emptyset$, then $F=S'$. Let $\widetilde F\subset\HH^2$ be a component of the preimage of $F$ and $\Delta\subset\pi_1(S')$ its stabilizer. The map $f_\infty$ is an isometry of $\widetilde F$ onto a closed convex subset of $E$, which is bounded by the geodesics $f_\infty(l)$ for the boundary lines $l$ of $\widetilde F$, or is equal to $E$. By Lemma~\ref{lem:fold}, applied to these lines, $C_\infty$ is contained in the half-planes of $E$ that are bounded by $f_\infty(l)$ and contain $f_\infty(\widetilde F)$. Therefore
\begin{equation}\label{eq:Cinfty}
C_\infty=f_\infty(\widetilde F),
\end{equation}
and $\rho_\infty(\Delta)$ acts on $C_\infty$ with the quotient $F$, which has finite area.

\emph{Step 2. The convex core is covered by a neighbourhood of $F$.} The punctures of $F$ are punctures of $S'$. For each of them we consider the coordinates of Lemma~\ref{lem:cusp} for $h_n$, with $y=0$ on the side of $S'$, and the number $d_n$. These normalizations differ from the given one by isometries that converge. In these coordinates $E$ is the plane $\{y=0\}$. The points $(0,d_n,1)$ belong to $C_n$, the sequence $(d_n)$ is bounded by assumption, and $C_\infty\subset E$. Therefore $d_n\to0$. Let $B_{i,n}$, for the finitely many punctures of $F$, be the open horoballs $\{t>1\}$ in these coordinates, let $B_i$ be their limits, and let $B_i'\subset B_i$ be the horoballs $\{t\ge2\}$. We choose a compact set $D_0\subset C_\infty$ such that the sets $\rho_\infty(\tau)(D_0)$ and $\rho_\infty(\tau)(C_\infty\cap B_i')$ with $\tau\in\Delta$ cover $C_\infty$. If $C_\infty\neq E$, we choose $D_0$ such that it meets the boundary of $C_\infty$. For $r>0$ let $N_r(D_0)$ be the open neighbourhood of $D_0$ of radius $r$ in $\HH^3$, and let
\[
X_n=\rho_n(\Delta)\Bigl(\bigl(C_n\cap N_1(D_0)\bigr)\cup\bigcup_i\bigl(C_n\cap B_{i,n}\bigr)\Bigr)\subset C_n .
\]
We claim that $X_n=C_n$ for large $n$. The set $X_n$ is not empty and open in $C_n$. Since $C_n$ is connected, we have to show that it is closed in $C_n$.

For every $\delta>0$ and all large $n$ the points of $C_n\cap N_2(D_0)$ have distance at most $\delta$ from $C_\infty$. Let $q\in C_n$ be a point in the closure of $N_1(D_0)$, and let $z\in C_\infty$ with $d(q,z)\le\delta$. Then $z$ lies in $\rho_\infty(\tau)(D_0)$ or in $\rho_\infty(\tau)(B'_i)$ for some $\tau$ in a finite subset of $\Delta$ that does not depend on $q$ and $n$, because $\Delta$ acts properly discontinuously on $C_\infty$. We have $\rho_n(\tau)\to\rho_\infty(\tau)$ and $B_{i,n}\to B_i$. If $\delta$ is small and $n$ is large, it follows that $q$ lies in $\rho_n(\tau)(N_1(D_0))$ or in $\rho_n(\tau)(B_{i,n})$, and $q\in X_n$. By Lemma~\ref{lem:cusp} the set $C_n\cap\partial B_{i,n}$ is contained in the strip $\{0\le y\le d_n,t=1\}$. As $d_n\to0$, every point of it is close to a point of $C_\infty\cap\partial B_i$, and for large $n$ it is contained in $X_n$ as well.

Now let $q\in C_n$ be a limit of points of $X_n$. The horoballs $\{t>1\}$ at the fixed points of the parabolic elements that correspond to $P$ are disjoint or equal by the lemma of Shimizu and Leutbecher, since the shortest translation length at the height $t=1$ is $1$. So they form a locally finite family. The set $N_1(D_0)$ is bounded, and $\Gamma_n$ is discrete, so that the translates of $N_1(D_0)$ are locally finite, too. Hence $q$ lies in the closure of one of the translates of $C_n\cap N_1(D_0)$ or of $C_n\cap B_{i,n}$, and by the preceding paragraph $q\in X_n$. This proves the claim.

\emph{Step 3. The components of $\partial C_n$.} For a point $z$ in the interior of $C_\infty$ in $E$ let $N_z$ be the geodesic through $z$ that is orthogonal to $E$. There is a triangle in $C_\infty$ that contains $z$ in its interior, and $C_n$ contains points that converge to its vertices. So $N_z\cap C_n$ contains points that converge to $z$, and no plane that contains $N_z$ is a support plane of $C_n$ for large $n$. Hence $N_z$ meets the interior of $C_n$. The set $N_z\cap C_n$ is connected, and it does not contain points at the distance $\frac12$ from $z$, because these have the distance $\frac12$ from $E$. Thus it is a segment with two different endpoints $z^+$ and $z^-$, which converge to $z$, and $N_z\cap\partial C_n=\{z^+,z^-\}$. Here $z^+$ lies on a fixed side of $z^-$. If $Q$ is a compact connected subset of the interior of $C_\infty$, then for large $n$ these statements hold for all $z\in Q$, the points $z^\pm$ depend continuously on $z$, and the points $z^+$ with $z\in Q$ lie in one component of $\partial C_n$, and so do the points $z^-$.

We fix a point $z_0$ in the interior of $C_\infty$. We claim that for large $n$ every component of $\partial C_n$ is the image under an element of $\rho_n(\Delta)$ of the component that contains $z_0^+$ or of the component that contains $z_0^-$. If $C_\infty\ne E$, we claim in addition that $z_0^+$ and $z_0^-$ lie in the same component.

Only finitely many boundary lines of $C_\infty$ meet the closure of $N_3(D_0)$, and they are disjoint. Let $\eta\in(0,\frac1{20})$ be so small that their neighbourhoods of radius $10\eta$ are disjoint in $N_3(D_0)$. Let $Q$ be a compact connected subset of the interior of $C_\infty$ that contains $z_0$ and all points of $C_\infty$ in the closure of $N_2(D_0)$ whose distance from the boundary of $C_\infty$ is at least $\eta$. Let $\delta\in(0,\frac\eta{10})$, and let $n$ be so large that the points of $C_n\cap N_2(D_0)$ have distance at most $\delta$ from $C_\infty$, and that the statements above hold for $z\in Q$.

Let $q\in\partial C_n$. By Step 2 we may assume, after applying an element of $\rho_n(\Delta)$, that $q\in N_1(D_0)$ or $q\in B_{i,n}$. In the second case let $(x,u,t)$ be the coordinates of $q$. If $u=0$ or $u=d_n$, we can move $q$ in $\partial C_n$ to a point with $t=1$, and after applying another element of $\rho_n(\Delta)$ this point lies in $N_1(D_0)$. If $0<u<d_n$, then $1<t^2\le1+\frac{d_n^2}4$ by Lemma~\ref{lem:cusp}. So $q$ is close to the line $\{y=0,t=1\}$. The horoballs $\{t>1\}$ at the punctures are disjoint, so that the points of this line do not lie in the images of the sets $B_i'$, and they are contained in images of $D_0$. Hence $q$ is contained in an image of $N_1(D_0)$ under $\rho_n(\Delta)$ if $n$ is large. Therefore we may assume that $q\in N_1(D_0)$.

Let $q'$ be the orthogonal projection of $q$ to $E$. Since $q$ has distance at most $\delta$ from a point $z\in C_\infty$, we also have $d(q',z)\le\delta$. If $q'\in Q$, then $q$ is one of the points $(q')^\pm$, and it lies in the component of $z_0^+$ or $z_0^-$. This is always the case if $C_\infty=E$. Suppose that $q'\notin Q$. Then $q'$ lies in $C_\infty$ and its distance from a boundary line $l$ is less than $\eta$, or it does not lie in $C_\infty$ and its distance from a boundary line $l$ is at most $\delta$. Let $e\subset E$ be the line through $q'$ that is orthogonal to $l$, let $z'\in e$ be the point of $C_\infty$ whose distance from $l$ is $2\eta$, and let $\Pi$ be the plane that contains $e$ and $N_{z'}$. We have $z'\in Q$ by the choice of $\eta$ and $Q$. Let $W$ be the part of $\Pi\cap C_n$ on the side of $N_{z'}$ that contains $l\cap e$, including $N_{z'}\cap C_n$. The points $q$ and $q'$ belong to $\Pi$, and $q\in W$.

The set $W$ is convex. We show that it is contained in the ball of radius $\frac12$ around $z'$. Otherwise it would contain a point $v$ with $d(v,z')=\frac12$, since it also contains points close to $z'$. Then $v\in N_2(D_0)$ has distance at most $\delta$ from $C_\infty$ and from its projection $v'$ to $e$, and $d(v',z')\ge\frac12-\delta$. Since $v'$ lies on the side of $l\cap e$, the point $v'$ does not belong to $C_\infty$, and its distance from $l$, and hence from $C_\infty$, is at least $\frac12-\delta-2\eta>2\delta$. This is a contradiction. So $W$ is a compact convex set with interior points in $\Pi$, because $\Pi$ contains interior points of $C_n$ on $N_{z'}$. The boundary of $W$ consists of the segment from $(z')^+$ to $(z')^-$ and of an arc with the same endpoints. The boundary of $\Pi\cap C_n$ in $\Pi$ is $\Pi\cap\partial C_n$, and so this arc is contained in $\partial C_n$, and it contains $q$. Consequently $q$, $(z')^+$ and $(z')^-$ lie in the same component of $\partial C_n$, and this component contains $z_0^+$ and $z_0^-$. This proves the first claim. If $C_\infty\neq E$, the construction can be carried out for a boundary line that meets $D_0$, and the arc in $\partial C_n$ from $(z')^+$ to $(z')^-$ proves the second claim.

\emph{Step 4. Conclusion.} The surface $\partial C_n/\Gamma_n$ is homeomorphic to $\partial M\setminus P$. If $C_\infty\neq E$, it is connected by Step 3. Suppose that $C_\infty=E$ and that this surface is not connected. By~\eqref{eq:Cinfty} we have $\gamma=\emptyset$, $F=S'$ and $\Delta=\pi_1(S')$, and $f_\infty$ is an isometry onto $E$. The component $Y_n=f_n(\HH^2)$ of $\partial C_n$ contains $z_0^+$ or $z_0^-$. By Step 3 the surface $\partial C_n/\Gamma_n$ has exactly two components, and the component of $\partial C_n$ that contains the other one of these two points does not lie over $S'$. Let $\varphi\in\Gamma_n$. The component $\varphi(Y_n)$ lies over $S'$. By Step 3 it is the image of $Y_n$ under an element of $\rho_n(\pi_1(S'))$, that is, $\varphi(Y_n)=Y_n$. The stabilizer of $Y_n$ in $\Gamma_n$ is $\rho_n(\pi_1(S'))$. Hence $\Gamma_n=\rho_n(\pi_1(S'))$.

The representations $\rho_n|_{\pi_1(S')}$ map peripheral elements to parabolic ones, and they converge in $\cR(S')$ to the holonomy $\rho_\infty$ of $f_\infty$, which is Fuchsian. The space $\QF(S')$ of the quasi-Fuchsian metrics on $S'\times\R$, whose cusps are exactly those defined by the punctures of $S'$, is embedded by the holonomy as an open subset of $\cR(S')$; see~\cite{Mar74}. So for large $n$ the group $\Gamma_n$ is quasi-Fuchsian, and the metric $h_n$ on $M$ is a metric in $\QF(S')$. It follows that $M=S'\times\R$, that $P$ is defined by the punctures of $S'$, and that $S'$ is one of the two pieces. Both pieces are incompressible, so that $c(h_n)\in\T(\partial M\setminus P)$ is determined by the restrictions of the holonomy to their fundamental groups. Hence the metrics $h_n$ converge in $\QF(S')=\GF(M;P)$ to the Fuchsian metric with the holonomy $\rho_\infty$.
\end{proof}

\begin{remark}\label{rem:width}
Lemma~\ref{lem:collapse} does not hold without the assumption on the numbers $d$. Let $S$ be a closed surface and $p$ a simple closed curve that separates it into two surfaces $S'$ and $S''$. Let $\Gamma'$ and $\Gamma''$ be Fuchsian groups for $S'$ and $S''$, regarded as surfaces with one puncture, that both preserve the plane $E=\{y=0\}$, and for which the translation $z\mapsto z+1$ generates the stabilizer of $\infty$. For $d>2$ let $\Gamma_d$ be the group generated by $\Gamma'$ and by the conjugate of $\Gamma''$ under $z\mapsto z+id$. The isometric circles of the elements of $\Gamma'$ and $\Gamma''$ that do not fix $\infty$ have radius at most $1$. So by Maskit's combination theorem~\cite[Ch.~VII]{Mas88}, applied to the line $y=\frac d2$, the group $\Gamma_d$ is discrete, geometrically finite and the amalgam of the two groups over $\langle z\mapsto z+1\rangle$. It defines a metric $h_d\in\GF(M;P)$ on $M=S\times\R$, where $P$ consists of the curve $p$ on one side. The three pieces are $S'$, $S''$ and the other side $S$. The piece $S'$ has a constant metric and no bending, and $f_\infty$ is the inclusion of $E$. The limit set of $\Gamma_d$ is contained in the union of the line $y=0$, of $\{y\ge\frac d2\}\cup\{\infty\}$ and of the images of this half-plane under the elements of $\Gamma'$ that do not fix $\infty$. These images are discs that are tangent to the line $y=0$ and have diameter at most $\frac2d$. Hence the convex hulls converge to $E$ for $d\to\infty$, and $C_\infty=E$. But $\partial M\setminus P$ is not connected, and $P$ is not defined by punctures of $S$. The width of the cusp is $d$.
\end{remark}

\subsection{Proof of Theorem~\ref{thm:product}(b)}\label{sec:compactness}
Let $K$ and $I\cup J$ be non-empty, let $B\subset\T(I)\times\T(J)$ be compact and $b_0\in\ML(K)$, and let $\mathcal A$ be the set of the metrics $h\in\GF(M;P)$ with $m(h)|_{I\cup J}\in B$ and $b'(h)|_K=b_0$. By assumption $b_0\neq0$ if $M=S\times\R$ and the punctures of $S$ define $P$. In this case $b'(h)=0$ for all Fuchsian metrics $h\in\GF(M;P)$ by Section~\ref{sec:strata}. If $M$ and $P$ are not of this form, then $\GF(M;P)$ contains no Fuchsian metric by the same section, since $\partial M\setminus P$ is not connected. So $\mathcal A\cap\F=\emptyset$. Let $\sigma>0$ be a lower bound for the lengths of the closed curves on the pieces in $I\cup J$ that are not peripheral, for all metrics in $B$.

We first show that the assumption on the width of the cusps in Lemma~\ref{lem:collapse} is satisfied for sequences in $\mathcal A$. Here we use the data on all pieces.

\begin{lemma}\label{lem:width}
Let $h_n\in\mathcal A$, and let $S'$ be a piece in $I\cup J$ for which $m(h_n)|_{S'}$ and $b'(h_n)|_{S'}$ converge. Suppose that, for a normalization as in Section~\ref{sec:collapse}, the convex hulls $C_n$ converge to a subset $C_\infty$ of a plane $E$. Then for every puncture of $S'$ the numbers $d_n$ in Lemma~\ref{lem:cusp} for $h_n$ are bounded.
\end{lemma}
\begin{proof}
Suppose that $d_n\to\infty$ for a puncture of $S'$, after passing to a subsequence. We use the coordinates of Lemma~\ref{lem:cusp} for $h_n$ and this puncture, with $S'$ on the side $y=0$. They differ from the given normalization by isometries that converge, and in these coordinates $E=\{y=0\}$. Let $\varphi$ be the parabolic isometry $z\mapsto z+1$, which belongs to all groups $\Gamma_n$ and corresponds to the same component $p$ of $P$ and to the same element of $\pi_1(M)$ for all $n$.

\emph{The height of the convex hull over the line $y=1$.} Let $d_n>1$. By Lemma~\ref{lem:cusp} the set $C_n\cap\{y=1\}$ is not empty. Let $T>0$, and suppose that for infinitely many $n$ there are points $(x_n,1,t_n)\in C_n$ with $t_n\le T$. Since $\infty$ belongs to the limit set, also $(x_n,1,T)\in C_n$, and by the invariance under $\varphi$ we may assume that $0\le x_n\le1$. Then $C_\infty$ contains a point $(x,1,T)$, in contradiction to $C_\infty\subset E$. So the infimum $H_n$ of $t$ on $C_n\cap\{y=1\}$ tends to infinity. It is attained, because this set is closed and invariant under $\varphi$. Let $q_n=(x_n,1,H_n)$ be a point where it is attained.

\emph{A short curve.} The horocycle $\{(x,1,H_n):x\in\R\}$ does not meet the interior of $C_n$, and $q_n\in\partial C_n$. The nearest point retraction to $C_n$ maps it to a curve $\alpha_n$ in $\partial C_n$ that is invariant under $\varphi$ and contains $q_n$. As the retraction does not increase distances, the part of $\alpha_n$ from $q_n$ to $\varphi(q_n)$ has length at most $\frac1{H_n}$. Let $Y_n''$ be the component of $\partial C_n$ that contains $\alpha_n$, and let $S''$ be the piece over which it lies. After passing to a subsequence, $S''$ does not depend on $n$. We lift $\alpha_n$ to the universal covering $\HH^2$ of $Y_n''$ and obtain a point $\hat q_n$ over $q_n$ and an element $\gamma_n\in\pi_1(S'')$ with the holonomy $\varphi$ and
\begin{equation}\label{eq:shortgamma}
d\bigl(\hat q_n,\gamma_n(\hat q_n)\bigr)\le\tfrac1{H_n}.
\end{equation}
Let $a_n$ be the closed curve on $S''$ defined by $\gamma_n$. It is not contractible, and it is homotopic in $M$ to $p$.

\emph{The curve $a_n$ is not peripheral for large $n$.} Suppose that $\gamma_n$ is a multiple of a generator $\gamma'$ of the stabilizer of a puncture. Then $\gamma'$ moves $\hat q_n$ by at most $\frac1{H_n}$ as well, and for large $n$ the point $\hat q_n$ lies in the horodisc for this puncture that is bounded by the horocycle of length $1$. The holonomy of $\gamma'$ is a parabolic isometry with the fixed point $\infty$, since a multiple of it is $\varphi$. By Lemma~\ref{lem:cusp} the horodisc is mapped to $\{y=0,t\ge1\}$ or to $\{y=d_n,t\ge1\}$. But $q_n$ has the coordinate $y=1$, and $0<1<d_n$. This is a contradiction.

So $a_n$ is represented by a closed geodesic on $S''$ that is not peripheral, and by~\eqref{eq:shortgamma} its length for $m(h_n)$ is at most $\frac1{H_n}$. If $S''$ belonged to $I\cup J$, this would contradict the definition of $\sigma$ for large $n$. Hence $S''$ belongs to $K$.

\emph{The intersection number $i(a_n,b_0)$ tends to zero.} Suppose that $i(a_n,b_0)\ge\eta$ for some $\eta>0$ and infinitely many $n$. We fix $\theta_0\in(\pi,2\pi)$ and an integer $k$ with $(k-1)\eta\ge\theta_0$. Let $\kappa_n$ be the segment from $\hat q_n$ to $\gamma_n^k(\hat q_n)$. Its length is at most $\frac k{H_n}$ and tends to zero. If a leaf $l$ of the lift of $b_0$ crosses the axis of $\gamma_n$, then the leaves $\gamma_n^i(l)$ with $i\in\Z$ are disjoint and ordered along the axis, and at least $k-1$ of them separate $\hat q_n$ from $\gamma_n^k(\hat q_n)$. We integrate over the leaves that cross one period of the axis. It follows that the bending measure of $\kappa_n$ is at least $(k-1)\,i(a_n,b_0)\ge\theta_0$. We apply the isometries
\[
(x,y,t)\mapsto\tfrac1{H_n}(x-x_n,y,t).
\]
The images of $q_n$ are $(0,\frac1{H_n},1)$ and converge to $(0,0,1)$. The image $C'_n$ of $C_n$ contains $\{y=0,t\ge\frac1{H_n}\}$. After passing to a subsequence, $C'_n$ converges to a closed convex set $C'_\infty$, which contains the plane $\{y=0\}$. On the other hand, the leaves that cross $\kappa_n$ are disjoint, and the length of $\kappa_n$ tends to zero. So two such leaves are close to each other on long segments around $\kappa_n$, and since pleated surfaces do not increase distances, for a subsequence the images of all these leaves converge to one geodesic $l_\infty$ through $(0,0,1)$. As in the proof of Lemma~\ref{lem:fold} we consider the support planes of $C'_n$ along the image of $\kappa_n$, which are obtained from the first one by successive rotations about the images of the leaves. The planes that are reached after a rotation by the total angle $\theta\in[0,\theta_0]$ converge to the planes obtained from one plane through $l_\infty$ by the rotations about $l_\infty$ by $\theta$. The set $C'_\infty$ is contained in all corresponding half-spaces. As $\theta_0>\pi$, their intersection is $l_\infty$. This is a contradiction, because $C'_\infty$ contains a plane.

\emph{Conclusion.} We now consider the curves $a_n$ for the fixed metric $h_1$. The lamination $b'(h_1)|_K$ is equal to $b_0$ as well. Since $a_n$ is not peripheral, the length of its geodesic representative for $m(h_1)|_{S''}$ is bounded from below by a positive number that does not depend on $n$. Hence the bending measure of the segments of length $1$ of this geodesic is at most a constant times $i(a_n,b_0)$, and it tends to zero. By Lemma~\ref{lem:smallbending} the element of $\Gamma_1$ that corresponds to $a_n$ is loxodromic for large $n$. But $a_n$ is homotopic in $M$ to $p$, and this element is parabolic. This contradiction proves the lemma.
\end{proof}

In the last step it is essential that the lamination on $K$ is the same for all metrics in $\mathcal A$. For a sequence of laminations that only converges another argument would be needed.

The following consequence of Lemmas~\ref{lem:collapse} and~\ref{lem:width} will be used several times.

\begin{lemma}\label{lem:nocollapse}
Let $h_n\in\mathcal A$ and let $S'$ be a piece in $I\cup J$ for which $m(h_n)|_{S'}$ and $b'(h_n)|_{S'}$ converge. Then there is no normalization as in Section~\ref{sec:collapse} for which a subsequence of the convex hulls $C_n$ converges to a subset of a plane.
\end{lemma}
\begin{proof}
Otherwise the assumptions of Lemma~\ref{lem:collapse} are satisfied by Lemma~\ref{lem:width}, and we have $M=S\times\R$, where the punctures of $S$ define $P$, because $\partial M\setminus P$ is not connected. Then $K$ consists of the piece different from $S'$, and a subsequence of $h_n$ converges in $\GF(M;P)$ to a Fuchsian metric $h_\infty$. By Lemma~\ref{lem:ends} $b_0=b'(h_n)|_K$ converges to $b'(h_\infty)|_K=0$, which contradicts $b_0\ne0$.
\end{proof}

Let $h_n\in\mathcal A$. By Lemma~\ref{lem:boundedbending} we may assume, after passing to a subsequence, that $m(h_n)|_{I\cup J}\to m_\infty\in B$ and $b'(h_n)|_{I\cup J}\to b_\infty\in\ML(I\cup J)$. The laminations $\beta_n=b(h_n)$ are realizable, and they converge in the weak topology to
\[
\beta=b_\infty+b_0+\pi P\in\ML(\partial M).
\]
Suppose that $\beta$ is realizable and that the curves of $P$ are its only closed leaves of weight $\pi$. Then $\beta_n\to\beta$ in the tubular topology, since $\beta_n$ and $\beta$ have the same weight on $P$. By Theorem~\ref{thm:Dular} the metrics $h_n$ converge to the metric $h_\infty\in\GF(M)$ with $b(h_\infty)=\beta$. The parabolic locus of $h_\infty$ is $P$, and by Lemma~\ref{lem:ends} we have $h_\infty\in\mathcal A$. So it remains to show that $\beta$ is realizable and that its only closed leaves of weight $\pi$ are those in $P$. The closed leaves of $b_0$ have weight less than $\pi$, because $h_n\notin\F$.

\emph{Closed leaves.} Let $l$ be a closed leaf of $b_\infty$ with weight at least $\pi$, and let $S'$ be the piece that contains it. By Lemma~\ref{lem:fold} $C_\infty$ is contained in a plane. This contradicts Lemma~\ref{lem:nocollapse}. So all closed leaves of $\beta$ outside $P$ have weight less than $\pi$.

\emph{The annulus condition.} The boundary curves of an annulus with a small intersection number are close to the same geodesic. This is used in~\cite[proof of Prop.~6.6]{Ser05}, and in~\cite[Props.~4 and~5]{BO04} for the intersection number zero, where the two curves are the same geodesic. The resulting support planes with opposite normals occur in similar situations in~\cite[proof of Lemma~4.4]{Lec08}, \cite[Claim~3.6]{LS14} and~\cite[proof of Lemma~3.6]{Mes23}; see also~\cite[Lemma~5.2]{KS04}. Suppose that there are essential annuli $A_j$ with $i(\partial A_j,\beta)\to0$. For large $j$ the curves in $\partial A_j$ do not cross $P$. If no curve in $\partial A_j$ is a non-peripheral curve on a piece in $I\cup J$, then only the curves on $K$ contribute to $i(\partial A_j,\beta)$, and $i(\partial A_j,\beta)=i(\partial A_j,\beta_1)$. By the annulus condition for $\beta_1$ this number is bounded from below by a positive constant. So for large $j$ one of the two curves, which we denote by $a_j$, is a non-peripheral simple closed curve on a piece in $I\cup J$, and after passing to a subsequence this piece $S'$ does not depend on $j$. Let $a_j'$ be the other curve in $\partial A_j$. We choose $n(j)\to\infty$ such that $\eps_j=i(\partial A_j,\beta_{n(j)})\to0$. In the following we write $h_j$, $C_j$, $\Gamma_j$ for $h_{n(j)}$, $C_{n(j)}$, $\Gamma_{n(j)}$, and we represent curves on the pieces by geodesics for $m(h_j)$.

We lift $A_j$ to an infinite strip. It defines a lift $\alpha_j\subset\partial C_j$ of $a_j$, which is invariant under an element $\varphi_j$ of $\Gamma_j$ that corresponds to $a_j$. The length of $a_j$ is at least $\sigma$, so that the bending measure of the segments of $\alpha_j$ of length $1$ is at most $C(\sigma)\eps_j$. By Lemma~\ref{lem:smallbending} $\varphi_j$ is loxodromic for large $j$, with a translation length of at least $\frac\sigma2$. It follows that $a_j'$ is not peripheral and not contained in a torus of $\partial\overline M$. So $a_j'$ is a closed geodesic on a piece, which may be in $K$. The strip defines a lift $\alpha_j'\subset\partial C_j$ of $a_j'$ that is also invariant under $\varphi_j$. The length of $a_j'$ is at least the translation length of $\varphi_j$, and the bending measure of the segments of $\alpha'_j$ of length $1$ is again at most $C(\sigma)\eps_j$. By Lemma~\ref{lem:smallbending} both $\alpha_j$ and $\alpha_j'$ are close to the axis of $\varphi_j$, and every point of $\alpha_j$ has distance at most $C\eps_j$ in $\HH^3$ from a point of $\alpha_j'$, with a constant $C$ that depends only on $\sigma$.

Let $r_1=\frac\sigma7$, and let $Y_j$ be the component of $\partial C_j$ that contains $\alpha_j$. We show that for large $j$ there is a point $p_j\in\alpha_j$ whose distance from $\alpha'_j$ in the path metric of $\partial C_j$ is at least $r_1$. This is clear if $\alpha_j'$ is not contained in $Y_j$. Let $\alpha_j'\subset Y_j$, and suppose that there is no such point. Let $\hat\alpha\subset\HH^2$ be a lift of $\alpha_j$ to the universal covering of $Y_j$. The lifts $\hat\alpha'_i$ of $\alpha'_j$ are disjoint geodesics, because $a_j'$ is simple. The distance from a geodesic is a convex function along another geodesic, and so the sets
\[
U_i=\{x\in\hat\alpha:d(x,\hat\alpha'_i)<r_1\}
\]
are open intervals. By assumption they cover $\hat\alpha$. If $U_i=\hat\alpha$ for some $i$, then $\hat\alpha'_i=\hat\alpha$ and $\alpha_j=\alpha'_j$. In this case the two boundary lines of the lifted strip can be joined by a strip in a component of the preimage of $\partial M\setminus P$ in the universal covering of $\overline M$, equivariantly with respect to the cyclic group of $\varphi_j$. The element of $\pi_1(S')$ that translates the common geodesic with the holonomy $\varphi_j$ is the same for both curves, since the holonomy is injective on the cyclic stabilizer of this geodesic. As the universal covering is contractible, the two strips are equivariantly homotopic relative to the boundary, and $A_j$ is homotopic into $\partial\overline M$ relative to its boundary. This contradicts the assumption that $A_j$ is essential. Otherwise two different intervals intersect. Hence there are two different lifts $\hat\alpha'_1$ and $\hat\alpha'_2$ and points $\hat q_1\in\hat\alpha_1'$ and $\hat q_2\in\hat\alpha'_2$ with $d(\hat q_1,\hat q_2)<2r_1$. Their images $q_1,q_2\in\alpha_j'$ have distance less than $2r_1$ in $\HH^3$, and by Lemma~\ref{lem:smallbending} the part of $\alpha'_j$ between them has length less than $4r_1$. This part and the image of the segment from $\hat q_1$ to $\hat q_2$ form a closed curve in $Y_j$ of length less than $6r_1<\sigma$. The curve does not lift to a closed curve in $\HH^2$, since its lift that starts at $\hat q_1$ ends at a point of $\hat\alpha'_2$. So it projects to a meridian of $S'$ of length less than $\sigma$. This contradicts the choice of $\sigma$, since meridians are not peripheral.

Let $p_j\in\alpha_j$ be such a point, and let $q_j\in\alpha_j'$ be a point with $d(p_j,q_j)\le C\eps_j$. Simple closed geodesics that are not peripheral stay in a compact part of $S'$, uniformly for the metrics $m(h_j)$. So we can normalize the holonomies as in Section~\ref{sec:collapse} such that $p_j=f_j(x_j)$ with $x_j\to x\in\HH^2$, $f_j\to f_\infty$, and $C_j$ converges to $C_\infty$ for a subsequence. We have $q_j\to f_\infty(x)$.

Let $\theta\in[0,\pi)$ be the exterior bending angle of $f_\infty$ at $x$. It is positive only if $x$ lies on a leaf whose atomic weight is $\theta$, and $\theta<\pi$ by the first part of the proof. Let $\nu$ be the outward unit normal at $f_\infty(x)$ that bisects the angle between the two extreme outward normals. All outward normals of $f_\infty$ at $x$ form an angle of at most $\frac\theta2<\frac\pi2$ with $\nu$. The outward normals at points near $x$ are close to those at $x$, and those of $f_j$ near $x$ are close to those of $f_\infty$ near $x$ for large $j$. Therefore there is a neighbourhood of $x$ whose images under $f_\infty$ and under $f_j$, for large $j$, are graphs in the direction $\nu$ over a fixed neighbourhood of $f_\infty(x)$ in the plane orthogonal to $\nu$. We choose this neighbourhood so small that the points of the graph of $f_j$ have distance less than $r_1$ from $p_j$ in the path metric of $\partial C_j$. Then $q_j$ does not lie on the graph. Let $x_j'$ be the point of the graph on the geodesic through $q_j$ in the direction $\nu$. The outward normals of $C_j$ at $x_j'$ form an angle of less than $\frac\pi2$ with this direction, and so the points of the geodesic beyond $x_j'$ do not belong to $C_j$. As $q_j\in C_j$, the point $x_j'$ lies on the ray from $q_j$ in the direction $\nu$, at a positive distance.

Let $E_j$ be a support plane of $C_j$ at $q_j$ with the outward unit normal $\mathbf n_j$. After passing to a subsequence, $E_j$ converges to a plane $E$ through $f_\infty(x)$ with the unit normal $\mathbf n$, and $C_\infty$ is contained in the half-space bounded by $E$ for which $\mathbf n$ is the outward normal. Since $x_j'$ lies in the support half-space at $q_j$, the direction of the ray from $q_j$ to $x_j'$ forms an angle of at least $\frac\pi2$ with $\mathbf n_j$. In the limit we get
\begin{equation}\label{eq:normalsign}
\langle\nu,\mathbf n\rangle\le0 .
\end{equation}
The tangent cone of $f_\infty(\HH^2)$ at $f_\infty(x)$ consists of two half-planes with a common boundary line. Let $\mathbf l$ be a unit vector in the direction of this line, and let $\mathbf w_1,\mathbf w_2$ be the unit vectors orthogonal to $\mathbf l$ that point into the two half-planes. If $\theta=0$, the cone is a plane and $\mathbf l$ is an arbitrary direction in it. Since $f_\infty(\HH^2)\subset C_\infty$ lies in the half-space with the outward normal $\mathbf n$, we have $\langle\mathbf l,\mathbf n\rangle=0$ and $\langle\mathbf w_i,\mathbf n\rangle\le0$. By the choice of $\nu$ we have $\mathbf w_1+\mathbf w_2=-2\sin(\tfrac\theta2)\,\nu$. If $\theta>0$, then~\eqref{eq:normalsign} implies $\langle\mathbf w_1+\mathbf w_2,\mathbf n\rangle\ge0$ and hence $\langle\mathbf w_1,\mathbf n\rangle=\langle\mathbf w_2,\mathbf n\rangle=0$. But $\mathbf l$, $\mathbf w_1$ and $\mathbf w_2$ span the tangent space of $\HH^3$, because $0<\theta<\pi$. This is a contradiction. So $\theta=0$, the vector $\mathbf n$ is orthogonal to the tangent plane, and $\mathbf n=-\nu$ by~\eqref{eq:normalsign}. The support planes of $C_j$ at $p_j$ converge to the plane through $f_\infty(x)$ with the outward normal $\nu$, which is $E$ with the opposite normal. Hence $C_\infty\subset E$, in contradiction to Lemma~\ref{lem:nocollapse}. So $\beta$ satisfies the annulus condition.

\emph{The disc condition.} As in~\cite[Prop.~7]{BO04} we represent the boundary of a disc by geodesics that may pass through the cusps, and use the theorem of Gauss and Bonnet. Here the limiting case has to be considered. Suppose that there is an essential disc $D$ with $i(\partial D,\beta)\le2\pi$. As $i(\partial D,\beta_n)>2\pi$ for all $n$, we have $i(\partial D,\beta)=2\pi$. We choose $\partial D$ in its isotopy class such that the number $k$ of its intersection points with $P$ is minimal. Then $k\le2$. If $k=0$, then $\partial D$ is a meridian of a piece, and we represent it by a geodesic. If $k>0$, then $\partial D$ consists of $k$ essential arcs on pieces, which we represent by complete geodesics that end at the punctures. In both cases $i(\partial D,\beta_n)$ is the sum of $k\pi$ and of the intersection numbers of these geodesics with $b'(h_n)$, and the same is true for $\beta$ and its restrictions $b_\infty$ and $b_0$. If all the geodesics lie on pieces in $K$, then $i(\partial D,\beta)=i(\partial D,\beta_n)>2\pi$, a contradiction. So one of them lies on a piece $S'$ in $I\cup J$.

Let $k=0$, and let $L>0$ be the length of the geodesic $\partial D$ on $S'$ for $m_\infty$. Its intersection number with $b_\infty$ is $2\pi$. Since $\partial D$ is contractible in $M$, it lifts to closed curves in $\partial C_n$, and $f_\infty$ maps a lift of $\partial D$ to $\HH^2$ to a closed curve $\alpha$ of length $L$. By Lemma~\ref{lem:inscribed} the area of every triangle that is inscribed in $\alpha$ is zero. Hence $\alpha$ is contained in a geodesic. Let $v$ be an endpoint of the segment that is formed by the points of $\alpha$. The curve $\alpha$ is parametrized by arc length, and it is not constant on any interval. So for every parameter $s$ with $\alpha(s)=v$ there are parameters $s_1<s<s_2$, arbitrarily close to $s$, for which $\alpha(s_1)$ and $\alpha(s_2)$ are different from $v$ and lie on the same side of $v$. The polygon with the vertices $\alpha(s_1)$, $v$ and $\alpha(s_2)$ has the exterior angle $\pi$ at $v$, and by Lemma~\ref{lem:inscribed} the bending measure of the segment between $s_1$ and $s_2$ is at least $\pi$. Therefore $s$ corresponds to a point on a leaf of $b_\infty$ of atomic weight at least $\pi$. This was excluded in the first part of the proof.

Let $k=1$, and let $a$ be the geodesic on $S'$. It joins the two sides of a component $p$ of $P$, and its intersection number with $b_\infty$ is $\pi$. We use the coordinates of Lemma~\ref{lem:cusp} for $h_n$ and $p$, where $S'$ lies on the side $y=0$ and also on the side $y=d_n$. Since $D$ lifts to the universal covering, there is a lift of $a$ to $\partial C_n$ that contains the vertical rays over the points $(x_1,0)$ and $(x_2,d_n)$, for $t\ge1$, with $x_1$ and $x_2$ depending on $n$. Let $u=(x_1,0,1)$ and $u'=(x_2,d_n,1)$, and consider the polygon that is formed by the vertical ray that ends at $u$, the segment from $u$ to $u'$ and the vertical ray that starts at $u'$. By Lemma~\ref{lem:inscribed}, applied to long finite parts of it, the sum of its exterior angles at $u$ and $u'$ is at most $i(a,b'(h_n))$. These angles are equal to $\pi-\vartheta_n$, where $\vartheta_n<\frac\pi2$ is the angle at $u$ and $u'$ of the triangle with the vertices $u$, $u'$ and $\infty$. So $2(\pi-\vartheta_n)\le i(a,b'(h_n))\to\pi$ and $\vartheta_n\to\frac\pi2$. Hence $d(u,u')\to0$ and $d_n\to0$.

Let $k=2$, and let $a_1$ and $a_2$ be the two geodesics, where $a_1$ lies on $S'$ and $a_2$ on a piece that may be in $K$ or equal to $S'$. The numbers $\eps_n=i(a_1,b'(h_n))+i(a_2,b'(h_n))$ converge to zero. The lift of $D$ defines lifts of $a_1$ and $a_2$ to $\partial C_n$ that join the same two fixed points $\xi_n$ and $\zeta_n$ of parabolic elements of $\Gamma_n$. By Lemma~\ref{lem:smallbending} $\xi_n\ne\zeta_n$, and both lifts are contained in the neighbourhood of radius $C\eps_n$ of the geodesic from $\xi_n$ to $\zeta_n$. We use the coordinates of Lemma~\ref{lem:cusp} at $\xi_n=\infty$, with $S'$ on the side $y=0$. As $\partial D$ crosses $P$ there, the lifts of $a_1$ and $a_2$ contain vertical rays over points $(x_1,0)$ and $(x_2,d_n)$, for $t\ge1$. The geodesic from $\xi_n$ to $\zeta_n$ is a vertical line. Both rays have distance at most $C\eps_n$ from it at the height $t=2$, and it follows that $d_n\to0$.

In the last two cases we have $d_n\to0$ for the cusp that is crossed by $\partial D$. The planes $\{y=0\}$ and $\{y=d_n\}$ are support planes of $C_n$ with opposite normals, and they converge to the same plane. The point $(x_1,0,2)$ lies over a compact part of $S'$. After a translation in the direction of $x$ this is a normalization as in Section~\ref{sec:collapse} for $S'$, and for a subsequence $C_n$ converges to a subset of the plane $\{y=0\}$, in contradiction to Lemma~\ref{lem:nocollapse}. So $\beta$ satisfies the disc condition. This completes the proof of Theorem~\ref{thm:product}(b).\qed

On the pieces in $K$ the argument above only shows that the limit of the bending laminations is realizable; that the metrics on these pieces converge is a consequence of Theorem~\ref{thm:Dular}, as explained after Theorem~\ref{thm:product}.

\subsection{Proof of Theorem~\ref{thm:mixed} and of Theorem~\ref{thm:product}(a)}\label{sec:proofmixed}
We first prove Theorem~\ref{thm:mixed}(a). If $K=\emptyset$, then it follows from Theorem~\ref{thm:homeo}, and if $I=\emptyset$, it is Theorem~\ref{thm:metricbending}. Let $I$ and $K$ be non-empty, let $\Psi_P=(c|_I,m|_J,b'|_K)$ be the map of Section~\ref{sec:degree}, and let $y=(c_0,m_0,b_0)$ be a value of $\Psi_P$. We have to show that $\Psi_P$ takes it only once.

Suppose that $M=S\times\R$, that the punctures of $S$, if there are any, define $P$, and that $b_0=0$. Then $I$ and $K$ consist of one copy of $S$ each. If $\Psi_P(h)=y$ and $h\notin\F$, then a component of $\partial C_h$ over the piece in $K$ would be a plane. Its stabilizer is $\Gamma_h$, because $\pi_1(S)\to\pi_1(M)$ is an isomorphism. So the limit set would be contained in a circle, which is impossible for $h\notin\F$. Hence $h\in\F$. A Fuchsian metric in $\GF(M;P)$ is determined by the conformal structure on one of the two pieces, and $h$ is determined by $c_0$. In the following we exclude this case. Then Theorem~\ref{thm:product}(b) can be applied for $b_0$ and for every compact set $B$.

On $\T(I)$ we consider the Weil--Petersson metric. By results of Wolpert~\cite{Wol87} any two points of the Teichm\"uller space of a surface of finite type are joined by exactly one Weil--Petersson geodesic, and the length of every closed curve is a convex function along these geodesics; see also~\cite[Thm.~5 and Cor.~6]{Wol03}. The geodesic depends continuously on its two endpoints, since the map $(p,v)\mapsto(p,\exp_pv)$ is a diffeomorphism from its domain onto the product of two copies of the Teichm\"uller space~\cite[Prop.~7]{Wol03}. For $h\in\GF(M;P)$ and $s\in[0,1]$ let $x_s(h)\in\T(I)$ be the point that divides the geodesic from $m(h)|_I$ to $c(h)|_I$ in the ratio $s:(1-s)$, on every piece in $I$. We obtain a homotopy
\[
H_s(h)=\bigl(x_s(h),\,m(h)|_J,\,b'(h)|_K\bigr)
\]
from $H_0=(m|_{I\cup J},b'|_K)$ to $H_1=\Psi_P$.

We claim that the set of all $(s,h)$ with $H_s(h)=y$ is compact. It is closed in $[0,1]\times\GF(M;P)$. If $H_s(h)=y$, then $h\notin\F$, by the description of the Fuchsian metrics in Section~\ref{sec:strata} and because $b_0\neq0$ if $M=S\times\R$ and the punctures of $S$ define $P$. Let $S'$ be a piece in $I$, let $m$, $c$ and $x$ be the restrictions of $m(h)$, $c(h)$ and $c_0$ to $S'$, and let $\delta_0>0$ be a lower bound for the lengths of the closed curves on $S'$ that are not peripheral, for the metric $x$. For every simple meridian $\mu$ of $S'$ we have
\[
\delta_0\le\ell_x(\mu)\le\max\bigl(\ell_m(\mu),\ell_c(\mu)\bigr)
\]
by the convexity of the length. With the function $w$ in Lemma~\ref{lem:onepiece}(b) let $\eps_1\in(0,\delta_0)$ be smaller than the universal constant there and so small that $w(\eps)<\delta_0$ for all $\eps\le\eps_1$. If $\ell_c(\mu)\le\eps_1$, then $\ell_m(\mu)<\delta_0$, a contradiction. So $\ell_c(\mu)>\eps_1$ for all simple meridians. Let $\Omega_0$ be a component of the domain of discontinuity over $S'$. It has no punctures, and a small injectivity radius at a point of $\Omega_0$ gives a short primitive closed geodesic in $\Omega_0$. It projects to a closed geodesic on $S'$ of the same length. If this length is smaller than a universal constant, then by the collar lemma it is a multiple $\mu^k$ of a simple closed geodesic $\mu$. Since $\mu^k$ is contractible in $M$ and $\pi_1(M)$ has no torsion, $\mu$ is a meridian and lifts to a closed curve in $\Omega_0$, so that $k=1$. We conclude that the injectivity radius of $\Omega_0$ is bounded from below by a positive number that depends only on $\delta_0$.

By Lemma~\ref{lem:onepiece}(a) there is a constant $C\ge1$ that depends only on $\delta_0$ such that $\ell_m(a)\le C\ell_c(a)$ and hence $\ell_x(a)\le C\ell_c(a)$ for all closed curves $a$ on $S'$. By Lemma~\ref{lem:thick}, where $x_n=x$ is constant, $c$ stays in a compact subset of $\T(S')$ that depends only on $x$. As the Schwarzian derivative is bounded, the projective structure on $S'$ stays in a compact subset of $\cP(S')$, and $m$ stays in a compact subset of $\T(S')$. So there is a compact set $B'\subset\T(I)$ that depends only on $c_0$ such that $H_s(h)=y$ implies $m(h)|_I\in B'$, $m(h)|_J=m_0$ and $b'(h)|_K=b_0$. By Theorem~\ref{thm:product}(b) with $B=B'\times\{m_0\}$ the claim is proved.

Consequently $H_0$ and $H_1$ have a degree over $y$, and the two degrees are equal. All $h$ with $H_s(h)=y$ for some $s$ are not Fuchsian. By Theorem~\ref{thm:metricbending} the map $H_0$ takes the value $y$ at most once, and its degree over $y$ is $0$, $1$ or $-1$ by Proposition~\ref{prop:degree}(a), for the partition into $\emptyset$, $I\cup J$ and $K$. The space $\GF(M;P)\setminus\F$ is connected. This is clear if $\GF(M;P)$ contains no Fuchsian metric, since $\GF(M;P)$ is a cell. Otherwise $M=S\times\R$ as above with $b_0\ne0$. Then $S$ is not a sphere with three punctures, and $\F$ is a submanifold of $\GF(M;P)$ of codimension $\dim_\R\T(S)\ge2$. By Proposition~\ref{prop:degree}(b) the local degree of $H_1=\Psi_P$ is the same number $\epsilon\in\{1,-1\}$ at all points of $\Psi_P^{-1}(y)$. This set is compact and consists of isolated points, and the degree of $\Psi_P$ over $y$ is $\epsilon$ times the number of its elements. So it has only one element. This proves Theorem~\ref{thm:mixed}(a).

For part~(b) let $g$ and $g'$ have the same data on the components of $\partial M$. By Lemma~\ref{lem:locus} they have the same parabolic locus $P$, or $I=J=\emptyset$ and $g,g'\in\F$. In the first case the partition of the components of $\partial M$ defines a partition of the pieces, the two metrics have the same data $c$, $m$ and $b'$ on the pieces, and the statement follows from part~(a).

If $K$ and $I\cup J$ are not empty, then $\Psi_P$ is injective on $\GF(M;P)$ by part~(a). It is a continuous map between manifolds of the same dimension, and by invariance of domain it is a homeomorphism onto an open subset. This is Theorem~\ref{thm:product}(a).\qed

\begin{corollary}\label{cor:image}
Let $K$ and $I\cup J$ be non-empty. Then the image of $\Psi_P$ is $\T(I)\times\T(J)\times\mathcal U$, where $\mathcal U$ is the set of the laminations $b'(h)|_K$ with $h\in\GF(M;P)$. This is an open subset of $\ML(K)$.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:mixed}(a) the map $\Psi_P$ is injective, and by invariance of domain its image is open. So $\mathcal U$ is open. For $b_0\in\mathcal U$ let $V$ be the set of all $(c_0,m_0)$ for which $(c_0,m_0,b_0)$ belongs to the image. It is an open subset of $\T(I)\times\T(J)$ and not empty. Since this space is connected, we have to show that $V$ is closed. If $M=S\times\R$, the punctures of $S$, if there are any, define $P$, and $b_0=0$, then all points $(c_0,m_0)$ are realized by Fuchsian metrics. In the other cases let $h_n\in\GF(M;P)$ be such that $b'(h_n)|_K=b_0$ and $(c(h_n)|_I,m(h_n)|_J)$ converges to $(c_0,m_0)$. As in the proof of Proposition~\ref{prop:proper} the injectivity radii of the components of the domain of discontinuity over the pieces in $I$ are bounded from below. By Lemma~\ref{lem:onepiece}(a) the Schwarzian derivatives are bounded on these pieces, and hence $m(h_n)|_I$ stays in a compact set. By Theorem~\ref{thm:product}(b) a subsequence of $h_n$ converges in $\GF(M;P)$, and the limit has the data $(c_0,m_0,b_0)$. So $V$ is closed.
\end{proof}
\space
\section{Geometrically infinite ends: approximation}\label{sec:infinite}

\subsection{Setting}\label{sec:infsetting}
Let $M$ be an oriented $3$-manifold with finitely generated, non-abelian fundamental group $\pi$ and $\partial M\neq\emptyset$ that carries a complete hyperbolic metric $g$. We do not assume that $g$ is geometrically finite. By the tameness theorem of Agol and of Calegari and Gabai~\cite{Ago04,CG06} $M$ is the interior of a compact manifold $\overline M$, and as before $\partial M$ is the union of the boundary components of $\overline M$ that are not tori. The cusps of rank one of $g$ define the parabolic locus $P\subset\partial M$. We call the components of $\partial M\setminus P$ the \emph{pieces} of $\partial M$. Every piece faces an end of the complement of the cusps. If this end is geometrically finite, we call the piece geometrically finite, and otherwise \emph{degenerate}. In the second case the end has an ending lamination, which is a geodesic lamination on the piece. We denote by $R$ the union of the geometrically finite pieces, by $\mathcal E$ the union of the degenerate pieces and by $\lambda$ the ending laminations on $\mathcal E$. The data $P$, $\mathcal E$ and $\lambda$ are considered up to isotopy in $\partial M$. A piece is \emph{incompressible} if its fundamental group is mapped injectively to $\pi$. This is weaker than incompressibility of $\partial M$.

Let $\rho$ be the holonomy of $g$, $\Gamma=\rho(\pi)$, $\Lambda$ the limit set and $\Omega$ its complement in the sphere $\widehat\C$. Then $\Omega/\Gamma$ is a union of surfaces that are homeomorphic to the components of $R$, and $g$ defines a point $c(g)\in\T(R)$. In Sections~\ref{sec:infinite} and~\ref{sec:infresults} we assume that
\[
R\ne\emptyset,\qquad \mathcal E\neq\emptyset ,
\]
unless something else is said. Then $\Lambda$ is not contained in a circle, since a finitely generated group with a limit set of this kind is geometrically finite. So the convex core $C(g)$ has interior points. Its boundary is a pleated surface homeomorphic to $R$, and we have a metric $m(g)\in\T(R)$ and a bending lamination $b'(g)\in\ML(R)$.

Let $\mathcal{QC}(g)$ be the space of quasiconformal deformations of $g$, that is, of the hyperbolic metrics $g'$ on $M$ for which the identity of $M$ is isotopic to a bi-Lipschitz map from $(M,g)$ to $(M,g')$, up to isotopy. Every $g'\in\mathcal{QC}(g)$ has the same data $P$, $\mathcal E$ and $\lambda$ as $g$, because bi-Lipschitz maps extend to the cusps and preserve the property of a sequence of closed geodesics to leave every compact set. By the theorem of Ahlfors, Bers and Sullivan the map
\[
c\colon\mathcal{QC}(g)\to\T(R)
\]
is a homeomorphism; see~\cite[Thm.~2.8]{Dul26}, where geometrically infinite metrics are included. We use it to identify $\mathcal{QC}(g)$ with the complex manifold $\T(R)$, which is a cell. For $X\in\T(R)$ we denote the corresponding metric by $g_X$, its holonomy by $\rho_X$ and the image of $\rho_X$ by $\Gamma_X$. If $w\colon R\to X$ is a quasiconformal map in the class defined by the marking, and $\mu$ is the Beltrami coefficient on $\widehat\C$ that is the lift of that of $w$ on $\Omega$ and zero on $\Lambda$, then $\rho_X=f\rho f^{-1}$ for a solution $f$ of the Beltrami equation with coefficient $\mu$. If pieces in $R$ are compressible, different points of $\T(R)$ may have conjugate representations. This plays no role in the following, since we work on $\T(R)$.

The projective structure at infinity of $g_X$ defines a point $Z(X)\in\cP(R)$. The proof of the first statement of Lemma~\ref{lem:ends} concerns single components of $\Omega$, and it shows that the coordinates of $Z(X)$ are $m(g_X)$ and $b'(g_X)$. The map $Z$ is continuous, as in the proof of Lemma~\ref{lem:ends}, and it is holomorphic, because the holonomy of $Z(X)$ is given by restrictions of $\rho_X$ and the holonomy map is a local biholomorphism. As in Lemma~\ref{lem:ends} it follows that $X\mapsto m(g_X)$ is of class $C^1$ and that $X\mapsto b'(g_X)$ is continuous and has one-sided tangent maps. For $v,v'\in T_X\T(R)$ we put $u(v)=dm(v)$, $t(v)=-u(iv)$ and
\begin{equation}\label{eq:infform}
G_X(v,v')=\omega(t(v),u(v')),
\end{equation}
where $\omega$ is the sum of the forms of the pieces in $R$. The degenerate pieces do not contribute. The norm $\|v\|$ is defined as in Section~\ref{sec:norm}, with compact domains $D$ in the interior of $C(g_X)$. It is not clear in advance that it is finite, because $C(g_X)$ has infinite volume.

\subsection{Approximation by geometrically finite metrics}\label{sec:approx}
A sequence of discrete faithful representations $\rho_n\colon\pi\to\PSL_2(\C)$ with $\rho_n\to\rho$ is called \emph{type-preserving} if for all $n$ and $\gamma\in\pi$ the element $\rho_n(\gamma)$ is parabolic if and only if $\rho(\gamma)$ is. We call $g$ \emph{approximable} if there are geometrically finite discrete faithful representations $\rho_n$ of $\pi$ such that $\rho_n\to\rho$ is type-preserving and the groups $\rho_n(\pi)$ converge geometrically to $\Gamma$, that is, $\rho_n\to\rho$ strongly.

\begin{proposition}\label{prop:approximable}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If all pieces of $\partial M$ are incompressible, then $g$ is approximable.
\item If $\rho$ is a limit of geometrically finite discrete faithful representations of $\pi$, then $g$ is approximable.
\end{enumerate}
\end{proposition}
\begin{proof}
By a theorem of Anderson and Canary~\cite[Thm.~3.1]{AC00} a type-preserving sequence $\rho_n\to\rho$ converges strongly if the domain of discontinuity of $\rho(\pi)$ is not empty. This holds here, since $R\ne\emptyset$. So we only need type-preserving sequences of geometrically finite representations.

(a) Let $\widehat P$ be the union of $P$, thickened to annuli, and of the tori in $\partial\overline M$. Then $(\overline M,\widehat P)$ is a pared manifold, and $\partial\overline M\setminus\widehat P$ is incompressible. By the density theorem of Brock, Canary and Minsky~\cite[Cor.~10.1]{BCM12} $\rho$ is a limit of geometrically finite representations $\rho_n$ for which exactly the elements that are conjugate into the fundamental groups of the components of $\widehat P$ are parabolic. These are the parabolic elements of $\rho$.

(b) This is due to Brock, Bromberg, Evans and Souto~\cite[Thm.~3.1 and Cor.~3.2]{BBES03}. The construction is as follows. One starts with geometrically finite representations $\rho_n\to\rho$ for which all cusps have rank two, drills out of the manifold $N_n$ of $\rho_n$ the closed geodesics that correspond to the cusps of rank one of $g$, and passes to a covering of the resulting manifold. This gives representations $\hat\rho_n\to\rho$ for which all parabolic elements of $\rho$ are parabolic. We add the reason for the converse. If $\hat\rho_n(\gamma)$ is parabolic and $\gamma\neq1$, then the corresponding loop is homotopic into a cusp torus of the drilled manifold. If this torus is a cusp of $N_n$, then $\gamma$ is contained in a subgroup of $\pi$ isomorphic to $\Z^2$. Otherwise the loop is homotopic in $N_n$ to a multiple of one of the geodesics that were drilled out, and $\gamma$ is conjugate to a power of an element of $\pi$ that corresponds to a cusp of $g$. In both cases $\rho(\gamma)$ is parabolic.
\end{proof}

The assumption in~(b) is satisfied for all $g$ by the density theorem, which was proved for all finitely generated torsion-free Kleinian groups by Ohshika~\cite[Thm.~1.1]{Ohs11} and by Namazi and Souto~\cite{NS12}. For compressible pieces its proof relies on the general theorem discussed in Section~\ref{sec:infintro}. This is the reason why we state the results of this section and of Section~\ref{sec:infresults} for approximable metrics. If $\partial M$ is incompressible and $P=\emptyset$, then the existence of a strongly convergent sequence of geometrically finite representations is also shown in the proof of a theorem of Anderson and Lecuire~\cite[Thm.~D]{AL13}, who characterize strong convergence by the convergence of the end invariants.

Let $\rho_n\to\rho$ be as in the definition, $\Gamma_n=\rho_n(\pi)$, $M_n=\HH^3/\Gamma_n$, and let $g_n$ be the hyperbolic metric of $M_n$. We denote the limit set of $\Gamma_n$ by $\Lambda_n$, its domain of discontinuity by $\Omega_n$ and the parabolic locus of $M_n$ by $P_n$. The manifold $M_n$ is homotopy equivalent to $M$, and we do not use that it is homeomorphic to $M$. Since the sequence is type-preserving, the cusps of $M_n$ correspond to those of $M$, with the same rank.

\begin{lemma}\label{lem:embeddings}
Let $D$ be a compact submanifold of $M$. For large $n$ there are embeddings $\varphi_n\colon D\to M_n$ that induce $\rho_n\circ\rho^{-1}$ and have lifts that converge to the identity of $\HH^3$, smoothly on compact subsets of the preimage of $D$.
\end{lemma}
\begin{proof}
Let $\widetilde D$ be the preimage of $D$. There are maps $\tilde\varphi_n\colon\widetilde D\to\HH^3$ that are equivariant with respect to $\rho_n\circ\rho^{-1}$ and converge smoothly to the identity on compact sets, by the Ehresmann--Thurston principle~\cite[I.1.7]{CEG87}. Suppose that the induced maps $\varphi_n$ are not injective for infinitely many $n$. After passing to a subsequence there are $x_n$ and $y_n$ in a compact subset of $\widetilde D$ and $\eta_n\in\pi$ with $x_n\ne\rho(\eta_n)y_n$ and
\[
\tilde\varphi_n(x_n)=\rho_n(\eta_n)\tilde\varphi_n(y_n).
\]
The elements $\rho_n(\eta_n)$ stay in a compact set, and by the geometric convergence a subsequence converges to $\rho(\eta)$ for some $\eta\in\pi$. Hence $\rho_n(\eta^{-1}\eta_n)\to1$. Non-trivial elements of $\Gamma_n$ cannot converge to $1$. Otherwise, for every small neighbourhood $U$ of $1$, the first power of such an element that is not in $U$ would be contained in $U\cdot U$, and these powers would have a limit in $\Gamma$ that is contained in the closure of $U\cdot U$ and different from $1$. This is impossible, because $\Gamma$ is discrete. So $\eta_n=\eta$ for large $n$. It follows that $\tilde\varphi_n$ takes the same value at the different points $x_n$ and $\rho(\eta)y_n$. The two sequences have the same limit, and this contradicts the fact that $\tilde\varphi_n$ is close to the identity in $C^1$.
\end{proof}

\subsection{Geometrically finite ends of the approximating manifolds}\label{sec:persist}

\begin{lemma}\label{lem:persist}
For large $n$ there are maps $\sigma_n\colon\Omega\to\Omega_n$ with the following properties. They are homeomorphisms onto a $\Gamma_n$-invariant union of components of $\Omega_n$ and equivariant with respect to $\rho_n\circ\rho^{-1}$. For $n\to\infty$ they converge to the identity in $C^1$ on compact subsets of $\Omega$, and $\sigma_n$ is $K_n$-quasiconformal with $K_n\to1$. Near the punctures of $\Omega/\Gamma$ the maps are restrictions of M\"obius transformations.
\end{lemma}
\begin{proof}
\emph{Convex surfaces in $M$.} Let $R_1,\dots,R_l$ be the components of $R$. The components of $M\setminus C(g)$ correspond to them. Let $d$ be the distance from $C(g)$. We consider the component of $M\setminus C(g)$ that faces $R_j$ and the function $q=e^d$ on it. The distance from a closed convex set is of class $C^1$ outside this set, and so is $q$. Let $x$ be a point of the universal covering with $d(x)>0$, let $x_0$ be the nearest point of the convex hull, and let $\Pi$ be the plane through $x_0$ orthogonal to the geodesic from $x_0$ to $x$. The hull lies on one side of $\Pi$. If $d_\Pi$ is the distance from $\Pi$ with a positive sign on the side of $x$, then $d\ge d_\Pi$ near $x$, with equality at $x$. The function $e^{d_\Pi}$ is smooth, and its Hessian is $e^{d_\Pi}\bigl(\mathrm{d}d_\Pi^2+\tanh(d_\Pi)(g-\mathrm{d}d_\Pi^2)\bigr)$. So at every point with $d\geq\frac12$ there is a smooth function $a\le q$ with equality at this point and with
\begin{equation}\label{eq:support}
\Hess a\ \ge\ \kappa g\quad\text{at this point},\qquad\kappa=\tanh\tfrac12 .
\end{equation}
Consider a puncture of $R_j$ and the corresponding cusp of $M$. We normalize it such that the parabolic element is $p\colon z\mapsto z+1$ in the upper half-space with the coordinates $z=x+iy$ and the height $h$. The bending lamination $b'(g)$ has compact support in $R_j$. High up in the cusp the boundary component of the convex hull that faces $R_j$ is therefore a vertical plane, say $\{y=0\}$, and we may assume that the hull is contained in $\{y\ge0\}$. The nearest point on this plane to a point $(x,y,h)$ with $y<0$ has the height $(h^2+y^2)^{1/2}\ge h$. So for large $h$ the distance $d$ is the distance from the plane, and it is smooth, and the surface $\{d=1\}$ is given by $y=-sh$ with $s=\sinh1$.

We smooth $q$ on the set $\{\frac12<d<\frac32\}$. Around every point of this set we take normal coordinates on a small ball. Since $q$ is of class $C^1$ and the Christoffel symbols vanish at the centre, we can choose the ball so small that the matrix of the second derivatives in these coordinates of every function $a$ as in~\eqref{eq:support}, at the point where $a=q$ and hence $\mathrm da=\mathrm dq$, is at least $\frac\kappa2$ times the identity matrix. Thus along every straight segment in the ball $q$ has at every point a smooth support function from below whose second derivative is at least $\frac\kappa2$ for the Euclidean arc length. Consequently $q-\frac\kappa4|x|^2$ is a convex function in the coordinates $x$. Convolution with a non-negative smooth function of integral one and with small support in $\R^3$ preserves this property. We obtain smooth functions on slightly smaller balls that converge to $q$ in $C^1$ and whose matrices of second derivatives are at least $\frac\kappa2$ times the identity. If the balls are small enough, their Hessians for the metric $g$ are at least $\frac\kappa4g$, since the first derivatives are bounded.

The set $\{\frac34\le d\le\frac54\}$ is covered by finitely many of these smaller balls $B_1,\dots,B_k$ and by the open subsets of the cusps on which $d$ is the distance from a vertical plane, whose union we call $B_0$. Let $\chi_0,\dots,\chi_k$ be a smooth partition of unity on a neighbourhood of this set that is subordinate to this covering. We may choose it such that all $\chi_i$ with $i\geq1$ have compact support. Let $q_i$ be a smooth function as above on $B_i$ for $i\ge1$, and $q_0=q$, which is smooth on $B_0$ with $\Hess q_0\ge\kappa g$. For $\tilde q=\sum_i\chi_iq_i$ we have, because of $\sum_i\mathrm d\chi_i=0$ and $\sum_i\Hess\chi_i=0$,
\[
\Hess\tilde q=\sum_i\chi_i\Hess q_i+\sum_i\bigl(\mathrm d\chi_i\otimes\mathrm d(q_i-q)+\mathrm d(q_i-q)\otimes\mathrm d\chi_i\bigr)+\sum_i(q_i-q)\Hess\chi_i .
\]
The terms with $i=0$ in the last two sums are zero, and the others are arbitrarily small if $q_i$ is close to $q$ in $C^1$ for $i\ge1$. So $\tilde q$ is a smooth function with $\Hess\tilde q\ge\frac\kappa8g$ that is close to $q$ in $C^1$ and equal to $q$ in the cusps outside a compact set. Its derivative along the geodesics that leave $C(g)$ orthogonally is positive. Hence $\Sigma_j=\{\tilde q=e\}$ is a smooth, properly embedded surface in $\{\frac34<d<\frac54\}$ that is isotopic to $\{d=1\}$. Its second fundamental form is the restriction of $\Hess\tilde q/|\mathrm d\tilde q|$, and its principal curvatures are bounded from below by a positive constant. In the cusps it is given by $y=-sh$. The surface $\Sigma_j$ bounds a closed neighbourhood $W_j$ of the end that faces $R_j$, and $W_j$ is homeomorphic to $\Sigma_j\times[0,\infty)$ by the flow along the normal geodesics.

\emph{The corresponding surfaces in $M_n$.} For a cusp as above let $p_n\in\Gamma_n$ be the element that corresponds to $p$. It is parabolic, and there are M\"obius transformations $\tau_n\to\id$ with $p_n=\tau_np\tau_n^{-1}$. The centralizer of $p$ is cyclic, and so is that of $p_n$, since the sequence is type-preserving. By the Margulis lemma there is a height $h_0$ that does not depend on $n$ such that the quotient of $\tau_n(\{h>h_0\})$ by $p_n$ is embedded in $M_n$, and such that these sets are disjoint for different cusps. We map a compact part of $\Sigma_j$ to $M_n$ by the embeddings of Lemma~\ref{lem:embeddings} and the remaining parts in the cusps by $\tau_n$, and we interpolate between the two maps on compact annuli in the cusps. All these maps have lifts that converge to the inclusion in $C^2$ on compact sets. The images are surfaces $\Sigma_{j,n}\subset M_n$. For large $n$ they are strictly convex, properly embedded and disjoint for different $j$. In the compact part this follows from Lemma~\ref{lem:embeddings} and in the cusps from the choice of $h_0$. The compact part does not enter the region over $\tau_n(\{h>h'\})$ for large $h'$: a conjugate of $p_n$ would move a point of its lift by a distance that is arbitrarily small, and by the geometric convergence the same would hold for a parabolic element of $\Gamma$ at a point of a lift of a compact subset of $\Sigma_j$.

\emph{The surfaces bound ends.} Let $Q\subset M$ be a compact connected submanifold that does not meet the sets $W_j$ and for which $\pi_1(Q)\to\pi$ is onto. Then $\pi_1(\varphi_n(Q))\to\pi_1(M_n)$ is onto. Suppose that the complement of $\Sigma_{j,n}$ in $M_n$ is connected. Then there is a closed curve that crosses $\Sigma_{j,n}$ exactly once. It is homotopic to a curve in $\varphi_n(Q)$, which does not meet $\Sigma_{j,n}$. This contradicts the homotopy invariance of the intersection number modulo~$2$. Hence $\Sigma_{j,n}$ separates $M_n$. Let $N_{j,n}$ be the closure of the component of the complement that contains $\varphi_n(Q)$, and $W_{j,n}$ the closure of the other one. The image under $\varphi_n$ of a path in $M\setminus W_j$ from $Q$ to $\Sigma_j$ shows that $N_{j,n}$ lies on the convex side of $\Sigma_{j,n}$. So $N_{j,n}$ is a complete hyperbolic manifold with locally convex boundary. Let $\widetilde N$ be its universal covering and $\iota\colon\widetilde N\to\HH^3$ the lift of the inclusion $N_{j,n}\to M_n$. We show that $\iota$ is an embedding onto a closed convex set $Y_{j,n}\subset\HH^3$. As $\widetilde N$ is complete, any two of its points are joined by a shortest curve. Every point of $\widetilde N$ has a neighbourhood that is isometric to a convex subset of $\HH^3$, so that shortest curves are geodesics and are mapped by $\iota$ to geodesic segments of the same length. Hence $\iota$ is injective and preserves distances, and its image is convex. It is closed, because $\widetilde N$ is complete. Consequently $\pi_1(N_{j,n})\to\Gamma_n$ is injective. It is also onto, so that $Y_{j,n}$ is invariant under $\Gamma_n$ and $N_{j,n}=Y_{j,n}/\Gamma_n$. In particular the ideal boundary of $Y_{j,n}$ contains $\Lambda_n$.

\emph{Components of $\Omega_n$.} Let $O_{j,n}\subset\widehat\C$ be the complement of the ideal boundary of $Y_{j,n}$. It is an open subset of $\Omega_n$. The geodesic rays that leave $Y_{j,n}$ orthogonally define a homeomorphism $\partial Y_{j,n}\to O_{j,n}$, which is a local diffeomorphism, since the boundary is smooth and strictly convex. It induces a homeomorphism from $\Sigma_{j,n}$ onto $O_{j,n}/\Gamma_n$. We claim that $O_{j,n}/\Gamma_n$ is a component of $\Omega_n/\Gamma_n$. It is connected and open. It is the union of a compact set and of the images of sets $\tau_n(\{y\le-r_0\})$ modulo $p_n$ for the punctures of $R_j$. A sequence that leaves every compact subset of $O_{j,n}/\Gamma_n$ has a subsequence in one of these sets with $y\to-\infty$ after applying $\tau_n^{-1}$. By the monotonicity of the Poincar\'e metric the injectivity radius of $\Omega_n/\Gamma_n$ tends to zero along the sequence, so that it has no limit in $\Omega_n/\Gamma_n$. Hence $O_{j,n}/\Gamma_n$ is also closed, and the claim is proved.

The sets $O_{j,n}$ are disjoint for different $j$. Indeed, let $j\neq k$. A path from $Q$ to $\Sigma_k$ in $M\setminus W_j$ shows that $\Sigma_{k,n}$ is contained in the interior of $N_{j,n}$, and in the same way $\Sigma_{j,n}$ is contained in the interior of $N_{k,n}$. So the connected set $W_{k,n}$ does not meet $\Sigma_{j,n}$ and has its boundary in the interior of $N_{j,n}$. Hence $W_{j,n}$ and $W_{k,n}$ are disjoint. A point of $O_{j,n}\cap O_{k,n}$ would have a neighbourhood in $\HH^3\cup\widehat\C$ whose intersection with $\HH^3$ lies over both of these sets.

The same construction for $\Gamma$ and $\Sigma_j$ gives convex sets $Y_j$ and sets $O_j\subset\Omega$, whose union is $\Omega$. We define $\sigma_n$ on $O_j$ as the composition
\[
O_j\to\partial Y_j\to\partial Y_{j,n}\to O_{j,n},
\]
where the first and the last map are given by the orthogonal rays and the map in the middle is the lift of the map $\Sigma_j\to\Sigma_{j,n}$. It is equivariant. The surfaces converge in $C^2$ on compact sets, so that $\sigma_n\to\id$ in $C^1$ on compact subsets of $\Omega$. Near a puncture we have $\sigma_n=\tau_n$. The complement of neighbourhoods of the punctures in $\Omega/\Gamma$ is compact, and there the quasiconformal dilatation of $\sigma_n$ tends to one.
\end{proof}

We use $\sigma_n$ to regard $R$ as a union of components of $\Omega_n/\Gamma_n$, that is, of pieces of $\partial M_n$. Then $c(g_n)|_R\to c(g)$ in $\T(R)$. We denote the union of the other pieces of $\partial M_n$ by $\mathcal E_n$. So
\[
\partial M_n\setminus P_n=R\sqcup \mathcal E_n ,
\]
and $c(g_n)$ consists of a point of $\T(R)$ and a point of $\T(\mathcal E_n)$.

\subsection{Deformations of the approximating metrics}\label{sec:defapprox}
The next lemma says that the convergence is locally uniform in the conformal structure on $R$, and that bounded changes of the conformal structure on $\mathcal E_n$ do not influence the limit.

\begin{lemma}\label{lem:uniform}
Let $X_n\to X$ in $\T(R)$, and let $Y_n\in\T(\mathcal E_n)$ be such that $d_\T(Y_n,c(g_n)|_{\mathcal E_n})$ is bounded. Let $\rho_n'$ be the geometrically finite representation of $\pi$ that belongs to the deformation of $g_n$ with the conformal structure $(X_n,Y_n)\in\T(R)\times\T(\mathcal E_n)$, and let $g'_n$ be its metric. With suitable normalizations the sequence $\rho_n'$ converges strongly to $\rho_X$, and it is type-preserving. Moreover there are maps $e_n$ from the domain of discontinuity of $\Gamma_X$ to that of $\rho'_n(\pi)$ that are homeomorphisms onto unions of components, are equivariant with respect to $\rho_n'\circ\rho_X^{-1}$, are compatible with the markings of $R$ by $X$ and $X_n$, and converge to the identity uniformly on compact sets.
\end{lemma}
\begin{proof}
Let $w\colon R\to X$ be a quasiconformal diffeomorphism in the class of the marking whose Beltrami coefficient is continuous, and let $w'_n\colon X\to X_n$ be Teichm\"uller maps that are compatible with the markings. Their dilatations tend to one. Let $\mu$ be the lift of the Beltrami coefficient of $w$ to $\Omega$. On $\sigma_n(\Omega)$ let $\mu_n$ be the lift of the coefficient of the map $w_n'\circ w\circ \sigma_n^{-1}$. Since $\sigma_n\to\id$ in $C^1$ on compact sets and the coefficients of $w'_n$ tend to zero uniformly, $\mu_n\to\mu$ almost everywhere on $\Omega$, uniformly on compact subsets. On the components of $\Omega_n$ that lie over $\mathcal E_n$ let $\mu_n$ be the lift of the coefficient of the Teichm\"uller map from $c(g_n)|_{\mathcal E_n}$ to $Y_n$. On $\Lambda_n$ we put $\mu_n=0$. Then $\mu_n$ is invariant under $\Gamma_n$, and there is $k<1$ with $|\mu_n|\le k$ for all $n$. Let $f_n$ be the solution of the Beltrami equation with the coefficient $\mu_n$ that fixes $0$, $1$ and $\infty$. Then $\rho_n'=f_n\rho_nf_n^{-1}$.

After passing to a subsequence, $f_n$ converges uniformly to a quasiconformal map $f$. The Beltrami coefficient of $f$ on $\Omega$ is $\mu$, since the coefficients converge almost everywhere on this open set; see~\cite[Ch.~IV]{LV73}. The limit set $\Lambda$ has measure zero. This follows from the tameness of $M$, since $\Omega\ne\emptyset$; see~\cite{Can93} and~\cite[Thm.~1.4]{BBES03}. So the coefficient of $f$ is equal almost everywhere to the lift of the coefficient of $w$, extended by zero. This determines $f$, and the whole sequence $f_n$ converges to $f$. It follows that $\rho_n'\to f\rho f^{-1}$, which is $\rho_X$ in this normalization. The components of $\Omega_n$ over $\mathcal E_n$ do not meet $\sigma_n(\Omega)$ and leave every compact subset of $\Omega$. For this reason the values of $\mu_n$ on these components have no influence on $f$.

Quasiconformal conjugation preserves parabolic elements, and the sequence $\rho_n'$ is type-preserving. Suppose that $f_n\gamma_nf_n^{-1}\to\eta$ for a subsequence, with $\gamma_n\in\Gamma_n$. Then $\gamma_n$ converges uniformly to the homeomorphism $f^{-1}\eta f$. A limit of M\"obius transformations that is a homeomorphism is a M\"obius transformation, and it belongs to $\Gamma$ by the geometric convergence of $\Gamma_n$. Hence $\eta\in f\Gamma f^{-1}=\Gamma_X$, and $\rho_n'$ converges strongly.

Let $e_n=f_n\circ \sigma_n\circ f^{-1}$. This map is equivariant and converges to the identity uniformly on compact sets. The map $f$ is a lift of $w$, and $f_n\circ \sigma_n$ is a lift of $w'_n\circ w$, up to homotopy. So $e_n$ is compatible with the markings.
\end{proof}

\begin{lemma}\label{lem:infconverge}
In the situation of Lemma~\ref{lem:uniform} the projective structures of $g'_n$ on $R$ converge to $Z(X)$ in $\cP(R)$. Consequently $m(g_n')\to m(g_X)$ in $\T(R)$ and $b'(g'_n)\to b'(g_X)$ in $\ML(R)$ on the pieces in $R$.
\end{lemma}
\begin{proof}
Let $R_j$ be a component of $R$ and $\widetilde R_j$ its universal covering. The developing map of the projective structure of $g_X$ is given by the covering $\widetilde R_j\to\Omega_X$ onto a component of the domain of discontinuity $\Omega_X$ of $\Gamma_X$, and by Lemma~\ref{lem:uniform} the composition of this map with $e_n$ is a developing map for $g'_n$. By construction $e_n$ is a lift of the map $w_n'$ in the proof of Lemma~\ref{lem:uniform}, up to homotopy, and its Beltrami coefficient is the lift of that of $w_n'$, which tends to zero. So there are uniformizing maps $\widetilde R_j\to\HH^2$ for the conformal structures $X_n$ and $X$, pulled back by $e_n$ and compatible with the markings, that converge uniformly on compact sets. If we use them as charts, the developing maps become locally injective holomorphic maps on $\HH^2$ that converge uniformly on compact sets. So their Schwarzian derivatives converge. They belong to finite-dimensional spaces of quadratic differentials that depend continuously on the conformal structure, and this is the convergence in $\cP(R_j)$. The second statement follows from Thurston's homeomorphism $\cP(R)\to\T(R)\times\ML(R)$.
\end{proof}

\begin{lemma}\label{lem:leave}
Let $\rho_n'$ and $g_n'$ be as in Lemma~\ref{lem:uniform}. Every compact subset of the interior of $C(g_X)$ is, for large $n$, embedded in the interior of $C(g'_n)$ by maps that induce $\rho'_n\circ\rho_X^{-1}$ and are arbitrarily close to isometries. For large $n$ the metric $g'_n$ is not Fuchsian.
\end{lemma}
\begin{proof}
The fixed points of loxodromic elements are dense in the limit set of $\Gamma_X$, and they are limits of fixed points of elements of $\rho_n'(\pi)$. So every point of the limit set of $\Gamma_X$ is a limit of points of the limit sets of $\rho'_n(\pi)$. A compact subset of the interior of the convex hull is contained in the interior of the convex hull of finitely many points of the limit set. With Lemma~\ref{lem:embeddings} we obtain the first statement. If $g'_n$ were Fuchsian for infinitely many $n$, the limit set of $\Gamma_X$ would be contained in a circle, which was excluded in Section~\ref{sec:infsetting}.
\end{proof}
\space
\section{Geometrically infinite ends: rigidity and uniqueness}\label{sec:infresults}

We keep the notation of Section~\ref{sec:infinite}. In particular $R\neq\emptyset$ and $\mathcal E\ne\emptyset$. In Sections~\ref{sec:infformproof} to~\ref{sec:infmixed} we work in the space $\mathcal{QC}(g)=\T(R)$ for a fixed approximable metric $g$. By Proposition~\ref{prop:approximable} this assumption is satisfied if all pieces of $\partial M$ are incompressible. Two metrics that are not related in advance are compared in Section~\ref{sec:elt}.

\subsection{The quadratic form}\label{sec:infformproof}
\begin{proof}[Proof of Theorem~\ref{thm:infform}]
Let $\rho_n\to\rho$ be a sequence as in the definition of an approximable metric, with the metrics $g_n$ on $M_n$. For $X\in\T(R)$ let $g_{n,X}\in\GF(M_n;P_n)$ be the metric with
\[
c(g_{n,X})=\bigl(X,\,c(g_n)|_{\mathcal E_n}\bigr)\in\T(R)\times\T(\mathcal E_n) .
\]
The conformal structure on $\mathcal E_n$ does not depend on $X$. Let $Z_n(X)\in\cP(R)$ be the projective structure at infinity of $g_{n,X}$ on $R$.

\emph{Convergence of the derivatives.} The maps $Z_n\colon\T(R)\to\cP(R)$ are holomorphic. If $X_n\to X$, then $Z_n(X_n)\to Z(X)$ by Lemma~\ref{lem:infconverge}. So $Z_n\to Z$ uniformly on compact sets, and by Cauchy's estimates the derivatives converge as well. If we normalize the holonomies of $g_{n,X}$ by the fixed points of two loxodromic elements, then by Lemma~\ref{lem:uniform} their matrix entries converge in the same sense to those of $\rho_X$. For $v\in T_X\T(R)$ let $v_n$ be the tangent vector of $\GF(M_n;P_n)$ at $g_{n,X}$ with $dc(v_n)=(v,0)$. The map $v\mapsto v_n$ is complex linear. Since $m$ is a $C^1$ function on $\cP(R)$ and $t(v)=-u(iv)$, we have $u(v_n)\to u(v)$ and $t(v_n)\to t(v)$ on $R$. Therefore
\begin{equation}\label{eq:Rpart}
\sum_{R}\omega(t(v_n),u(v_n'))\to G_X(v,v')
\end{equation}
for $v,v'\in T_X\T(R)$, where the sum is over the pieces in $R$.

\emph{The inequality.} By Lemma~\ref{lem:leave} the metrics $g_{n,X}$ are not Fuchsian for large $n$, and Theorem~\ref{thm:form} for $M_n$ gives
\[
-\sum_{R}\omega(t(v_n),u(v_n))-\sum_{\mathcal E_n}\omega(t(v_n),u(v_n))=-G_{g_{n,X}}(v_n,v_n)\ \ge\ \tfrac14\|v_n\|^2 .
\]
The vector $v_n$ preserves the conformal structure on $\mathcal E_n$. By Lemma~\ref{lem:conformal}, applied to every piece in $\mathcal E_n$ as in the proof of Theorem~\ref{thm:infinitesimal}, the second sum is non-negative. Hence
\[
-\sum_{R}\omega(t(v_n),u(v_n))\ \ge\ \tfrac14\|v_n\|^2 .
\]
We show that $\|v\|\le\liminf_n\|v_n\|$. This is the statement of Lemma~\ref{lem:lsc}, where the limit is supposed to be geometrically finite. In the proof this assumption is not used. One considers a compact domain $D$ in the interior of $C(g_X)$ for which $\pi_1(D)\to\pi$ is onto, and needs that it is embedded in the interior of $C(g_{n,X})$ for large $n$ by maps that are close to isometries. This is Lemma~\ref{lem:leave}. Lemma~\ref{lem:weak} concerns only the domain $D$ and representations whose limit is not elementary, and it gives $\|v\|_D\le\liminf_n\|v_n\|_D\le\liminf_n\|v_n\|$. Now~\eqref{eq:Rpart} implies $-G_X(v,v)\ge\frac14\|v\|^2$. In particular $\|v\|$ is finite.

\emph{Definiteness.} Let $\|v\|=0$. By Lemma~\ref{lem:weak}, as in Section~\ref{sec:norm}, the class of $v$ in $H^1(M;\Ad)$ is zero. So the restriction of $v$ to the fundamental group of every piece in $R$ is zero, and the variation of $Z(X)$ in the direction $v$ is zero, because the holonomy map $\cP(R)\to\cR(R)$ is a local diffeomorphism. The conformal structure of $Z(X)$ is $X$, and hence $v=0$. Consequently $G_X$ is negative definite. If $u(v)=0$, then $G_X(v,v)=0$ and $v=0$. Since the source and the target of $dm$ have the same dimension, $dm$ is an isomorphism.

\emph{Symmetry.} The form $G_{g_{n,X}}$ is symmetric by Theorem~\ref{thm:form}. By~\eqref{eq:Rpart} it is sufficient to show that for every piece $S'$ in $\mathcal E_n$
\begin{equation}\label{eq:Esym}
\omega(t(v),u(v'))=\omega(t(v'),u(v))\qquad\text{for }v,v'\in T_Z\cP(S'),\ dc(v)=dc(v')=0 .
\end{equation}
If $S'$ is a closed surface, let $\omega_\C$ be the complex symplectic form of $\cR(S')$. With the normalization in~\cite[Lemma~4.2]{TomS} the difference of the two sides of~\eqref{eq:Esym} is the imaginary part of $\omega_\C(v,v')$ up to sign. It vanishes, because the kernel of $dc$ is Lagrangian by the theorem of Kawai~\cite{Kaw96}. If $S'$ has punctures, we use the proof of Lemma~\ref{lem:conformal}. There $S'$ is a component of $S\setminus P'$ for a closed surface $S$ and a multicurve $P'$, and $v$ and $v'$, extended by zero to the other components, are limits of vectors $v_{q_n}$ and $v_{q_n'}$ at projective structures $Z_n$ on $S$. These vectors belong to the kernel of $dc$ and preserve the complex lengths of the curves of $P'$ to first order. By Proposition~\ref{prop:pinching} the numbers $\omega(t(v_{q_n}),u(v_{q'_n}))$ and $\omega(t(v_{q'_n}),u(v_{q_n}))$, which are equal, converge to the two sides of~\eqref{eq:Esym}.
\end{proof}

\begin{theorem}\label{thm:infrigid}
Let $g$ be approximable, let $R=I\sqcup J\sqcup K$ be a partition into pieces and $X\in\T(R)$. If $v\in T_X\T(R)$ preserves the conformal structure on $I$, the metric $m$ on $J$ and the bending lamination $b'$ on $K$ to first order, then $v=0$.
\end{theorem}
\begin{proof}
On $J$ we have $u(v)=0$, and on $K$ we have $t(v)=0$ by Lemma~\ref{lem:splitting}(b). The contribution of a piece in $I$ to $G_X(v,v)$ is non-negative by Lemma~\ref{lem:conformal}. In this lemma one can choose an arbitrary projective structure on the neighbouring pieces, also if they are degenerate for $g$, and the vector zero there. So $G_X(v,v)\ge0$, and $v=0$ by Theorem~\ref{thm:infform}.
\end{proof}

\subsection{Conformal structures and metrics}\label{sec:infhomeo}
\begin{proof}[Proof of Theorem~\ref{thm:infmixed}(a)]
Let $\Phi(X)=(X|_I,m(g_X)|_J)$. This is a map of class $C^1$ from $\T(R)$ to $\T(R)$, and by Theorem~\ref{thm:infrigid} with $K=\emptyset$ it is a local diffeomorphism. We show that it is proper. Let $B\subset\T(R)$ be compact. There is $\delta>0$ such that all closed geodesics on $R$ have length at least $\delta$ for the metrics in $B$. Let $X\in\Phi^{-1}(B)$. A short closed geodesic in a component of the domain of discontinuity $\Omega_X$ of $\Gamma_X$ over a piece in $I$ projects to a closed geodesic of $X|_I$. Hence the injectivity radius of these components is bounded from below by $\frac\delta2$. A closed curve on a piece in $J$ that is contractible in $M$ but not on the piece is not peripheral, since peripheral curves have infinite order in $\pi$. So it has length at least $\delta$ in $m(g_X)$. Lemma~\ref{lem:injectivity} is stated for geometrically finite metrics, but its proof uses only that the limit set is perfect and that the group is not elementary. We conclude that the injectivity radius of the components of $\Omega_X$ over $J$ is bounded from below by a number $\nu(\delta)>0$. All components of $\Omega_X$ lie over $R=I\sqcup J$. The theorem of Bridgeman and Canary~\cite[Cor.~1.9]{BC10} that we used for~\eqref{eq:qc} holds for every hyperbolic $3$-manifold for which the injectivity radius of the domain of discontinuity has a positive lower bound. So the distance of $X$ and $m(g_X)$ in $\T(R)$ is bounded by a constant that depends only on $\delta$. Hence $X|_J$ stays in a bounded set for $X\in\Phi^{-1}(B)$, and $\Phi^{-1}(B)$ is compact.

A proper local diffeomorphism between connected manifolds is a covering. As $\T(R)$ is a cell, $\Phi$ is a diffeomorphism.
\end{proof}

\subsection{Mixed data with bending laminations}\label{sec:infmixed}
\begin{proof}[Proof of Theorem~\ref{thm:infmixed}(b)]
For $K=\emptyset$ the statement is contained in part~(a). Let $K\neq\emptyset$. The set $I$ may be empty. Let $\Psi(X)=(X|_I,m(g_X)|_J,b'(g_X)|_K)$, and let $\rho_n\to\rho$ be as before, with the metrics $g_n$ on $M_n$. For $X\in\T(R)$ let $g_{n,X}\in\GF(M_n;P_n)$ be the metric in the proof of Theorem~\ref{thm:infform}, whose conformal structure is $X$ on $R$ and that of $g_n$ on $\mathcal E_n$, and let
\[
\Psi_n(X)=\bigl(X|_I,\ m(g_{n,X})|_J,\ b'(g_{n,X})|_K\bigr).
\]
If $X_n\to X$ in $\T(R)$, then the metrics $g_{n,X_n}$ satisfy the assumptions of Lemma~\ref{lem:uniform} with $Y_n=c(g_n)|_{\mathcal E_n}$. By Lemma~\ref{lem:infconverge} the metrics $m(g_{n,X_n})$ and the laminations $b'(g_{n,X_n})$ on $R$ converge to those of $g_X$. So the maps $\Psi_n$ converge to $\Psi$, uniformly on compact subsets of $\T(R)$.

\emph{Injectivity of $\Psi_n$.} Let $B\subset\T(R)$ be compact. By Lemma~\ref{lem:leave} no metric $g_{n,X}$ with $X\in B$ is Fuchsian if $n$ is large; otherwise there would be a convergent sequence of points $X_n\in B$ for infinitely many $n$ which contradicts the lemma. Suppose that $\Psi_n(X)=\Psi_n(X')$ with $X,X'\in B$. Then the metrics $g_{n,X}$ and $g_{n,X'}$ in $\GF(M_n;P_n)$ have the same conformal structure on $I\cup\mathcal E_n$, the same metric $m$ on $J$ and the same lamination $b'$ on $K$. By Theorem~\ref{thm:mixed}(a) for $M_n$ and this partition of the pieces of $\partial M_n$ they are equal, and $X=X'$. So $\Psi_n$ is injective on $B$ for large $n$. Here it is essential that the kind of the data may change within a component of $\partial M_n$.

\emph{The local degree.} The proof of Proposition~\ref{prop:degree}(a) uses the existence of the one-sided tangent maps, Lemma~\ref{lem:splitting} and the infinitesimal uniqueness. We replace Theorem~\ref{thm:infinitesimal} by Theorem~\ref{thm:infrigid} and see that every $X\in\T(R)$ is an isolated point of its fibre under $\Psi$, with local degree $1$ or $-1$.

Suppose that $\Psi(X)=\Psi(X')=y$ and $X\neq X'$. There are disjoint closed balls $U$ and $U'$ around $X$ and $X'$ on which $\Psi$ takes the value $y$ only at the centre. For large $n$ the degree of $\Psi_n$ over $y$ on $U$ and on $U'$ is $1$ or $-1$. So $\Psi_n$ takes the value $y$ in $U$ and in $U'$, in contradiction to the injectivity of $\Psi_n$ on $U\cup U'$. Hence $\Psi$ is injective. The source and the target are manifolds of the same dimension, and by invariance of domain $\Psi$ is a homeomorphism onto an open subset.
\end{proof}

\subsection{The ending lamination theorem and the comparison of two metrics}\label{sec:elt}
In this section $R$ or $\mathcal E$ may be empty. We say that \emph{the ending lamination theorem holds for $(M,P)$} if the following is true: if $g$ and $g'$ are complete hyperbolic metrics on $M$ with the same parabolic locus $P$, the same degenerate pieces $\mathcal E$, the same ending laminations and the same conformal structure at infinity in $\T(R)$, then the holonomies of $g$ and $g'$ are conjugate. Here all data are considered up to isotopy in $\partial M$, so that the markings of the two metrics are fixed.

If all pieces of $\partial M$ are incompressible, this is the ending lamination theorem of Minsky~\cite{Min10} and Brock, Canary and Minsky~\cite{BCM12}, in the form for incompressible ends that is stated in the introduction of~\cite{BCM12}. For compressible pieces see the references in Section~\ref{sec:infintro}; the strategy of a proof in the general case is described in~\cite[Sec.~1.3]{BCM12}.

The holonomy does not contain the marking of $R$ if there are compressible pieces. Therefore we need the following addition.

\begin{lemma}\label{lem:markings}
Let $R\ne\emptyset$ and $\mathcal E\neq\emptyset$, and let $g$ and $g'$ be complete hyperbolic metrics on $M$ with the same data $P$, $\mathcal E$ and $\lambda$ and the same conformal structure in $\T(R)$. If the holonomies of $g$ and $g'$ are conjugate, then there is an isometry from $(M,g)$ to $(M,g')$ that is homotopic to the identity of $M$ and whose extension to the conformal boundary is isotopic to the identity on $R$.
\end{lemma}
\begin{proof}
We may assume that the holonomies are equal. They define an isometry $\varphi$ that is homotopic to the identity, and with it we identify both manifolds with $\HH^3/\Gamma$. Let $\Omega$ be the domain of discontinuity of $\Gamma$. The two markings of $R$ are homeomorphisms $a,a'\colon R\to\Omega/\Gamma$. Since the conformal structures agree, there is a conformal automorphism $\psi$ of $\Omega/\Gamma$ such that $\psi\circ a$ is isotopic to $a'$. On every piece $a$ and $a'$ are homotopic as maps to $(\HH^3\cup\Omega)/\Gamma$. So $\psi$ has a lift $\tilde\psi\colon\Omega\to\Omega$ that commutes with $\Gamma$. We show that $\tilde\psi$ is the identity.

Let $\Omega_0$ be a component of $\Omega$ and let $\Gamma_0$ be its stabilizer. As $\tilde\psi$ commutes with $\Gamma$, the stabilizer of $\tilde\psi(\Omega_0)$ is also $\Gamma_0$. Suppose that $\tilde\psi(\Omega_0)\ne\Omega_0$. The group $\Gamma_0$ is finitely generated and has two invariant components. By a theorem of Maskit~\cite{Mas70} it is quasi-Fuchsian, and its limit set is a Jordan curve whose complement is $\Omega_0\cup\tilde\psi(\Omega_0)$. Then $\Omega=\Omega_0\cup\tilde\psi(\Omega_0)$, and $\Gamma_0$ has index one or two in $\Gamma$. So $\Gamma$ is geometrically finite, in contradiction to $\mathcal E\neq\emptyset$. Hence $\tilde\psi(\Omega_0)=\Omega_0$ for all components.

The Poincar\'e distance of $z$ and $\tilde\psi(z)$ is a function on $\Omega/\Gamma$. We show that it is bounded. This is clear outside neighbourhoods of the punctures. At a puncture we use a coordinate on the sphere for which the corresponding parabolic element is $p\colon z\mapsto z+1$ and the puncture is defined by a half-plane $\{\im z>r\}\subset\Omega$. The map $\psi$ sends punctures to punctures, and $\tilde\psi$ commutes with $p$. Therefore $\tilde\psi$ maps $\{\im z>r_1\}$, for large $r_1$, into a half-plane of the form $\{\im z>r'\}$ or $\{\im z<-r'\}$ that is contained in $\Omega$ and also defines a puncture. The second case occurs only if the cusp has pieces in $R$ on both sides. It is impossible: $\psi$ preserves the orientation and maps positively oriented loops around a puncture to such loops, and these are represented by $p$ for the first half-plane and by $p^{-1}$ for the second one, whereas $\tilde\psi p\tilde\psi^{-1}=p$. So $\psi$ fixes the puncture and is holomorphic there in the coordinate $e^{2\pi iz}$ with a non-zero derivative, and $\tilde\psi(z)-z$ converges for $\im z\to\infty$. Thus the distance is bounded. So the spherical distance of $z$ and $\tilde\psi(z)$ tends to zero if $z$ tends to the limit set $\Lambda$, and $\tilde\psi$ extends to a homeomorphism of the sphere that is the identity on $\Lambda$. A homeomorphism that agrees with a quasiconformal map on a closed set and is quasiconformal on the complement is quasiconformal; see~\cite[Lemma~2 in Ch.~I]{DH85}, which we apply to the identity and the compact set $\Lambda$ after moving a point of $\Omega$ to infinity. Since $\Lambda$ has measure zero and $\tilde\psi$ is conformal on $\Omega$, the extension is a M\"obius transformation. It fixes the points of $\Lambda$, and thus $\tilde\psi=\id$. It follows that $a$ and $a'$ are isotopic. This is the assertion on the extension of $\varphi$.
\end{proof}

\begin{proposition}\label{prop:compare}
Let $R\neq\emptyset$ and $\mathcal E\neq\emptyset$. Suppose that the ending lamination theorem holds for $(M,P)$. Let $g$ and $g'$ be complete hyperbolic metrics on $M$ with the same data $P$, $\mathcal E$ and $\lambda$, and suppose that $g$ is approximable. Let $R=I\sqcup J\sqcup K$ be a partition into pieces. If $c(g)=c(g')$ on $I$, $m(g)=m(g')$ on $J$ and $b'(g)=b'(g')$ on $K$, then there is an isometry from $(M,g)$ to $(M,g')$ that is homotopic to the identity and whose extension to the conformal boundary is isotopic to the identity on $R$.
\end{proposition}
\begin{proof}
Let $X=c(g')\in\T(R)$ and consider the metric $g_X\in\mathcal{QC}(g)$. It has the same data $P$, $\mathcal E$ and $\lambda$ as $g$ and $g'$ and the same conformal structure at infinity as $g'$. By assumption the holonomies of $g_X$ and $g'$ are conjugate, and by Lemma~\ref{lem:markings} there is an isometry from $(M,g_X)$ to $(M,g')$ with the asserted properties. It follows that $g_X$ and $g'$ have the same $m$ and $b'$ on $R$. So $g_X$ and $g$ have the same data on $I$, $J$ and $K$. By Theorem~\ref{thm:infmixed}(a) or~(b) we have $X=c(g)$, that is, $g_X=g$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:infmixed}(c)]
All pieces are incompressible. By Proposition~\ref{prop:approximable}(a) $g$ is approximable, and the ending lamination theorem holds for $(M,P)$. The assertion is Proposition~\ref{prop:compare}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:infmetric}]
Suppose first that $R$ and $\mathcal E$ are not empty. Part~(a) is Theorem~\ref{thm:infmixed}(c) with $J=R$. For part~(b) we use that $g$ is approximable. By Theorem~\ref{thm:infmixed}(a) with $J=R$ there is $X\in\T(R)$ with $m(g_X)=m_0$, and $g_X$ has the same data $P$, $\mathcal E$ and $\lambda$ as $g$. If $\mathcal E=\emptyset$, then $g$ and $g'$ are geometrically finite, and the statements are contained in Theorems~\ref{thm:metric} and~\ref{thm:homeo}. If $R=\emptyset$, then~(a) is the ending lamination theorem, and (b) is empty.

If $\partial M$ is incompressible, then the isometry in~(a) is isotopic to the identity. Indeed, after an isotopy it extends to a homeomorphism of $\overline M$, which preserves the orientation and is homotopic to the identity. By a theorem of Waldhausen~\cite{Wal68} such a homeomorphism of an irreducible manifold with incompressible boundary is isotopic to the identity. The reflections in the fibres of an interval bundle, for which the homotopy cannot be chosen such that it preserves the boundary, do not occur, since they reverse the orientation.
\end{proof}

\subsection{Compressible pieces}\label{sec:infcompressible}
Suppose that some pieces of $\partial M$ are compressible. The results on a single space $\mathcal{QC}(g)$, that is, Theorem~\ref{thm:infform}, Theorem~\ref{thm:infrigid} and parts~(a) and~(b) of Theorem~\ref{thm:infmixed}, hold if $g$ is approximable. By Proposition~\ref{prop:approximable}(b) this is the case if $g$ is an algebraic limit of geometrically finite metrics. In the proofs of these results the ending lamination theorem is used only to show that $g$ is approximable, and it is not needed if $g$ is known to be such a limit. The comparison of two metrics needs in addition the ending lamination theorem for $(M,P)$. If it holds for all hyperbolic $3$-manifolds with finitely generated fundamental group, then by the density theorem of Ohshika and of Namazi and Souto all metrics are approximable, and by Proposition~\ref{prop:compare} Theorem~\ref{thm:infmetric} and part~(c) of Theorem~\ref{thm:infmixed} hold without the assumption that the pieces are incompressible.

In the compressible case the condition that $g$ and $g'$ have the same ending laminations refers to the fixed marking of $\partial M$. In the literature the ending lamination of a compressible end is often considered only up to homeomorphisms that are homotopic to the identity in $M$, see~\cite[Introduction]{Ohs11}. If $\lambda'=\theta(\lambda)$ for a homeomorphism $\theta$ of $M$ that is homotopic to the identity, preserves $P$ and is isotopic to the identity on $R$, one can replace $g'$ by its pullback under $\theta$. If $\theta$ is not isotopic to the identity on $R$, then the data on $R$ have to be transformed as well.

\subsection{Examples}\label{sec:infexamples}
Let $S$ be a closed oriented surface of genus at least two and $M=S\times\R$, and let $g$ be a metric without cusps for which one end is degenerate with the ending lamination $\lambda$ and the other one is geometrically finite. Then $R=S$. For fixed $n$ the metrics $g_{n,X}$ in the proof of Theorem~\ref{thm:infform} are quasi-Fuchsian and form a Bers slice, since the conformal structure on $\mathcal E_n$ is fixed. For $n\to\infty$ these metrics converge to the metrics $g_X$ in $\mathcal{QC}(g)$. By Theorem~\ref{thm:infmixed}(a) the map $m\colon\mathcal{QC}(g)\to\T(S)$ is a diffeomorphism. So for every ending lamination $\lambda$ that occurs, every metric in $\T(S)$ is realized, and the metric on the boundary of the convex core alone does not determine $g$. The ending lamination is necessary.

If both ends of $S\times\R$ are degenerate, for example if $M$ is the infinite cyclic covering of a closed hyperbolic $3$-manifold that fibres over the circle, then $C(g)=M$, the space $\T(R)$ is a point and there are no data on the boundary of the convex core. In this case uniqueness is the ending lamination theorem.

Which data $P$, $\mathcal E$ and $\lambda$ occur is known. By a theorem of Ohshika~\cite[Thm.~1.2]{Ohs11} the ending laminations on $\mathcal E$ can be prescribed for every multicurve $P$ for which $M$ with $P$ and the tori is a pared manifold, if $R\neq\emptyset$. The laminations have to be the supports of arational measured laminations in the Masur domains of the pieces.
\space
\section{Open questions}\label{sec:open}

\subsection{The image of the data map}\label{sec:image}
Let the set of components of $\partial M\setminus P$ be the disjoint union of $I$, $J$ and $K$. If $K=\emptyset$, then all data are realized by Theorem~\ref{thm:homeo}, and if $I=J=\emptyset$, the image is described by the theorem of Bonahon, Otal and Lecuire~\cite{BO04,Lec06b}; see Section~\ref{sec:strata}. If $K$ and $I\cup J$ are not empty, then by Corollary~\ref{cor:image} the image of the map $(c|_I,m|_J,b'|_K)$ is $\T(I)\times\T(J)\times\mathcal U$, where the open set $\mathcal U\subset\ML(K)$ consists of the restrictions to $K$ of the laminations $b'(h)$ with $h\in\GF(M;P)$. We do not have a description of $\mathcal U$ by conditions on $K$ alone. The lamination $b_0=b'(h)|_K$ of a metric $h\notin\F$ satisfies the following conditions, which follow from the realizability of $b(h)$. Its closed leaves have weight less than $\pi$, there is $\eta>0$ with $i(\partial A,b_0+\pi P)\ge\eta$ for all essential annuli $A$ with $\partial A\subset K\cup P$, and $i(\partial D,b_0+\pi P)>2\pi$ for all essential discs $D$ with $\partial D\subset K\cup P$. Here $K\cup P$ is regarded as a subset of $\partial M$. We do not know whether these conditions are sufficient. If $\partial M$ is incompressible and $P=\emptyset$, existence is proved by Lecuire~\cite[Theorems~A and~B]{Lec06} for a lamination with these properties on some components of $\partial M$ together with conformal structures on all the others, or with metrics on all the others.

For geometrically infinite metrics we do not determine the image of the map in Theorem~\ref{thm:infmixed}(b) either if $K\neq\emptyset$. For Kleinian surface groups of closed surfaces and $K=R$ the laminations that occur are described by Baba and Ohshika~\cite{BO23}, and for one degenerate side together with conformal data the image is determined by Dular~\cite{Dul25}.

\subsection{Equality for Fuchsian metrics}\label{sec:equalityopen}
In the minimum principle~\eqref{eq:minimum} we have determined the case of equality for $g\notin\F$. If $g$ and $g_0$ are Fuchsian, then both volumes are zero, and equality holds if and only if $L_{b(g_0)}(m(g))=L_{b(g)}(m(g))$. For $g\in\F$ and $g_0\notin\F$ equality does not occur in the convex co-compact case~\cite[Thm.~1.4]{TomS}. We do not know whether it can occur if $g$ or $g_0$ has cusps and the core of $g$ has a geodesic boundary. The answer is not needed for the uniqueness theorems, because there the inequality is used for both pairs $(g,g_0)$ and $(g_0,g)$.

\subsection{Compressible pieces of geometrically infinite manifolds}\label{sec:openinfinite}
It would be interesting to have proofs of the results of Section~\ref{sec:infcompressible} that do not use the ending lamination theorem for compressible ends, at least for metrics that are not known to be limits of geometrically finite ones.
\space
\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.
\bibliographystyle{amsplain}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}